\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventy-third paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Hil}{\mathcal H}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mylink}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\op}{\operatorname{op}}
\newcommand{\arsh}{\operatorname{arsinh}}

\newcommand{\cW}{\mathcal W}

\newcommand{\sech}{\operatorname{sech}}
\newcommand{\F}{\mathbb F}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\cE}{\mathcal E}

\newcommand{\gggauge}{\mathfrak g}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\Log}{\operatorname{Log}}

\newcommand{\KE}{\mathsf K}
\newcommand{\EE}{\mathsf E}
\newcommand{\KC}{\mathsf K_{\!c}}
\newcommand{\Ab}{\mathcal F}
\newcommand{\BA}{\mathcal A}
\newcommand{\BB}{\mathcal B}
\newcommand{\Dif}{\mathcal D}
\newcommand{\DifP}{\mathcal P}

\hypersetup{pdftitle={CGI 73 — Elliptic Formulas and Exact Rank Thresholds for Approximating Matrix Square-Root Updates}}
\title[CGI 73 --- Approximating matrix square-root updates]{CGI 73 --- Elliptic Formulas and Exact Rank Thresholds\\ for Approximating Matrix Square-Root Updates}
\DeclareMathOperator{\spanop}{span}

\newcommand{\HH}{\mathcal H}
\newcommand{\WW}{\mathcal W}
\newcommand{\GU}{\Gamma_n}
\newcommand{\sca}{\mathcal K}
\newcommand{\sce}{\mathcal E}
\newcommand{\crit}{\mathcal P}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\begin{document}
\begin{abstract}
We study the worst error in approximating \(\sqrt A-\sqrt B\) by a
matrix of prescribed rank when \(A,B\) are positive semidefinite and
\(A-B\) has low rank. For a rank-one update of operator norm one,
we compute the sharp \(n\)th singular value \(C_n\) from two
complementary elliptic periods with ratio \(\sqrt{16n-9}\).
For input rank at most \(r\), write \(k=r(n-1)+p\), \(1\le p\le r\),
and \(q=1-p/r\). Normalize the unitarily invariant
input norm to be one on a rank-\(r\) projection. The ratio of the
sharp \(k\)th singular value on its unit ball to \(C_n\) is \(1+\pi q/(2\sqrt n)+O(q^{2/3}/n)\),
uniformly in the rank, the position and the norm. The exponent
\(2/3\) is sharp. For the operator norm the last \(w_n(r)\) positions
in each group have exactly the same sharp value \(C_n\). We prove
\(w_n(r)\asymp 1+r n^{-3/2}\) and obtain the exact count
\(\lceil r/2\rceil\) for \(7\le n\le13\) and \(\lceil r/3\rceil\)
for \(n=17\). The least approximation rank guaranteeing error at
most \(C_{17}\) is therefore \(\lfloor 50r/3\rfloor\).
A simultaneous approximation problem for \(m\) copies of a
weighted exponential curve has the complementary dimension
\(\lceil50m/3\rceil\) at order seventeen. At input rank three
the penultimate position equals \(C_n\) through order fifteen
and strictly exceeds \(C_n\) from order seventeen onward.
The case \(n=16\) remains open.
\end{abstract}
\maketitle

\subsection*{Consecutive ranks with the same worst error}
Suppose that \(A,B\) are positive semidefinite, \(\rank(A-B)\le3\)
and \(\norm{A-B}\le1\) in operator norm. Let \(M_k\) be the supremum
of the \(k\)th singular value of \(\sqrt A-\sqrt B\) over these pairs
in all finite dimensions. Define \(C_n\) in the same way
at position \(n\) with input rank at most one. Each position is optimized
separately. Truncating the singular value decomposition at rank
\(\ell\) gives worst operator norm error \(M_{\ell+1}\). The table
compares consecutive approximation ranks.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Approximation rank & Sharp error comparison & Effect of the extra rank\\
\midrule
\(18\to19\) & \(M_{19}>M_{20}=C_7\) & Strict decrease\\
\(19\to20\) & \(M_{20}=M_{21}=C_7\) & No change\\
\(20\to21\) & \(M_{21}>0.001>M_{22}\) & Below tolerance\\
\(49\to50\) & \(M_{50}>M_{51}=C_{17}\) & Strict decrease\\
\(91\to92\) & \(M_{92}>M_{93}=C_{31}\) & Strict decrease\\
\bottomrule
\end{tabular}
\end{center}
The common error at ranks \(19\) and \(20\) is
\(C_7\approx0.001266881348\). At tolerance
\(0.001\), rank \(21\) is the smallest rank that works uniformly
over all dimensions. Corollary~\ref{cor:thresholds} and the
example following it give these rank guarantees.

\section{The extremal problem}\label{sec:results}

Even a rank-one change in the input can change the square root by
a matrix of arbitrarily large rank. We measure the two ranks separately.
The input rank is at most \(r\), and the approximation rank is at most
\(k-1\).

Let \(A,B\) be finite positive semidefinite matrices of the same size,
over \(\R\) or \(\C\). Write \(D=A-B\), \(Y=\sqrt A-\sqrt B\) and
list singular values in decreasing order, appending zeros. Fix
\[
 r\ge1,\qquad n\ge1,\qquad 1\le p\le r,\qquad
 k=r(n-1)+p,\qquad q=1-p/r .
\]
For a symmetric gauge norm \(\gggauge\) on \(\R^r\), normalized by
\(\gggauge(\mathbf 1)=1\), put
\[
 N(D)=\gggauge(s_1(D),\ldots,s_r(D)),\qquad
 C_{r,n,p}(N)=\sup\{s_k(Y):\rank D\le r,\ N(D)\le1\}.
\]
The dimension is unrestricted. This normalization includes the
operator norm and the normalized Schatten norms
\(N_a(D)=(\tr |D|^a/r)^{1/a}\), \(1\le a<\infty\), on the indicated
rank class. Write \(C_n=C_{1,n,1}\). There is only one normalized
gauge at rank one.

Put \(d_n=C_n^{-2}\) and \(d_0=0\). We use the parameter \(m\)
for complete elliptic integrals, so for \(m<1\)
\[
 \KE(m)=\int_0^{\pi/2}\frac{\dd v}{\sqrt{1-m\sin^2 v}},\qquad
 \EE(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2 v}\dd v .
\]
\begin{thm}[Elliptic formula]\label{thm:scalar}
Let \(h=\sqrt{16n-9}\) and take the unique \(0<m<1/2\) such that
\begin{equation}\label{eq:modulus}
 \KE(1-m)=h\KE(m).
\end{equation}
Write \(\KE=\KE(m)\), \(\EE=\EE(m)\), and
\(c=1/(4\sqrt{m(1-m)})\). Then
\begin{equation}\label{eq:scalar}
 d_n=\frac c4\left[h\left(\frac{\EE}{\KE}-\frac12\right)
                         -\frac{\pi}{4\KE^2}\right].
\end{equation}
An optimum exists in dimension \(n\). At unit output threshold the
first \(n\) output singular values in any least-cost pair are unique.
They satisfy \(x_1>\cdots>x_n=1\) and
\begin{equation}\label{eq:sum}
 \sum_{i=1}^n x_i=\frac{1+\sqrt{1+2c}}4 .
\end{equation}
Each \(x_j>1\) is determined by the real integral equation
\eqref{eq:node} below.
\end{thm}

The period ratio decreases from infinity to one on \(0<m<1/2\),
so \eqref{eq:modulus} is unambiguous. For example \(C_1=1\) and
\(C_2=0.1283128088165184\ldots\). For \(n=2\), \(x_1=u^2\)
where \(u>1\) solves \(u(u-1)^2=1\), as one obtains by direct
differentiation of \eqref{eq:cost}.

\begin{thm}[Uniform correction]\label{thm:unif}
As \(n\to\infty\),
\begin{equation}\label{eq:ratio}
 \frac{C_{r,n,p}(N)}{C_n}
   =1+\frac{\pi q}{2\sqrt n}+O(q^{2/3}/n) .
\end{equation}
The constant is absolute, including when \(r,p,N\) vary with \(n\).
The same estimate holds if the update is required to be an
orthogonal projection of rank \(r\), even over \(\R\).
\end{thm}

For example, for the operator norm the two positions \(2n-1,2n\)
at rank two differ on the scale \(C_n/\sqrt n\), with limiting
coefficient \(\pi/4\). In general the relative gain in
\eqref{eq:ratio} is asymptotic to \(\pi q/(2\sqrt n)\) whenever
\(qn^{3/2}\to\infty\). This covers all \(p<r\) if \(r=o(n^{3/2})\).
For instance, at \(r=n\), \(p=n-1\), the ratio is
\(1+\pi/(2n^{3/2})+O(n^{-5/3})\).

For \(X_n=\pi\sqrt{n-9/16}\), Theorem~\ref{thm:scalar} gives
\begin{equation}\label{eq:exp}
 C_n=\sqrt{\frac{32\pi}{X_n-1/2}}\,\ee^{-X_n}
   \left(1+\frac{2X_n+1}{X_n-1/2}\ee^{-4X_n}
                       +O(\ee^{-8X_n})\right).
\end{equation}
Combining the two theorems yields, uniformly,
\begin{equation}\label{eq:full}
 \frac{C_{r,n,p}(N)}{4\sqrt2\, n^{-1/4}\ee^{-\pi\sqrt n}}
 =1+\left(\frac{9\pi}{32}+\frac{1}{4\pi}+\frac{\pi q}{2}\right)
                                  n^{-1/2}+O(n^{-1}).
\end{equation}

\begin{thm}[Terminal equality]\label{thm:terminal}
For the operator norm there are absolute constants \(0<c_*<1<C\) such that
\begin{equation}\label{eq:window}
 \frac{r-p}{r}\le \frac{c_*}{n^{3/2}}
 \quad\Longrightarrow\quad C_{r,n,p}(\norm{\cdot})=C_n .
\end{equation}
Let \(w_n(r)\) count the positions \(1\le p\le r\) where equality
holds. They form a terminal interval with
\begin{equation}\label{eq:length}
 \left\lfloor c_*r n^{-3/2}\right\rfloor+1
 \le w_n(r)\le\left\lceil Cr n^{-3/2}\right\rceil .
\end{equation}
The limit
\[
 \delta_n=\lim_{r\to\infty}\frac{w_n(r)}r
         =\inf_{r\ge1}\frac{w_n(r)}r
\]
satisfies \(c_* n^{-3/2}\le\delta_n\le C n^{-3/2}\). More precisely,
\begin{equation}\label{eq:strict}
 q\ge C n^{-3/2}\quad\Longrightarrow\quad
             C_{r,n,p}(\norm{\cdot})> C_n .
\end{equation}
For \(7\le n\le13\),
\begin{equation}\label{eq:half}
 w_n(r)=\lceil r/2\rceil,\qquad \delta_n=1/2 .
\end{equation}
At order seventeen, \(w_{17}(r)=\lceil r/3\rceil\) and
\(\delta_{17}=1/3\). At rank three,
\[
 C_{3,n,2}(\norm{\cdot})=C_n\quad(1\le n\le15),\qquad
 C_{3,n,2}(\norm{\cdot})>C_n\quad(n\ge17).
\]
The same assertions hold with the update restricted to
positive semidefinite matrices or to rank-\(r\) projections.
\end{thm}

At the penultimate position \(p=r-1\) there is a strict gain for
\(2\le r\le n^{3/2}/C\), and exact equality for
\(r\ge n^{3/2}/c_*\), \(r\ge2\). For every finite Schatten exponent
\(a\ge1\), a direct sum gives a strict gain at every \(p<r\)
(Corollary~\ref{cor:ends}). By \cite[Theorem~1.2]{H},
\(w_n(r)=r\) through order six and \(w_n(r)\le\lceil r/2\rceil\)
thereafter. Thus \eqref{eq:half} completes the count through
order thirteen. For \(14\le n\le16\), Theorem~\ref{th:updates}
below gives the bounds
\[
 \lceil\eta_n r\rceil\le w_n(r)\le\lceil r/2\rceil,\qquad
 (\eta_{14},\eta_{15},\eta_{16})=(2/5,6/17,1/3).
\]
For \(n\ge17\) it gives \(w_n(r)\le\lceil r/3\rceil\), so
\(\delta_n\le1/3\). At rank three only position \(47\) of
order sixteen remains undecided.
The existence and value
of a limit for \(n^{3/2}\delta_n\) remain open.

\begin{cor}[Sharp uniform error]\label{cor:sharpq}
For the operator norm put
\[
 U_\rho(n)=\sup_{1\le p<r}q^{-\rho}
 \left|\frac{C_{r,n,p}(\norm{\cdot})}{C_n}
                -1-\frac{\pi q}{2\sqrt n}\right|.
\]
As \(n\to\infty\),
\[
 U_\rho(n)\asymp_\rho
 \begin{cases}
 n^{-1},&0\le\rho\le 2/3,\\
 n^{-2+3\rho/2},&2/3\le\rho\le1 .
 \end{cases}
\]
For \(\rho>1\) the supremum is infinite at each \(n\).
In particular the largest power of \(q\) that allows a uniform
\(O(1/n)\) bound in \eqref{eq:ratio} is \(2/3\).
\end{cor}
\begin{proof}
Write \(\Delta_n=1-d_{n-1}/d_n\). By direct sums and the trace
bound \eqref{eq:lower} below, the ratio lies between one and
\((1-q\Delta_n)^{-1/2}\). Since \(\Delta_n=O(n^{-1/2})\), the
absolute error before weighting is \(O(q/\sqrt n)\). Combine
this with \eqref{eq:ratio} and split at \(q=n^{-3/2}\) for the
upper bounds.

Take \(r=\lceil 2n^{3/2}/c_*\rceil\), \(p=r-1\).
By \eqref{eq:window} the absolute error is exactly
\(\pi q/(2\sqrt n)\). This gives the lower bound for
\(2/3\le\rho\le1\), and letting \(r\) increase further at fixed
\(n\) proves divergence for \(\rho>1\).
For \(0\le\rho\le2/3\) take \(r=2,\ p=1\). Expanding
\eqref{eq:exp} at two consecutive orders gives
\[
 \Delta_n=\frac\pi{\sqrt n}+\frac{1-\pi^2}{2n}+O(n^{-3/2}),\qquad
 (1-\Delta_n/2)^{-1/2}
 =1+\frac{\pi}{4\sqrt n}+\frac{4-\pi^2}{32n}+O(n^{-3/2}).
\]
The coefficient of \(n^{-1}\) is negative, proving the other
lower bound.
\end{proof}

\subsection*{Minimum approximation rank}\label{sec:budget}
For \(\tau>0\), let \(L_{r,N}(\tau)\) be the least integer \(\ell\ge0\)
such that every admissible pair admits a matrix \(X\) of rank at most
\(\ell\) with \(\norm{Y-X}\le\tau\). The output error always uses the
operator norm. Only the input
constraint \(N(D)\le1\) varies. The singular value truncation
principle \cite{EY} gives error \(s_{\ell+1}(Y)\). Indeed, truncation
achieves this value. For the reverse bound, the first \(\ell+1\) right singular vectors
span a space meeting \(\ker X\) nontrivially when the dimension
exceeds \(\ell\). A unit vector in that intersection gives the lower
bound. In dimension at
most \(\ell\) the error is zero.

\begin{cor}[Rank thresholds]\label{cor:thresholds}
Write \(L_{r,\op}\) for the operator norm input constraint. Then
\[
 L_{r,\op}(C_n)=rn-w_n(r),\qquad
 L_{r,N_a}(C_n)=rn-1\quad(1\le a<\infty).
\]
More generally, set \(C_0=+\infty\). For \(C_n\le\tau<C_{n-1}\), put
\[
 \theta=\frac{\tau^{-2}-d_{n-1}}{d_n-d_{n-1}}.
\]
Every normalized input norm in our class satisfies
\[
 r(n-1)\le L_{r,N}(\tau)
 \le r(n-1)+\lceil r\theta\rceil-1 .
\]
The upper bound is exact for the normalized trace norm \(N_1\).
\end{cor}

\begin{proof}
The costs \(d_n\) increase strictly by Proposition~\ref{prop:convex}.
The last position of each group has sharp value \(C_n\) for all
the input norms. Indeed, take \(r\) copies of a scalar optimizer
for the lower bound and use \eqref{eq:lower} at \(p=r\) for the
upper bound, as in \cite[Theorems~1.1 and 1.2]{M}. Thus the first
index at which the sharp value is at most \(\tau\) lies in group
\(n\). At tolerance \(C_n\), Theorem~\ref{thm:terminal} places
this index at \(rn-w_n(r)+1\) for the operator norm.
Corollary~\ref{cor:ends} places it at \(rn\) for finite Schatten
exponents. The approximation rank is one less than the index.

For a general tolerance in the stated range, \eqref{eq:lower} gives
\[
 C_{r,n,p}(N)^{-2}\ge d_{n-1}+\frac pr(d_n-d_{n-1}).
\]
The right side first reaches or exceeds \(\tau^{-2}\) at
\(p=\lceil r\theta\rceil\). For \(N_1\), equality holds by the
trace formula of \cite[Theorem~1.1]{M}. Equivalently, at unit
output threshold take \(p\) scalar blocks of order \(n\) and
\(r-p\) of order \(n-1\), with order zero denoting an empty block.
Their total trace cost divided by \(r\) equals the right side.
\end{proof}

\smallskip
\noindent\textbf{The opening comparisons.}
With \(r=3\), Theorem~\ref{thm:terminal} gives \(w_7(3)=2\)
and \(w_{17}(3)=w_{31}(3)=1\). The minimum ranks at the three
tolerances are \(19\), \(50\) and \(92\), respectively.
At \(C_{17}\), Lemma~\ref{lem:direct} supplies a rank-three
example with fifty singular values strictly above the tolerance.
The projection estimate in Theorem~\ref{th:width} precludes a
fifty-first. For a numerical lower bound at position \(19\),
combine the 13-dimensional rank-two example of
\cite[Proposition~9.1]{H} with a six-dimensional rank-one optimizer.
At unit output threshold both input costs are below \(623057.3\),
since \(d_6<156631\). The operator norm of the direct sum is the
larger cost. Scaling to unit input norm gives
\[
 M_{19}>\frac{1}{\sqrt{623057.3}}>C_7=M_{20}=M_{21}.
\]
The enclosures in Appendix~\ref{sec:checks} give
\(C_8<0.001<C_7\) and \(0.23612<\theta<0.23613\) at
\(\tau=0.001\), \(n=8\). Hence \(L_{r,N}(0.001)=7r\) for every
\(1\le r\le4\), since \(\lceil r\theta\rceil=1\).
In particular \(M_{21}>0.001\), whereas
\[
 M_{22}\le\sqrt{\frac{3}{2d_7+d_8}}<0.000931 .
\]
At \(r=5\) the normalized trace norm requires rank \(36\) since
\(\lceil5\theta\rceil=2\). Thus the guarantee \(7r\) for all input
norms stops at \(r=4\). At the looser tolerance \(C_7\) and \(r=5\),
the operator norm requires rank \(35-\lceil5/2\rceil=32\) and the
normalized trace norm requires \(35-1=34\).

\subsection*{Previous results}
Beckermann and Townsend \cite[Theorem~2.1]{BT} bound singular values
using a low-rank displacement and rational separation of spectral
sets. Shmueli, Drineas and Avron \cite[Theorem~3]{SDA} give a
relative bound for square root updates with spectral information
about the two positive definite matrices. Here the scale is set by
the input norm alone. No lower spectral cutoff is imposed on either
matrix. The fixed-node scalar minimization below is a weighted
Cauchy problem related to the single-input design of Chen and
Belabbas \cite[Theorem~1]{CB}.

The rank-one equivalent \(C_n\sim4\sqrt2\,n^{-1/4}\ee^{-\pi\sqrt n}\)
and the first strict rank-two gain were obtained in
\cite[Theorems~1.1 and 1.2]{H}.
For general fractional powers, \cite[Theorem~1.1]{J} compares
three approximation errors up to multiplicative constants,
uniformly in the rank. At the square root its singular-value
estimate gives the order of magnitude throughout each group.
The exact trace cost and the identity
\(C_{r,n,r}(\norm{\cdot})=C_n\) were obtained in
\cite[Theorems~1.1 and 1.2]{M}. The trace cost bounds the
operator norm problem from one side. To reach the first correction
we need a nearly scalar update on the input space, including
for unbounded \(r\).

\subsection*{Method}
The scalar optimum leads to a rational interpolation identity.
We use reflection in the spectral variable to construct a
single-valued incomplete elliptic integral in the upper half-plane. On one part of
the boundary its imaginary part records \(2n-1\) crossings in
units of a quarter period. On another part it records half of an
integral between adjacent branch points. Combining the count with
\eqref{eq:ab} and \eqref{eq:periods} gives
\[
 1+\left(\frac{\KE(1-m)}{\KE(m)}\right)^2=8(2n-1).
\]
For example, the seventh position gives 13 crossings and a period
ratio of \(\sqrt{103}\). A second coefficient at the fixed endpoint
determines the cost. Sections~\ref{sec:finite}--\ref{sec:asymp}
carry out this argument.

A change of the scalar phase moves the sites of an optimal
design. A separate phase for each input direction allows several
columns to use a common site. Two matrix factors in a tangential
interpolant keep control of all rows at once. Rotating two columns
at different phases transfers a fraction of the input cost between
them. The transfer is cubic in the phase change. A sequence of
balanced splits distributes this cost with a summable relative
error. Sections~\ref{sec:phase}--\ref{sec:hardy} give this proof.

For equality we compare a proposed improvement with the scalar
optimizer. A price change bounds the part of a design outside the
optimal scalar space. A second compression forces many eigenvalues
of an auxiliary operator above one. A path of rectangular
contractions lets us impose exact range constraints on a matrix
square root test. Its cost is bounded by the number of constraints
and is independent of the length of the path. We combine the
resulting trace bound with a count on separate spectral subspaces
of a one-dimensional energy form.
Sections~\ref{sec:prices}--\ref{sec:count} give this argument.

In Section~\ref{sec:extend} a perturbation of the scalar optimum
turns the same auxiliary eigenvalues into new input directions.
Two Schur complements give the positive index of the resulting
quadratic form.
Section~\ref{sec:three} uses this construction at rank three
for \(n\ge31\). Sections~\ref{sec:transition}--\ref{sec:scalar}
give the projection argument and finite certificates for the
remaining transition bounds. They also determine the dimension
needed for simultaneous approximation at order seventeen.
Appendix~\ref{sec:appendix} supplies the finite trace reduction.
Appendix~\ref{sec:finitegroups} proves \eqref{eq:half} by a joint
compression of the original and auxiliary operators.

\section{From updates to nodes}\label{sec:finite}

By homogeneity \(E_{r,n,p}(N)=C_{r,n,p}(N)^{-2}\) is the infimum
of \(N(D)\) under the same rank constraint and \(s_k(Y)\ge1\).
We use
\begin{equation}\label{eq:norms}
 \frac1r\tr|D|\le N(D)\le\norm D .
\end{equation}
The first inequality averages the \(r\) coordinates over permutations.
The second follows from coordinatewise monotonicity of a symmetric
gauge norm. Here and below \(\norm{\cdot}\) is the operator norm.

We can restrict to \(A\ge B\). Indeed, write
\(D=D_+-D_-\) for the positive and negative parts and put
\(C=A+D_-=B+D_+\).
Then \(\sqrt C-\sqrt B\ge Y\) and
\(\sqrt C-\sqrt A\ge-Y\), by monotonicity of the square root.
The two positive differences together therefore have at least as many
eigenvalues above any positive threshold, including equality, as \(Y\)
has singular values there. The direct sum update \(D_+\oplus D_-\)
preserves the nonzero input singular values. In the operator norm
unit ball we can further increase a positive update to an orthogonal
projection of rank \(r\), padding the space with zeros if necessary.
Monotonicity applies again.

\subsection{Positive updates}
For \(k\) real nodes \(x_i\ge1\) and vectors \(u_i\in\F^r\),
where \(\F=\R\) or \(\C\), set
\begin{equation}\label{eq:test}
 G(x,y)=\frac{2}{\sqrt{xy}(x+y)},\qquad
 Z=[G(x_i,x_j)u_i^*u_j]_{i,j=1}^k,\qquad J=\sum_i u_iu_i^* .
\end{equation}
A design with \(Z\ge I\) realizes \(s_k(Y)\ge1\) at input cost
\(N(J)\). Indeed, take \(H=\diag(x_i)\),
\(M_{ij}=u_i^*u_j/(x_i+x_j)\). Then \(M\ge H/2\), so
\[
 A=(M+H/2)^2,\qquad B=(M-H/2)^2
\]
give \(Y=H\) and \(D=[u_i^*u_j]\). Conversely, for a positive
update \(D=UU^*\), compress \(Y\) to \(k\) orthonormal eigenvectors
at eigenvalues \(x_i\ge1\). In this basis the compression \(M\)
of \((\sqrt A+\sqrt B)/2\) satisfies \(M\ge H/2\). Since
\(D=((\sqrt A+\sqrt B)/2)Y+Y((\sqrt A+\sqrt B)/2)\),
the compressed rows \(u_i^*\) of \(U\) give \eqref{eq:test}
with \(Z\ge I\) and \(J\le U^*U\).

\subsection{The scalar cost}
For distinct nodes \(x_1>\cdots>x_j\ge1\) put
\begin{equation}\label{eq:cost}
 \begin{aligned}
 v_i&=\log x_i,& \ell_i&=\prod_{h\ne i}\frac{x_i+x_h}{|x_i-x_h|},
       & b_i&=x_i\ell_i,\\
 K(v)&=\sech(v/2),& \mu_i&=b_i\sum_h K(v_i-v_h)b_h,
       & F&=\sum_i\mu_i .
 \end{aligned}
\end{equation}
Then \(d_j=\min F\), and at fixed nodes the positive scalar choice
\(u_i=\sqrt{\mu_i}\) minimizes the cost. To see this, put
\(G_X=[G(x_i,x_h)]\), \(\sigma_i=(-1)^{i-1}\).
Repeated nodes are impossible at rank one. Removing phases,
\(Z\ge I\) is equivalent to \(\diag(u_i^2)\ge G_X^{-1}\).
The Cauchy determinant gives
\[
 (G_X^{-1})_{ih}=\sigma_i\sigma_h b_i b_h K(v_i-v_h).
\]
Testing on \(\sigma\) gives the lower bound \(F\), and
\(\diag(\mu_i)-G_X^{-1}\) is positive semidefinite since conjugation
by \(\diag(\sigma_i)\) makes it a weighted graph Laplacian.
This proves the claim.

The terms \(b_i^2\) bound the nodes and exclude collisions on
bounded sublevels. The minimum exists and \(x_j=1\) by quadratic
homogeneity. These reductions are as in \cite{H,M}. Uniqueness also follows from
the integral equation in Section~\ref{sec:ratio}.

\subsection{Which lower bound is needed}
Appendix~\ref{sec:appendix} gives the finite inequality
\begin{equation}\label{eq:discrete}
 \tr|D|\ \ge\
     \min_{\substack{j_1+\cdots+j_r=k\\j_i\ge0}}\sum_{i=1}^r d_{j_i}
   \qquad (\rank D\le r,\ s_k(Y)\ge1).
\end{equation}
The \(j_i\) are integers. The general allocation theorem
\cite[Theorem~2.1]{M} evaluates this minimum at all orders.
We give another evaluation using the elliptic formula and
a convex interpolation of the scalar costs.
\section{The scalar interpolation identity}\label{sec:interp}

Fix a minimizing \(n\)-tuple in \eqref{eq:cost}. Write
\(S=\sum_i x_i\) and \(c=8S^2-4S\ge4\).
We will recover \(c\) from the boundary data of an elliptic integral.

Define
\[
 B_0(z)=\prod_i\frac{z-x_i}{z+x_i},\qquad
 W(z)=z^2+(4S-1)z+c,
\]
\begin{equation}\label{eq:RW}
 R(z)=\sum_i\frac{2\sigma_i\mu_i}{\sqrt{x_i}(z+x_i)}
   =B_0(z)\sum_i\frac{2\sqrt{x_i}b_i}{z-x_i}.
\end{equation}
Both forms interpolate \(R(x_i)=\sigma_i\sqrt{x_i}\), with the same
denominator and numerator degree at most \(n-1\). For the first form
this follows from the inverse in Section~\ref{sec:finite}. For the
second use \(B_0'(x_i)=\sigma_i/(2b_i)\). As in \cite{H},
\begin{equation}\label{eq:identity}
 z-R(z)^2=\frac{W(z)}{z-1} B_0(z)^2 .
\end{equation}
For a proof, let \(K_0=[1/(x_i+x_j)]\),
\(\omega_i=\sigma_i\sqrt{x_i}\) and \(\alpha=K_0^{-1}\omega\).
Then \(F=\omega^*K_0^{-1}\omega/2\),
\(\alpha_i=2\sigma_i\mu_i/\sqrt{x_i}\). Differentiation gives
\begin{equation}\label{eq:deriv}
 \partial_i F=\alpha_i\left(\frac{\sigma_i}{2\sqrt{x_i}}-R'(x_i)\right).
\end{equation}
It vanishes for \(i<n\). Hence the numerator on the left of
\eqref{eq:identity}, over \(\prod_i(z+x_i)^2\), is divisible by
\((z-1)\prod_{i<n}(z-x_i)^2\). The quotient is monic quadratic.
Comparing through \(z^{-2}\) in
\(1-R^2/z=W B_0^2/(z(z-1))\), with
\(\log B_0^2=-4S/z+O(z^{-3})\) at infinity, gives the stated \(W\).

At the fixed endpoint, Euler's identity and \eqref{eq:deriv} give
\[
 2d_n=\partial_nF=\mu_n(1-2\sigma_n R'(1)).
\]
By differentiation of \eqref{eq:identity} the last parenthesis is
\(W(1)B_0'(1)^2=2S^2/\ell_n^2\). Write
\(J_0(z)=R(z)/B_0(z)\). Formula \eqref{eq:RW} gives
\(\mu_n=-\ell_n J_0(-1)\), and \eqref{eq:identity} gives
\(J_0(-1)^2=W(-1)/2=(2S-1)^2\).
Consequently
\begin{equation}\label{eq:beta}
 \beta=S/\ell_n,\qquad d_n=S(2S-1)\beta=c\beta/4 .
\end{equation}
Our two unknowns are \(c\) and \(\beta\).
\section{An Abelian integral with prescribed boundary values}\label{sec:abel}

For \(t\) in the upper half-plane take \(z=\sqrt t\) in the first
quadrant, and put
\[
 \lambda=\frac{c^2}{t(1-t)},\qquad
 X=\frac{R(z)^2}{z},\qquad X_-=-\frac{R(-z)^2}{z}.
\]
Since \(B_0(-z)=B_0(z)^{-1}\) and \(W(z)W(-z)=z^4-z^2+c^2\),
\eqref{eq:identity} gives
\begin{equation}\label{eq:reflection}
 1-X=\frac{B_0(z)^2W(z)}{z(z-1)},\qquad (1-X)(1-X_-)=1-\lambda .
\end{equation}
In particular \(X-\lambda=-X_-(1-X)\), so
\begin{equation}\label{eq:xl}
 1-X/\lambda=\frac{J_0(-z)^2 W(z)(z+1)}{c^2}.
\end{equation}
The simple fractions in \(J_0\) have positive residues.
Thus \(J_0\) has no nonreal zero. The roots of \(W\) have negative
real part. It follows that \(X\) is finite and avoids \(0,1,\lambda\)
in the upper half-plane. The only collision of branch points there
is \(\lambda=1\) at
\[
 t_*=\tfrac12+\ii\sqrt{c^2-\tfrac14}.
\]

\begin{lem}\label{lem:single}
The germ at large positive \(t\) defined by
\begin{equation}\label{eq:incomplete}
 \Ab(t)=\int_0^{X(t)}
    \frac{\dd u}{\sqrt{u(1-u)(u-\lambda(t))}},
\end{equation}
using the positive square root along the interval, extends to a
single-valued holomorphic function on the upper half-plane.
\end{lem}
\begin{proof}
Away from \(t_*\) the four branch points \(0,1,\lambda,\infty\)
are distinct and the moving endpoint misses them. Thus the germ
continues along every path there. One can cover a compact path by
finitely many parameter neighborhoods on which the moving points
stay in disjoint disks. Deform the integration arc with the points
inside those disks. At the initial point use \(u=v^2\), and along
the rest of each arc continue the square root. This gives local
holomorphic integrals, with a final short arc to the variable endpoint.

It suffices to construct one continuation regular at \(t_*\).
Initially the change \(u=Xv^2\) gives
\begin{equation}\label{eq:straight}
 \Ab(t)=2\sqrt{\frac{X}{-\lambda}}\int_0^1
       \frac{\dd v}{\sqrt{1-Xv^2}\sqrt{1-Xv^2/\lambda}} .
\end{equation}
Travel from a large positive point along a circle about zero in the
upper half-plane to \(\Real t=1/2\), then vertically down to \(t_*\).
Here \(z=b\ee^{\ii\eta}\), \(b^2\ge c\ge4S^2\),
\(0\le\eta\le\pi/4\), and \(\Real z>1\). With continuous arguments,
\[
 0\le\arg B_0(z)
  =\sum_i\arctan\frac{2b x_i\sin\eta}{b^2-x_i^2}
  \le\frac{2bS\sin\eta}{b^2-S^2}\le\frac{2\sqrt2}3 .
\]
Also \(0\le\arg W(z)\le2\eta\) and
\(\eta\le\arg(z-1)<\pi/2\). Hence \eqref{eq:reflection} gives
\(-3\pi/4<\arg(1-X)\le4\sqrt2/3\).
The sum \(-J_0(-z)\) of positive multiples of \(1/(z+x_i)\)
has argument in \([-\eta,0]\). By \eqref{eq:xl},
\(-2\eta\le\arg(1-X/\lambda)\le3\eta\).
Consequently the principal roots inside \eqref{eq:straight} are
regular throughout this path and in a neighborhood of its endpoint.
The outer root is continued from positive values and is nonzero
there. Thus \(t_*\) is regular along this continuation.
A small circle reached on this path generates the fundamental group
of the punctured half-plane. Its continuation fixes the germ, proving
the claim by monodromy.
\end{proof}

\subsection{The positive boundary}
On \(t>1\) choose a continuous real angle \(\phi\) by
\[
 \sin\phi=\frac{R(z)}{\sqrt z},\qquad
 \cos\phi=B_0(z)\sqrt{\frac{W(z)}{z(z-1)}},\qquad
 \phi(+\infty)=0 .
\]
Equation \eqref{eq:identity} makes this possible. With this angle
the continuation is real and satisfies
\begin{equation}\label{eq:angle}
 \Ab(t)=2\int_0^{\phi(t)}
                \frac{\dd v}{\sqrt{\sin^2 v-\lambda(t)}} .
\end{equation}
Indeed the substitution \(u=\sin^2 v\) gives the identity initially,
and the right side is locally analytic even where \(\sin\phi\)
or \(\cos\phi\) vanishes. As \(t\) decreases from infinity,
\(\cos\phi\) vanishes only at \(x_j^2\). At an interior such point
\(\sin\phi=\sigma_j\) and \(B_0'(x_j)=\sigma_j/(2b_j)\), so the
angle crosses in the increasing direction. This gives
\(\phi(x_j^2)=(j-1/2)\pi\). At \(1\) the limiting cosine is zero.
The sine there has the opposite sign to that at the preceding node
and selects \((n-1/2)\pi\), also valid for \(n=1\).

Put \(s=t-1\). By the cosine formula, \(W(1)=8S^2\) and
\eqref{eq:beta},
\begin{align}
 \phi(1+s)&=(n-\tfrac12)\pi-\beta\sqrt s+O(s^{3/2}),\notag\\
 \Ab(1+s)&=\frac{(2n-1)\pi}{c}\sqrt s-\frac{2\beta}{c}s
                       +O(s^{3/2}).\label{eq:atone}
\end{align}
The square root is positive for \(s>0\). Continuing above 1 to
\(0<t<1\) makes it positive imaginary. Here \(1<X<\lambda\) by
\eqref{eq:reflection}--\eqref{eq:xl}. We obtain
\(\phi=(n-1/2)\pi-\ii\arcosh\sqrt X\), with the real positive
inverse hyperbolic cosine. In \eqref{eq:angle} integrate first
along the real axis and then vertically. The reciprocal square root
is positive imaginary on both segments, so only the real segment
contributes to the imaginary part. In particular
\begin{equation}\label{eq:gpositive}
 \Imag\Ab(t+\ii0)=(2n-1)\,\frac{2\KE(1/\lambda)}{\sqrt\lambda}
             \qquad (0<t<1).
\end{equation}

\subsection{The negative boundary}
At \(t<0\), \(z\) is positive imaginary and
\(X_-=\overline X\). Hence \(|1-X|=\sqrt{1-\lambda}=:a_0>1\).
On the circle \(u=1-a_0\ee^{\ii v}\) we have
\(u-\lambda=-(1-u)\bar u\). The differential in
\eqref{eq:incomplete} is therefore real along this circle.
Start a comparison path from 0 to \(u_0=1-a_0\in(\lambda,0)\)
and continue along the circle to \(X\). The length in the imaginary
direction of the full real interval is
\[
 J_*=\int_\lambda^0\frac{\dd u}{\sqrt{(-u)(1-u)(u-\lambda)}}
     =2\KE(\lambda).
\]
The involution \(u\mapsto(\lambda-u)/(1-u)\) exchanges the endpoints,
fixes \(u_0\), and preserves the absolute differential by substitution.
Thus the comparison path contributes \(\pm J_*/2\) to the imaginary
part.

Choose the lift of the comparison path ending on the same sheet
as the continued integral. Their difference is a period. On the
double cover branched at \(\lambda,0,1,\infty\), the lifts going
out and back on opposite sheets over \([\lambda,0]\) and \([0,1]\)
give a homology basis. Indeed the cover has genus one and these
cycles have intersection number \(\pm1\), seen in the local coordinate
\(\sqrt u\) at zero. Their periods are purely imaginary of magnitude
\(2J_*\) and real, respectively. Hence
\(\Imag\Ab/J_*\in\{\pm1/2\}+2\Z\). The boundary values are locally
continuous since the circle misses the branch points. The choice
is constant along the negative half-axis.

To fix it let \(\rho=\sum_i2\sqrt{x_i}b_i\). On large closed upper
semicircles \(X=\rho^2 t^{-3/2}(1+O(|t|^{-1/2}))\) and
\(w=X/(-\lambda)\sim(\rho/c)^2\sqrt t\).
In \eqref{eq:straight} we have
\(|1+w v^2|\gtrsim1+|w|v^2\).
Replacing the first root in the integral by one thus costs
\(O(|X|\log|t|)\) in \(\Ab\). It follows that
\begin{equation}\label{eq:atinfty}
 \Ab(t)=2\arsh\sqrt w+o(1)
      =\log(4\rho^2/c^2)+\tfrac12\Log t+o(1).
\end{equation}
As \(t\to-\infty\) from above the imaginary part tends to
\(\pi/2\), while \(J_*\to\pi\). This proves
\begin{equation}\label{eq:gnegative}
 \Imag\Ab(t+\ii0)=\KE(\lambda)\qquad (t<0).
\end{equation}

\subsection{Two contour identities}
At zero, \(X\sim c/\sqrt t\) by \eqref{eq:identity} and
\(\lambda\sim c^2/t\). On small upper semicircles the continuation
of \(\arcosh\sqrt X\) has bounded imaginary part and real part
\(-\tfrac14\log|t|+O(1)\). Along the straight segment from zero to
\(\phi\) in \eqref{eq:angle}, \(|\sin^2 v|=O(|t|^{-1/2})\),
uniformly smaller than \(|\lambda|\). This segment is admissible
by deformation from the positive boundary and remains so on the
semicircle. Hence \(\Ab(t)=O(\sqrt{|t|}(1+|\log|t||))\).

Let \(g(u)=\Imag\Ab(u+\ii0)\), given by \eqref{eq:gpositive},
\eqref{eq:gnegative} and zero on \(u>1\). Then
\begin{align}
 \int_{-\infty}^1\frac{g(u)}{u(1-u)}\dd u&=0,\label{eq:moment}\\
 \Ab(t)&=\frac{t-1}{\pi}\int_{-\infty}^1
                 \frac{g(u)}{(1-u)(t-u)}\dd u,\qquad t>1 .
                 \label{eq:cauchy}
\end{align}
For \eqref{eq:moment}, integrate \(\Ab(t)/(t(1-t))\) around
the upper half-plane and take imaginary parts. For \eqref{eq:cauchy}
reflect across \((1,\infty)\) and use Cauchy's formula for
\(\Ab(t)/(t-1)\) on the slit plane. The jump of \(\Ab\) is
\(2\ii g\). The estimates at zero, \eqref{eq:atone} and
\eqref{eq:atinfty} justify both contour limits.
\section{The period ratio and the nodes}\label{sec:ratio}

In this section regard \(c>1/2\) as a continuous variable. Set
\begin{align*}
 \BA(c)&=\frac2c\int_0^1
       \KE\!\left(\frac{u(1-u)}{c^2}\right)
       \frac{\dd u}{\sqrt{u(1-u)}},\\
 \BB(c)&=2\int_0^\infty
       \KE\!\left(-\frac{c^2}{v(1+v)}\right)\frac{\dd v}{v(1+v)} .
\end{align*}
Equation \eqref{eq:moment} says that at the minimizing spectrum
\begin{equation}\label{eq:ab}
 (2n-1)\BA(c)=\BB(c)/2 .
\end{equation}

\begin{lem}\label{lem:periods}
Let \(a=1/(4c^2)\), \(m=(1-\sqrt{1-a})/2\),
\(\KE=\KE(m)\) and \(\KC=\KE(1-m)\). Then
\begin{equation}\label{eq:periods}
 c\BA=4\KE^2,\qquad c\BB=\KC^2+\KE^2 .
\end{equation}
\end{lem}
\begin{proof}
Use \((b)_j=b(b+1)\cdots(b+j-1)\), with \((b)_0=1\).
The binomial expansion and a beta integral give
\[
 \KE(y)=\frac\pi2\sum_{j\ge0}\frac{(1/2)_j^2}{(j!)^2}y^j
 \quad(|y|<1),\qquad
 \int_0^1[u(1-u)]^{j-1/2}\dd u=\frac{\pi(1/2)_j}{4^j j!}.
\]
Consequently
\begin{equation}\label{eq:aser}
 c\BA=\pi^2\sum_{j\ge0}\frac{(1/2)_j^3}{(j!)^3}a^j .
\end{equation}
For \(\BB\), use
\(2\KE(-y)=\int_0^1[u(1-u)(1+yu)]^{-1/2}\dd u\).
Mellin inversion of \((1+yu)^{-1/2}\) on
\(\Real s=\sigma\in(0,1/2)\) gives the factor
\(\Gamma(s)\Gamma(1/2-s)/\sqrt\pi\) multiplying \((yu)^{-s}\).
The two beta integrals left are
\[
 \int_0^1\frac{u^{-s}\dd u}{\sqrt{u(1-u)}}
   =\frac{\sqrt\pi\,\Gamma(1/2-s)}{\Gamma(1-s)},\qquad
 \int_0^\infty [v(1+v)]^{s-1}\dd v
   =\frac{\Gamma(s)\Gamma(1-2s)}{\Gamma(1-s)}.
\]
Duplication of the gamma function yields, on an upward line,
\begin{equation}\label{eq:bmel}
 \BB=\int_{(\sigma)} b(s)a^s\frac{\dd s}{2\pi\ii},\qquad
 b(s)=\frac{\Gamma(s)^2\Gamma(1/2-s)^3}{\sqrt\pi\,\Gamma(1-s)} .
\end{equation}
The beta integrals converge absolutely at \(\sigma\). Stirling's
formula gives exponential decay in the imaginary direction for
the Mellin kernel, also after multiplication by any fixed polynomial.
These estimates justify the interchanges, differentiations and
contour shifts below.

Move the line to \(\Real s=1\). At the only intervening pole write
\(s=1/2+w\). Then
\[
 b(s)a^s=-\frac{1}{2cw^3}
   \exp\left(-2\log(16c)\,w+\frac{\pi^2}2w^2+O(w^3)\right).
\]
For example, upon removing the pole, the variable gamma factors are
\(\Gamma(1/2+w)^2\Gamma(1-w)^3/\Gamma(1/2-w)\).
The linear coefficient uses
\(\psi(1/2)-\psi(1)=-2\log 2\), and the quadratic one uses
\(\psi'(1/2)=3\psi'(1)=\pi^2/2\), where
\(\psi=\Gamma'/\Gamma\). The shift to the right subtracts the residue.
Thus
\begin{equation}\label{eq:res}
 c\BB=\log^2(16c)+\pi^2/4+O(c^{-1}) .
\end{equation}

Write \(T=a\,\mathrm d/\mathrm da\), \(\Dif=-c\,\mathrm d/\mathrm dc=2T\).
For \(H=\BA,\BB\) we have
\begin{equation}\label{eq:ode}
 [(\Dif-1)^3-a\Dif^3]H=0,\qquad
 [T^3-a(T+1/2)^3](cH)=0 .
\end{equation}
These are equivalent. The series \eqref{eq:aser} proves the second
for \(\BA\). For \(\BB\) use
\begin{equation}\label{eq:rec}
 \frac{b(s-1)}{b(s)}=\frac{(s-1/2)^3}{(s-1)^3}.
\end{equation}
In \(a\Dif^3\BB\) translate the integration variable by one and move
the new line back to \(\sigma\). The possible pole of \(b(s-1)\)
at \(1\) is canceled by \((s-1)^3\), and \(3/2\) is outside the
strip. This proves the first equation.

The functions \(\KE,\KC\) both solve
\(m(1-m)y''+(1-2m)y'-y/4=0\), as is seen from the series and
reflection. Under \(a=4m(1-m)\) their equation becomes
\[
 T^2 y=u Ty+v y,\qquad u=\frac{a}{2(1-a)},\quad
 v=\frac{a}{16(1-a)} .
\]
A product \(Y\) of two solutions satisfies
\[
 T^3Y=3uT^2Y+(Tu+4v-2u^2)TY+(2Tv-4uv)Y .
\]
Substitution gives the second equation of \eqref{eq:ode}.
The products \(\KE^2,\KE\KC,\KC^2\) are independent since
\(\KC/\KE\) is nonconstant, so they span its solutions on \(0<a<1\).

As \(a\downarrow0\) we have \(\KE=\pi/2+O(m)\) and
\(\KC=\log(4/\sqrt m)+O(m|\log m|)\)
by the complementary expansion \cite[Eq.~19.12.1]{DLMF}.
Here \(m=(16c^2)^{-1}+O(c^{-4})\).
Equations \eqref{eq:aser} and \eqref{eq:res} show that
\(c\BA-4\KE^2\) and \(c\BB-\KC^2-\KE^2\) both tend to zero.
No nonzero combination of the three products can tend to zero,
by their distinct logarithmic orders. This proves \eqref{eq:periods}.
\end{proof}

Putting \eqref{eq:periods} into \eqref{eq:ab} gives
\[
 4n-2=\frac{\BB}{\BA}=\frac{1+(\KC/\KE)^2}{4},
\]
which is precisely \eqref{eq:modulus}. Inverting \(c=8S^2-4S\)
gives \eqref{eq:sum}.

The phase can now be recovered from real data alone. Compute
\(\Ab(t)\) by \eqref{eq:cauchy}, using \eqref{eq:gpositive} and
\eqref{eq:gnegative} with the determined \(c\). For \(j<n\),
\(x_j^2\) is the unique solution on \(t>1\) of
\begin{equation}\label{eq:node}
 \Ab(t)=(2j-1)\frac{2\KE(1/\lambda(t))}{\sqrt{-\lambda(t)}} .
\end{equation}
Indeed the right side is the value of \eqref{eq:angle} at upper
limit \((j-1/2)\pi\). For fixed \(t\) the integral is strictly
increasing in its upper limit, and the angle takes that value at
exactly one node. A minimizer exists by Section~\ref{sec:finite}
and every minimizer obeys the same equations. Compression to the
first \(n\) output singular directions in the rank-one problem
therefore gives the same list even if the original dimension is larger.
\section{Recovering the cost}\label{sec:cost}

\subsection{The linear term at the endpoint}
For variable \(c>1/2\) define
\begin{align*}
 H(u)&=\frac{2\sqrt u}{c}\KE\!\left(\frac{u(1-u)}{c^2}\right),\\
 \BA_1&=\int_0^1\frac{H(u)-H(1)}{(1-u)^{3/2}}\dd u-2H(1),\\
 \BB_1&=2\int_0^\infty\KE\!\left(-\frac{c^2}{v(1+v)}\right)
                           \frac{\dd v}{(1+v)^2}.
\end{align*}
At the minimizing \(c\), the part of \eqref{eq:cauchy} from the
negative half-axis contributes \(\BB_1 s/(2\pi)+o(s)\) to
\(\Ab(1+s)\), by dominated convergence. The part from \((0,1)\) is
\[
 \frac{2n-1}{\pi}s\int_0^1
              \frac{H(u)\dd u}{\sqrt{1-u}(1-u+s)} .
\]
For the constant integrand \(H(1)=\pi/c\) the factor from the kernel
including \(s\) is \(2\sqrt s\arctan(1/\sqrt s)=\pi\sqrt s-2s+O(s^2)\).
The remaining numerator vanishes to first order at 1, so its linear
coefficient follows by dominated convergence. Comparing with
\eqref{eq:atone} and using \eqref{eq:ab} gives
\begin{equation}\label{eq:beta1}
 \beta=-\frac{c}{4\pi}\left(\BB_1+\frac{\BB}{\BA}\BA_1\right).
\end{equation}

\begin{lem}\label{lem:op}
For all \(c>1/2\) let
\(\DifP=2(a-1)\Dif^2+2\Dif-1\), with \(a,\Dif\) as above. Then
\begin{equation}\label{eq:opp}
 \BA_1=\DifP\BA,\qquad \BB_1=-\DifP\BB .
\end{equation}
\end{lem}
\begin{proof}
Compared with \(\BA\), the \(j\)th beta integral for \(\BA_1\)
has the extra factor \(u/(1-u)\). For \(j\ge1\) the ratio is
\((j+1/2)/(j-1/2)\). The series for these terms can be integrated
since its tail vanishes at least linearly at 1. For \(j=0\) the
finite part is
\[
 \lim_{\epsilon\downarrow0}
 \left(\int_0^{1-\epsilon}\frac{\sqrt u}{(1-u)^{3/2}}\dd u
                    -\frac{2}{\sqrt\epsilon}\right)=-\pi ,
\]
by \(u=\sin^2 v\), giving the same ratio \(-1\).
With \(s=j+1/2\), the operator \(\Dif\) acts on each term of
\(\BA\) by \(2s\). Using the coefficient ratio in \eqref{eq:aser},
the full multiplier of \(\DifP\) is
\[
 -8s^2+4s-1+8(s-1)^2\frac{(s-1/2)^3}{(s-1)^3}
                 =\frac{s}{s-1}.
\]
The contribution from the preceding term is zero at \(j=0\).
For \(\BB_1\), multiplication of the second beta integrand preceding
\eqref{eq:bmel} by \(v/(1+v)\) gives the ratio \(s/(1-s)\).
By \eqref{eq:rec} the same operator on \eqref{eq:bmel} has multiplier
\(s/(s-1)\) on the original line. The line shift is again valid
because \((s-1)^2 b(s-1)\) is regular at \(1\). This proves both signs.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:scalar}]
Let \(h=\KC/\KE\), \(\delta=1-2m=\sqrt{1-a}\) and
\(M=\BB/\BA=(1+h^2)/4\). We differentiate the functions of \(c\)
before imposing \eqref{eq:ab}, which holds at the selected values.
Equations \eqref{eq:beta1} and \eqref{eq:opp} give
\[
 \begin{aligned}
 \beta&=\frac{c}{4\pi}(\DifP\BB-M\DifP\BA)\\
 &=\frac{\KE^2}{\pi}
   \left[-2\delta^2\big(\Dif^2 M+2(\Dif\log\BA)\Dif M\big)
            +2\Dif M\right].
 \end{aligned}
\]
Since \(\Dif m=a/(2\delta)\), differentiation and Legendre's
relation \cite[Eqs.~19.4.1 and 19.7.1]{DLMF} give
\[
 \Dif\KE=\frac{\EE-(1-m)\KE}{\delta},\qquad
 \Dif h=-\frac{\pi}{2\KE^2\delta}.
\]
Here the modulus in \cite{DLMF} is \(\sqrt m\). Thus
\[
 \begin{aligned}
 \Dif\log\BA &=1+2\Dif\log\KE,&
 \Dif\log(-\Dif h)&=-2\Dif\log\KE+a/\delta^2,\\
 \Dif M&=h\Dif h/2,&
 \Dif^2M&=(\Dif h)^2/2+\Dif M\,\Dif\log(-\Dif h).
 \end{aligned}
\]
Substitution yields
\[
 \begin{aligned}
 \beta&=\frac{\KE^2}{\pi}
 \left[-\delta^2(\Dif h)^2-2\delta^2(1+2\Dif\log\KE)\Dif M\right]\\
 &= -\frac{\pi}{4\KE^2}+h\left(\frac{\delta}{2}
                                      +\delta\frac{\Dif\KE}{\KE}\right)
 = h\left(\frac{\EE}{\KE}-\frac12\right)-\frac{\pi}{4\KE^2}.
 \end{aligned}
\]
Now \eqref{eq:beta} proves \eqref{eq:scalar}.
The weights in \eqref{eq:cost} and the construction after
\eqref{eq:test} realize the extremum.
\end{proof}
\section{Scalar asymptotics and the average cost}\label{sec:asymp}

Put \(X=X_n=\pi h/4\), \(\epsilon=\ee^{-4X}\).
The series of \(\KE\) and \(\EE\) at zero and the complementary
expansion \cite[Eq.~19.12.1]{DLMF} give
\[
 \begin{aligned}
 \KE&=\tfrac\pi2(1+m/4+O(m^2)),&
 \EE/\KE&=1-m/2+O(m^2),\\
 \KC&=\frac{2\KE}{\pi}\log(4/\sqrt m)-m/4+O(m^2).
 \end{aligned}
\]
In the last line the entire logarithmic series is included in
\(2\KE/\pi\). Thus \(4X=\log(16/m)-m/2+O(m^2)\) and
\[
 m=16\epsilon(1-8\epsilon+O(\epsilon^2)),\qquad
 c=\frac{\ee^{2X}}{16}(1+12\epsilon+O(\epsilon^2)).
\]
In \eqref{eq:beta} we have
\(\pi\beta=2X-1+(-32X+8)\epsilon+O(X\epsilon^2)\). Hence
\[
 64\pi d_n\ee^{-2X}=2X-1-(8X+4)\epsilon+O(X\epsilon^2).
\]
Taking the inverse square root proves \eqref{eq:exp} and gives
the scalar term in \eqref{eq:full}.

Two further consequences of \eqref{eq:sum} will be useful. Set
\(L=\log S\), \(T=L+\log(8\sqrt2)\). Then
\begin{equation}\label{eq:limitQ}
 T=\log(4\sqrt c)+\arsh(1/\sqrt{2c})
   =X+2\sqrt2\ee^{-X}+O(\ee^{-3X}),\qquad
 \lim_{n\to\infty}(\pi^2 n-T^2)=9\pi^2/16 .
\end{equation}
In particular \(L=\pi\sqrt n+O(1)\).
For a closely related expression the error is much smaller.
Writing \(b_n=\arcosh((4S-1)/\sqrt2)\) gives
\(2b_n=\arcosh(2c)\). Expansion yields
\[
 b_n+\log2=\log(4\sqrt c)-\frac{1}{32c^2}+O(c^{-4})
             =X-2\epsilon+O(\epsilon^2).
\]
Thus \(X^2-(b_n+\log2)^2=4X\ee^{-4X}+O(X\ee^{-8X})\).
At \(n=46\) this residual is about \(1.38\cdot10^{-35}\).
The exact period equation distinguishes the asymptotic relation from
a finite identity.

\begin{prop}[Continuous interpolation of the costs]\label{prop:convex}
Let \(d(y)\) for \(y\ge1\) be the right side of \eqref{eq:scalar}
with \(n=y\). The function is strictly increasing and strictly convex.
If \(H=2\KE/\pi\) and \(a=\EE/\KE-1/2\), then
\begin{equation}\label{eq:dprime}
 d'(y)=\pi c H^2(a^2+1/4).
\end{equation}
In particular, with \(d_0=0\), there is an absolute \(c_0>0\) such that
\begin{equation}\label{eq:second}
 d_{n+1}-2d_n+d_{n-1}\ge c_0 d_n/n\qquad(n\ge1).
\end{equation}
\end{prop}
\begin{proof}
Use \(X=\pi\sqrt{y-9/16}\) as parameter and dots for \(X\)-derivatives.
The differentiation formulas in Section~\ref{sec:cost} and
\cite[\S19.4]{DLMF} give, with \(u=1-2m\),
\[
 \begin{aligned}
 \dot m&=-4m(1-m)H^2,& \dot c/c&=2uH^2,\\
 \frac{\dd}{\dd X}H^{-2}&=4a-2u,&
 \dot a&=2H^2(a^2-ua+1/4).
 \end{aligned}
\]
Differentiate \(4\pi d=c(4Xa-H^{-2})\) to get
\(4\pi\dot d=8X cH^2(a^2+1/4)\). This proves \eqref{eq:dprime}.
At \(y=1\), \(c=4\) by \eqref{eq:sum}. Thus \(m<1/8\) throughout
and \(0<1/2-m\le a\le1/2\) by the defining integrals.
Now \(\dot a>0\) and
\(\frac{\dd}{\dd X}\log(cH^2)=4H^2(u-a)>0\).
Also \(d'(1)>1=d_1-d_0\), so all integer increments increase.
Finally \(d''(y)\sim\pi^2 d(y)/y\) by the same formulas as
\(m\to0\), and \(d(n+t)/d_n\to1\) uniformly for \(|t|\le1\).
Integration against \(1-|t|\) on \([-1,1]\) gives
\eqref{eq:second} for large \(n\). Decreasing \(c_0\) covers the
remaining positive integers.
\end{proof}

\begin{lem}\label{lem:slope}
For all \(n\), uniformly in \(r,p,N\),
\begin{equation}\label{eq:lower}
 E_{r,n,p}(N)\ge d_n-q(d_n-d_{n-1}).
\end{equation}
Moreover
\begin{equation}\label{eq:slope}
 d_n=\frac{4S^2}{\pi}\big(L+O(1)\big),\qquad
 d_n-d_{n-1}=d_n\left(\frac\pi{\sqrt n}+O(n^{-1})\right)
           =4\pi S^2+O(S^2/L).
\end{equation}
\end{lem}
\begin{proof}
The estimates in \eqref{eq:slope} follow by \eqref{eq:exp},
\eqref{eq:limitQ} and \(X_n-X_{n-1}=\pi/(2\sqrt n)+O(n^{-3/2})\).
By Proposition~\ref{prop:convex}, the line through
\((n-1,d_{n-1})\) and \((n,d_n)\) minorizes the costs at all
nonnegative integers. Sum this minorant in \eqref{eq:discrete} and
apply \eqref{eq:norms}.
\end{proof}
\section{Local phase and changes of the grid}\label{sec:phase}

Write \(L=\log S\). We use the coordinate \(v=\log x\).
An interior interval below means
\([\alpha L,\beta_0 L]\) with \(0<\alpha<\beta_0<1\) fixed.
All implied constants in this section can depend on the fixed
intervals and smooth functions. Write \(\cE\) for a quantity of
size \(O(\ee^{-\eta L})\) with some \(\eta>0\), which may decrease
after a fixed power of \(L\) is absorbed.

\subsection{Bounds and the local phase}
Define
\(\nu_i=b_i/(\sqrt8 S)\), \(\gamma(v)=\sum_i\nu_i K(v-v_i)\).
At \(x=\ee^v>0\), substitute \(z=-x\) in \eqref{eq:identity}
after division by \(B_0^2\). Since \(B_0(-x)=1/B_0(x)\),
\begin{equation}\label{eq:gamma}
 \gamma(v)^2=\frac{x}{1+x}-\frac{x}{2S}
              +\frac{x^2}{8S^2}(1-B_0(x)^2).
\end{equation}
The last factor satisfies
\(0\le1-B_0(x)^2\le\sum_i 4x x_i/(x+x_i)^2\le4S/x\). Thus
\begin{equation}\label{eq:nubd}
 0<\gamma\le1,\qquad 1-\gamma(v)\le \ee^{-v}+\tfrac12\ee^{v-L},
 \qquad \nu_i\le1 .
\end{equation}
The \(\nu_i\) in each unit interval of \(v\) have bounded sum,
by the local lower bound on \(K\). Each such interval has
\(O(1+L)\) nodes since each other node in it contributes at least
\(\log\coth(1/2)\) to \(\log\ell_i\le\log(\sqrt8 S)\).
The \(v_i\) lie in \([0,L]\), so \(n=O((1+L)^2)\).

In the rectangle \(1\le\Real w\le L-1,\ 0\le\Imag w\le\pi/2\)
put \(z=\ee^w\). As in \eqref{eq:identity}, the functions
\[
 \frac{R(z)\pm\ii B_0(z)\sqrt{W(z)/(z-1)}}{\sqrt z}
        =\exp(\pm\ii\theta(w))
\]
are analytic with product one, using roots continued from the
positive values. Take \(\theta(v)=\pi/2-\phi(\ee^{2v})\) on the
lower edge. For \(\Phi(v)=\theta(v)/\pi\), the nodes are precisely
the integer crossings, with \(\Phi(v_i)=1-i\).
On every interior interval,
\begin{equation}\label{eq:linear}
 \rho(v):=\Phi'(v)=\frac{2}{\pi^2}(L+\log(4\sqrt2)-v)+\cE ,
\end{equation}
with the same type of error upon taking any fixed number of derivatives.

To prove this, write \(u(w)=\Imag\theta(w)\), the logarithm of
the modulus for the minus sign. On the top edge \(z=\ii y\),
\(y=\ee^v\), set \(\psi=\sqrt{z-1}\,J_0(z)/\sqrt{W(z)}\).
Then
\[
 u(v+\ii\pi/2)=\tfrac12\log\frac{|W(\ii y)|}{y\sqrt{1+y^2}}
                      +\log|\psi-\ii|,\qquad
 |1+\psi^2|=\frac{y\sqrt{1+y^2}}{\sqrt{c^2+y^2+y^4}}<1 .
\]
At \(y=0\), continuation gives \(\psi=-\ii\) since \(J_0(0)<0\).
Hence \(\Imag\psi<0\), and \(|\psi+\ii|\le |1+\psi^2|\).
This gives the boundary value
\[
 L+\log(4\sqrt2)-v+O(\ee^{-v}+\ee^{v-L}).
\]
In the whole rectangle \(u=O(L)\), since \(|B_0|\le1\),
\(|R|\le2d_n\), and the two functions are reciprocal.
Subtract the harmonic function
\(2(\Imag w)(L+\log(4\sqrt2)-\Real w)/\pi\).
The remainder vanishes on the lower edge, and on all four sides its
absolute value is bounded, for a fixed \(0<\eta<1\), by
\[
 C L\big(\ee^{-\eta(\Real w-1)}+
              \ee^{-\eta(L-1-\Real w)}\big)\cos(\eta\Imag w).
\]
The same bound holds inside by the maximum principle. Odd reflection
at the lower edge and the interior derivative estimates for harmonic
functions on disks of fixed radius prove \eqref{eq:linear} by the
Cauchy--Riemann equations.

For each interior node,
\begin{equation}\label{eq:minterior}
 b_i=\frac{\sqrt{x_i W(x_i)/(x_i-1)}}{2\pi\rho(v_i)}
     =\frac{\sqrt8 S}{2\pi\rho(v_i)}(1+\cE),\qquad
 \frac{\mu_i}{8S^2}=\frac{1+\cE}{2\pi\rho(v_i)} .
\end{equation}
Differentiate the sine of \(\theta\) at the node and use
\eqref{eq:nubd}. In particular \(\rho\) is bounded above and below
by positive multiples of \(L\) on each interior interval.

\subsection{The modified grids}

Write \(d=d_n\) and \(h_0=r-p\). We first work under the
temporary bound \(r\le L^{10}\). In Sections~\ref{sec:phase}--%
\ref{sec:hardy}, \(\mathcal R\) denotes a quantity bounded by
\(C_N L^{-N}\) for every fixed \(N>0\), in operator norm when
appropriate. Its value may change from line to line. Sums of a
polynomial number of these errors with fixed polynomial weights
are still of this kind.

Each of the \(r\) input coordinates will have its own grid. All
changes lie in \([0.3L,0.7L]\), in \(O(1+\log L)\) consecutive
intervals of lengths \(W_1\) satisfying \(c L^{3/4}\le W_1\le L\).
Here and below \(W_1\) refers to the current interval. We choose
smooth transitions by rescaling fixed functions, flat at both ends.
Within each interval the transitions are separated from one another
and from the endpoints by fixed positive fractions of its length.
Different coordinates may use the same transition times.

In column \(j\) use the integer crossings of
\(\Phi_j(t)=\Phi(t)+\alpha_j(t)\) in the interior and keep the old
grid outside. In the first interval, of length comparable to \(L\),
\(\alpha_j\) decreases from zero to \(-1\) in \(h_0\) chosen columns
and stays zero in the rest. Write \(m_j=\alpha_j(+\infty)\), equal
to \(-1\) or zero. In each subsequent interval we allow a rise by
\(u\) from \(m_j\) followed by a return, where
\(0\le u\le u_*<1/2\). The shifts are extended by their constant
values to both half-lines. On each interval
\[
 |\alpha_j^{(l)}|\le C_l u W_1^{-l}\quad(l\ge1)
\]
with \(u=1\) for the initial decrease.
By \eqref{eq:linear}, \(\rho_j=\Phi_j'\asymp L\) in the interior.
The number of crossings on a half-open interval \((a,b]\) is
\(\lfloor\Phi_j(b)\rfloor-\lfloor\Phi_j(a)\rfloor\).
Taking the endpoints on either side of all changes shows that we
have \(rn-h_0\) rows in total. Sites within a column are distinct.
Different columns can use the same site.

Write \(t_i\) for the logarithms of the new sites \(y_i\),
\(j_i\) for their columns, and set
\[
 P_j(z)=\prod_{i:j_i=j}\frac{z-y_i}{z+y_i},\qquad
 \widetilde b_i=\frac{1}{2|P_{j_i}'(y_i)|}.
\]
Recall that \(B_0\) is the analogous product for the scalar optimum.

\subsection{Two grid estimates}

For a smooth function \(F\) supported in a fixed interior interval,
with values in a Banach space and
\(\sup\norm{F^{(l)}}\le C_l L^A\) for some \(A\) independent of \(l\),
\begin{equation}\label{eq:sumq}
 \sum_{i:j_i=j}\frac{F(t_i)}{\rho_j(t_i)}
       =\int_{\R}F(t)\dd t+\mathcal R .
\end{equation}
One can omit the denominator by inserting \(\rho_j\) in the integral.
Indeed the translated mesh bound for \(l\ge2\) is
\[
 \left\|\frac1a\sum_{k\in\Z}G((k+v)/a)-\int_{\R}G\right\|
 \le\frac{2\zeta(l)}{(2\pi a)^l}\int_{\R}\norm{G^{(l)}} .
\]
For smooth compactly supported data, or data with exponentially
decaying derivatives of all orders including zero, expand in a
Fourier series in \(v\) and integrate \(l\) times by parts.
Apply scalar functionals of norm one for the vector version.
Set \(s=\Phi_j(t)/L\) and \(G(s)=L F(t(s))/\rho_j(t(s))\).
All derivatives of positive order of \(t(s)\) are bounded by
\eqref{eq:linear} and the shift bounds. The last integral is
\(O_l(L^{A+1})\). Taking \(a=L\) and \(l\) arbitrarily large
proves \eqref{eq:sumq}, also for the unchanged grid.

Let \(g(s)=\log\coth(|s|/2)\), and set \(\xi_j=g*\alpha_j'\).
At the new sites in any fixed interior interval,
\begin{equation}\label{eq:shiftb}
 \widetilde b_i=
   \frac{\sqrt8 S}{2\pi\rho_{j_i}(t_i)}
              \exp(\xi_{j_i}(t_i))(1+\mathcal R).
\end{equation}
To prove this estimate we subtract the logarithmic singularity
before summing. Fix \(t=t_i,\ j=j_i,\ a=\rho_j(t)\) and put
\(J(a)=\sum_{k\ne0}g(k/a)\). We claim
\begin{equation}\label{eq:singq}
 \sum_{\substack{l:j_l=j\\l\ne i}}g(t_l-t)
 =J(a)+\int_{\R}g(s)(\alpha_j'(t+s)-\alpha_j'(t))\dd s+\mathcal R .
\end{equation}
Use an even smooth cutoff \(\chi_0(s/L)\) equal to one near zero
and supported where \(t+s\) remains in a slightly larger interior
interval. Its omission from the comparison costs exponentially little.
With \(v=(\Phi_j(t+s)-\Phi_j(t))/a\), consider
\[
 G(v)=\chi_0(s(v)/L)g(s(v))-g(v),
\]
extending the first term by zero beyond the cutoff. We have
\(s(0)=0\), \(s'(0)=1\). The function
\(g(v)-\log(2/|v|)\) is smooth at zero and vanishes there.
Consequently \(G(0)=0\) by continuity. All its derivatives have
bounded integrals in absolute value. Near zero this follows by
writing \(s(v)/v=\int_0^1 s'(\theta v)\dd\theta\) and using the
uniform upper and lower bounds on \(s'\) and the higher derivative
bounds. Away from zero use \(|s(v)|\ge c|v|\) and exponential decay.
The mesh bound at spacing \(1/a\) now gives \(a\int G+\mathcal R\)
for the difference of the sums. Changing back to \(s\) gives the
integral of \(g(s)(\rho_j(t+s)-a)\) with the cutoff, up to an
exponentially small error. The linear variation of \(\rho\)
integrates to zero by evenness and the remaining error is
exponentially small by \eqref{eq:linear}. Removing the cutoff in
the shift term proves \eqref{eq:singq}.

The function \(v/\sinh v\) has value one at zero. Its integral is
\(\int g=\pi^2/2\), by integration by parts and the expansion of \(g\)
in odd powers of \(\ee^{-|v|}\). The same mesh estimate gives
\[
 J'(a)=\frac1a\sum_{k\ne0}\frac{k/a}{\sinh(k/a)}
       =\frac{\pi^2}2-\frac1a+\mathcal R\qquad(a\asymp L).
\]
Choose an old site \(v_l\) within \(O(1/L)\) of \(t\).
Subtract \eqref{eq:singq} for the old grid at \(v_l\) from the
new formula at \(t\), and integrate the expression for \(J'\)
between \(\rho(v_l)\) and \(a\). In the logarithm of the weight
the term \(t-v_l\) cancels \(\pi^2(\rho(t)-\rho(v_l))/2\)
up to \(\mathcal R\). The term \(\pi^2\alpha_j'(t)/2\) cancels
its negative in \eqref{eq:singq}. Applying \eqref{eq:minterior}
proves \eqref{eq:shiftb}. At an unchanged node at distance at
least \(cL\) from all modifications, the relative error from the
original weight \(b_i\) is \(\mathcal R\) by the exponential tail
in the logarithmic sum. Within a given interval the other
transitions outside it contribute \(\mathcal R\). Since \(g\)
is even with finite second moment, Taylor expansion gives
\begin{equation}\label{eq:xiQ}
 \xi_j(t)=\tfrac{\pi^2}2\alpha_j'(t)+O(u/W_1^3)+\mathcal R .
\end{equation}

\subsection{The phase on the imaginary axis}

Uniformly for real \(t\), modulo \(2\pi\),
\begin{equation}\label{eq:imagq}
 \arg\frac{P_j(\ii\ee^t)}{B_0(\ii\ee^t)}
   =\pi m_j-\int_{\R}\sech(s-t)\alpha_j(s)\dd s+\mathcal R .
\end{equation}
A site at logarithm \(s\) contributes \(2\arctan(\ee^{s-t})\),
bounded together with all its \(s\)-derivatives uniformly in \(t\).
Use a common smooth cutoff equal to one on the modified part of
the grids and supported in the interior. The remaining terms
cancel. Applying \eqref{eq:sumq} without the denominator to both
grids gives the integral of \(2\arctan(\ee^{s-t})\alpha_j'(s)\).
Integration by parts gives \eqref{eq:imagq}. In particular, on
a plateau with \(\alpha_j=m_j+u\) within distance at least
\(cL^{3/4}\) on both sides,
\[
 P_j(\ii\ee^t)/B_0(\ii\ee^t)=\ee^{-\ii\pi u}+\mathcal R .
\]
The endpoint term in \eqref{eq:imagq} cancels the phase of the
permanent deletion on that plateau.
\section{Two matrix factors for simultaneous interpolation}\label{sec:interq}

The two sides of a diagonal matrix of Blaschke products serve
different purposes. The left factor determines the input vectors.
The right factor controls the norm of an interpolant. This is a
finite problem of tangential interpolation in a vector-valued
Hardy space. See Jacob, Partington and Pott \cite{JPP,JPP2} for
the general setting and estimates using Blaschke--Potapov products.
We give the particular inverse needed here, including sites
shared by several columns.

Let \(\kappa=\pi/2\). Let \(U,V\) be analytic \(r\)-by-\(r\) matrices
on \(|\Imag w|<\kappa\), continuous and bounded together with their
inverses on the closed strip. Assume both are real on the real axis
and \(V(t)\) is orthogonal there. With a constant positive diagonal
matrix \(D_0\), put
\[
 \Xi(z)=D_0^{-1}U(\Log z)\diag(P_j(z))V(\Log z)
                     \quad(\Real z>0)
\]
using the principal logarithm. Choose any \(\widetilde\mu_i>0\)
and define
\[
 \begin{aligned}
 u_i&=\sqrt{\widetilde\mu_i}\,D_0 U(t_i)^{-\mathsf T}e_{j_i},
 &v_i'&=V(t_i)^{-1}e_{j_i},&
 \widetilde\omega_i&=\widetilde b_i^2/\widetilde\mu_i,\\
 E_t(s)&=\sqrt{2\ee^t}\exp(-s\ee^t)\quad (s>0),
 &\ip{E_t}{E_w}&=K(t-w).
 \end{aligned}
\]

\begin{lem}[A right inverse]\label{lem:rightq}
Suppose that \(\Xi\Xi^*\le I\) on the imaginary axis away from zero
and that on \(L^2(0,\infty)\otimes\C^r\)
\begin{equation}\label{eq:dualop}
 \mathcal B=\sum_i\widetilde\omega_i E_{t_i}E_{t_i}^*
      \otimes v_i'v_i'{}^*\le (1+\epsilon)I .
\end{equation}
Then the matrix \(Z\) in \eqref{eq:test} at \(y_i,u_i\)
satisfies \(Z\ge (1+\epsilon)^{-1} I\).
\end{lem}
\begin{proof}
For complex data \(\eta_i\) take
\[
 F(z)=\Xi(z)\sum_i\eta_i\sqrt{\frac{y_i}{2\widetilde\mu_i}}\,
       \frac{v_i'}{P_{j_i}'(y_i)(z-y_i)} .
\]
All poles are removable since \(\Xi(y_i)v_i'=0\).
Also \(u_a^*\Xi(y_a)=0\), and for \(y_a=y_i=y\),
\[
 u_a^*\Xi'(y)v_i'
     =\sqrt{\widetilde\mu_a}\,P_{j_a}'(y)\,\mathbf1_{\{j_a=j_i\}} .
\]
The terms obtained by differentiating the outer factors vanish
on the right and left, respectively. No column repeats a site.
Hence \(\sqrt{2/y_a}\,u_a^* F(y_a)=\eta_a\).

Use measure \(\dd\lambda/(2\pi)\) on the imaginary axis.
The scalar kernels \(1/(\ii\lambda-y_i)\) have Gram entries
\(1/(y_i+y_a)\) by integration. Thus the Gram matrix for the
sum after \(\Xi\) is, up to conjugation by the signs of the
derivatives, the Gram matrix of
\(\sqrt{\widetilde\omega_i} E_{t_i}\otimes v_i'\).
Boundary contraction and \eqref{eq:dualop} bound the squared
boundary norm of \(F\) by \((1+\epsilon)\norm{\eta}^2\).

The function is bounded near zero and \(O(|z|^{-1})\) near infinity.
Cauchy's formula on half-annuli in the right half-plane gives
\[
 F(y)=\int_{\R}\frac{F(\ii\lambda)}{y-\ii\lambda}
                              \frac{\dd\lambda}{2\pi}.
\]
The Gram matrix of the boundary functionals
\(\sqrt{2/y_a}\,u_a^* F(y_a)\) on the full boundary \(L^2\)
space is exactly \(Z\). The right inverse just constructed
has norm at most \(\sqrt{1+\epsilon}\), which proves the claim.
\end{proof}

\begin{ex}[A shared site]\label{ex:cardinal}
Take columns \((1,4,16)\) and \((1,9,25)\), with \(D_0=\diag(8/3,3)\).
For \(s=(z+3)^{-1}\), let
\[
 U(\Log z)=I+s e_1e_2^{\mathsf T},\qquad
 V(\Log z)=(I+sJ)(I-sJ)^{-1},\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Since \(|s|\le1/3\), the two norms are at most \(4/3\) and 2.
Thus the boundary contraction holds. With
\(\widetilde\mu_i=6\widetilde b_i^2\) the positive operator
\(\mathcal B\) has trace one, so \(Z\ge I\). The file
\texttt{cardinal.py} checks all six interpolating columns,
including both rows at 1, and the strictly positive pivots of
\(Z-I\) by rational arithmetic.
\end{ex}

\subsection{Keeping the right-hand cost fixed}

Assume uniform operator norm bounds on \(U,V\), their inverses
and every fixed real derivative on the line. Assume also that
\(U=I+\mathcal R\) off \([0.3L,0.7L]\) there. At the original
nodes use \(\omega_i=b_i^2/\mu_i\). Then
\[
 \mathcal B_0=\sum_i\omega_i E_{v_i}E_{v_i}^*\le I .
\]
Indeed the associated Gram matrix has strictly positive entries,
with positive eigenvector \((b_i/\sqrt{\omega_i})_i\) at eigenvalue
one. Conjugating by the diagonal of this vector gives a matrix
with row sums one.

Take a smooth cutoff \(0\le\chi\le1\) supported in \((0.2,0.8)\)
and equal to one on \([0.25,0.75]\). At the new nodes use
\begin{equation}\label{eq:choiceq}
 \widetilde\omega_i=\frac{\chi(t_i/L)}{2\pi\rho_{j_i}(t_i)}
        +(1-\chi(t_i/L))\,\omega_{\rm old}(t_i),\qquad
 \widetilde\mu_i=\widetilde b_i^2/\widetilde\omega_i .
\end{equation}
Each term is evaluated only where its multiplier is nonzero.
In the second term the site belongs to the original grid.

The part of \eqref{eq:dualop} from the first term equals
\[
 \frac1{2\pi}\int_{\R}\chi(t/L) E_t E_t^*\otimes I_r\dd t
              +\mathcal R .
\]
Apply \eqref{eq:sumq} in each column, then use orthogonality of
the \(V(t)^{-1} e_j\) at the same \(t\). All fixed derivatives of
\(E_t\) have uniformly bounded norms by scaling \(s\) by \(\ee^t\).
There are at most \(L^{10}\) columns. For the old grid
\eqref{eq:minterior} and \eqref{eq:sumq} give the same integral.
For the second term the orthogonal sum at each old site is exact.
Thus
\begin{equation}\label{eq:rightq}
 \mathcal B=\mathcal B_0\otimes I_r+\mathcal R .
\end{equation}

\subsection{The input matrix}

For \(J_{\rm in}=\sum_i u_i u_i^*\) and
\(J_{\rm raw}=D_0^{-1}J_{\rm in}D_0^{-1}\) we have
\begin{equation}\label{eq:leftq}
 \begin{aligned}
 J_{\rm raw}={}&d I+S^2\mathcal R\\
 &+\frac{4S^2}\pi\int_{\R}\chi(t/L)
 \left[U(t)^{-\mathsf T}\diag(\ee^{2\xi_j(t)})U(t)^{-1}-I\right]\dd t .
 \end{aligned}
\end{equation}
Indeed, on the support of \(\chi\),
\(\widetilde\mu_i=4S^2\ee^{2\xi_{j_i}(t_i)}
 (1+\mathcal R)/(\pi\rho_{j_i}(t_i))\)
by \eqref{eq:shiftb} and \eqref{eq:choiceq}. In the cutoff
transition the two scalar weights in \eqref{eq:choiceq} agree
to relative error \(\mathcal R\) by \eqref{eq:minterior}.
Split the new and original sums with \(\chi\) and \(1-\chi\).
The latter parts agree to \(S^2\mathcal R\) by the distant weight
estimate and the hypothesis on \(U\). For the first parts use
\eqref{eq:sumq} separately in each column. This is valid with the
full convolutions since
\(\xi_j^{(l)}=g*\alpha_j^{(l+1)}\) is uniformly bounded.
This proves \eqref{eq:leftq}.

\section{Pairwise rotations and the uniform correction}\label{sec:hardy}

We measure input costs in units of \(4\pi S^2\) below the
reference value \(d\) in each coordinate. The initial deletion
saves almost one unit on each of the \(h_0\) coordinates selected
for it. To distribute the savings we need a way to send a
prescribed fraction from one coordinate to another. We first
compute the error as a matrix on that pair.

\subsection{The two rotations}

Fix a pair in the order donor, recipient, and write
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z_1=\diag(1,-1),\qquad Q(s)=\exp(sJ).
\]
On a single interval of length \(W_1\) make the following four
transitions, with the gaps specified in Section~\ref{sec:phase}.
First raise the recipient shift by \(u\). Holding this shift,
increase \(\theta_+\) from zero to \(\kappa\). Next lower the shift
to its initial integer. Finally increase \(\theta_-\) from zero to
\(\kappa\). The donor shift stays at its initial integer. Each
angle is constant before and after its transition.

Only the two angles are smoothed analytically. Replace an angle
\(a\) by the entire function
\[
 \widehat a(w)=\pi^{-1/2}\int_{\R}\ee^{-(w-s)^2}a(s)\dd s .
\]
On the closed strip it has derivatives of order \(l\ge1\) bounded
by \(C_l W_1^{-l}\), by moving the derivatives to \(a\).
At distance \(cW_1\) or more from the transition its difference
from the corresponding constant, together with each fixed positive
derivative, is \(O_l(\ee^{-c'W_1^2})\). We henceforth use the
smoothed angles, including in all real integrals, and omit the hats.

With \(\delta=\pi u\) set
\begin{equation}\label{eq:rotq}
 \begin{gathered}
 \theta=\theta_+-\theta_-,\qquad
 \zeta=-\sec(\delta)\theta_++\theta_-,\qquad
 v=\kappa\tan(\delta)\theta_+',\\
 U_{\rm pair}=Q(\theta)\exp(vX),\qquad V_{\rm pair}=Q(\zeta).
 \end{gathered}
\end{equation}
At the end of the interval \(U_{\rm pair}\) returns to the identity,
while \(V_{\rm pair}\) tends to a fixed orthogonal matrix.
On each interval take a direct sum over disjoint coordinate pairs,
with identity on the remaining coordinates. Form \(U\) and \(V\)
by multiplying the successive matrices on the left in order of
increasing real coordinate. At any point of the closed strip
at most one interval contributes a nonconstant factor up to
\(\mathcal R\). All other factors are identities for \(U\) and
real orthogonal matrices for \(V\) to the same accuracy.
The constant factors of \(V\) from completed intervals occur on
the right. With \(O(1+\log L)\) factors, the product rule and
the displayed derivative estimates verify the uniform bounds
in Section~\ref{sec:interq}, including the bounds for inverses.

\subsection{Boundary contraction}

Near the second transition on \(w=t+\ii\kappa\),
\eqref{eq:imagq} gives the diagonal factor
\(\Delta=\diag(1,\ee^{-\ii\delta})\) up to a common unimodular
scalar and \(\mathcal R\). Put
\(a_1=\Imag\theta_+(w)\), \(b_1=-\sec(\delta)a_1\).
Taylor expansion from the real line gives
\[
 |a_1|\le C/W_1,\quad
 \Real v=\tan(\delta)a_1+O(u/W_1^3),\quad
 |\Imag v|\le Cu/W_1^2 .
\]
Removing unitary factors on the two outsides reduces the
norm calculation, up to \(\mathcal R\), to
\[
 F=\ee^A\exp(vX)\ee^{C_1},\qquad
 A=\ii a_1J,\quad B=(\Real v)X,\quad
 C_1=\ii b_1\Delta J\Delta^* .
\]
As \(\Delta\ii J\Delta^*=\ii\cos(\delta)J+\sin(\delta)X\),
the three Hermitian exponents satisfy \(A+B+C_1=O(u/W_1^3)\).
Moving the unitary factor \(\exp(\ii(\Imag v)X)\) past
\(\ee^{C_1}\) costs \(O(u/W_1^3)\), by the power series.
Moreover
\[
 \ee^A\ee^B=\ee^{A+B}+\tfrac12[A,B]+O(u/W_1^3).
\]
Each higher-order term in the difference contains both letters,
so the factor \(u\) is preserved even for small shifts.
Multiplying by \(\ee^{C_1}\) gives \(I+\tfrac12[A,B]+O(u/W_1^3)\).
The commutator is skew-Hermitian of norm \(O(u/W_1^2)\). Thus
\begin{equation}\label{eq:boundaryq}
 FF^*\le(1+Cu/W_1^3)I .
\end{equation}

During the fourth transition the diagonal factor is scalar up to
\(\mathcal R\), \(v=\mathcal R\) and
\(\theta+\zeta=(1-\sec\delta)\kappa+\mathcal R\). The product
therefore stays orthogonal up to this error. During the first and
third transitions the angles are real constants to the same accuracy,
and the diagonal factor is unitary. These estimates hold on slightly
larger neighborhoods with widths a fixed fraction of \(W_1\).
Between them the angles can be replaced by their plateau values.
No rotation is active during the initial deletion. Complex
conjugation handles the lower boundary.

For a pair \(a,b\) let \(P_{ab}\) project onto its coordinates.
With a sufficiently large absolute \(C_0\), use the constant
diagonal matrix
\begin{equation}\label{eq:budgetq}
 D_0^2=I+C_0\sum_{\rm pairs}\frac{u}{W_1^3}P_{ab}+L^{-40}I ,
\end{equation}
summing over all occurrences of pairs. Only the current pair
incurs the loss \eqref{eq:boundaryq} on its coordinates.
Earlier right orthogonal factors cancel in the product with its
adjoint. The scalar term absorbs all \(\mathcal R\) errors.
Thus \((U\diag(P_j)V)(U\diag(P_j)V)^*\le D_0^2\) on the
imaginary axis, with the logarithmic arguments understood.
Lemma~\ref{lem:rightq} and \eqref{eq:rightq} now apply with
\(\epsilon=L^{-40}\).

\subsection{The amount transferred}

Use \eqref{eq:xiQ} in the integrand of \eqref{eq:leftq}.
On a pair with recipient \(b\), the contribution inside the brackets is
\[
 Q(\theta)\left[\pi^2\diag(0,\alpha_b')-2vX\right]Q(\theta)^{\mathsf T}
     +O(u^2/W_1^2+u/W_1^3)+\mathcal R .
\]
Indeed \(U_{\rm pair}^{-\mathsf T}=Q(\theta)\exp(-vX)\) on the real
line and both \(\xi_b\) and \(v\) are \(O(u/W_1)+\mathcal R\).
The derivative term integrates to \(-\pi^2 u Z_1\) up to
\(\mathcal R\), since the two changes of shift occur at angles
zero and \(\pi/2\) to this accuracy. For the other term we use
the smoothed \(\theta_+\) during its transition and
\[
 Q(s)XQ(s)^{\mathsf T}=\cos(2s)X-\sin(2s)Z_1,\qquad
 \int_0^{\pi/2} Q(s)XQ(s)^{\mathsf T}\dd s=-Z_1.
\]
The integral of that term is \(2\kappa\tan(\pi u)Z_1+\mathcal R\).
Thus the leading change in \(J_{\rm raw}\) is
\(4\pi S^2 \mathfrak b(u)Z_1\), with
\begin{equation}\label{eq:transferq}
 \mathfrak b(u)=\frac{\tan(\pi u)}{\pi}-u
      =\frac{\pi^2}3u^3+O(u^5).
\end{equation}
Choose \(u_*<1/2\) by \(\mathfrak b(u_*)=1\).
Since \(\mathfrak b'(u)=\tan^2(\pi u)\), any transfer in \([0,1]\)
is possible and \(\mathfrak b(u)\asymp u^3\) on this interval of shifts.
The initial decrease by one contributes \(-4\pi S^2+O(S^2/L)\)
per selected coordinate by direct integration of \eqref{eq:xiQ}.

More precisely, bound \(J_{\rm raw}+d(D_0^2-I)\) from above by a
diagonal matrix with entries \(d-4\pi S^2 g_a\). Initially put
\(g_a=1-C/L\) on the deletion coordinates and zero elsewhere.
On each pair subtract \(\mathfrak b(u)\) from the donor and add it to the
recipient. Also subtract from both the amount
\begin{equation}\label{eq:lossq}
 C\left(\frac{u^2}{W_1}+\frac{u}{W_1^2}+\frac{Lu}{W_1^3}\right).
\end{equation}
The first two terms bound the full matrix error on the pair,
in the semidefinite order, after integration. The last term is
from \eqref{eq:budgetq} and \(d=O(S^2 L)\).
A further \(O(L^{-38})\) per coordinate covers the scalar errors.
Only the final values of the \(g_a\) enter the bound, and no
commutation of errors from different intervals is required.
If every final \(g_a\ge g_*>0\), congruence gives
\[
 J_{\rm in}\le d(2D_0^2-D_0^4)-4\pi S^2g_*D_0^2
          \le(d-4\pi S^2g_*)I .
\]
For the last inequality use \(2D_0^2-D_0^4=I-(D_0^2-I)^2\).
Multiplying all input vectors by \(\sqrt{1+L^{-40}}\)
to make \(Z\ge I\) costs another \(O(L^{-39})\) units.

\subsection{Allocation over the coordinates}

\begin{proof}[Proof of Theorem~\ref{thm:unif}]
We prove the sharper cost bound
\begin{equation}\label{eq:squeeze}
 0\le E_{r,n,p}(N)-[d-q(d-d_{n-1})]
               \le C S^2 q^{2/3}/L .
\end{equation}
The lower bound is \eqref{eq:lower}. For the upper bound it suffices
to construct a real positive update with the desired operator norm,
by \eqref{eq:norms}. First take \(1\le h_0<r\le L^{10}\) and assume
\begin{equation}\label{eq:smallq}
 a_0=\frac{1}{Lq^{1/3}}\le c_0
\end{equation}
for a small absolute constant \(c_0\).

\smallskip
\noindent\emph{Balancing the groups.}
Put \(m_j'=\lfloor jr/h_0\rfloor\),
\(z_j=jr/h_0-m_j'\), \(0\le j\le h_0\).
Divide the coordinates into consecutive groups of sizes
\(s_j=m_j'-m_{j-1}'\), with the first coordinate of each group
designated its root. Use the initial deletion on these \(h_0\)
roots. For \(1\le j<h_0\) transfer \(qz_j\) from root \(j\)
to root \(j+1\). First use the odd \(j\) and then the even \(j\),
in two intervals of lengths comparable to \(L\).
Pairs within each interval are disjoint. Since \(z_0=z_{h_0}=0\),
\[
 1+qz_{j-1}-qz_j=s_j q,\qquad 1/2\le s_j q\le 2 .
\]
Each root incurs \(O(1/L)\) in losses by \eqref{eq:lossq}.
Thus \(g_a\ge\vartheta_0 s_j q\) there with
\(\vartheta_0=1-C_1/L\), reserving the global scalar errors to the end.

\smallskip
\noindent\emph{Splitting a group.}
Use \(m=\lceil\log_2\max_j s_j\rceil\) further intervals.
On each interval split every group of size \(s\ge2\) into
two parts of sizes \(s-v\) and \(v=\lfloor s/2\rfloor\).
The first retains the root. The second takes its first coordinate
as a new root. Singletons are left alone. If \(l\) splits remain
after the current one, \(l=m-1,\ldots,0\), each active pair satisfies
\[
 2^l/4\le v\le2^l,\qquad vq\le1 .
\]
Indeed the original sizes differ by at most one and lie between
\(2^{m-1}\) and \(2^m\). After \(m-1-l\) splits the active sizes
are between \(2^l\) and \(2^{l+1}\), and at \(l=0\) the active
size is two. The last bound follows from \(s_j q\le2\).

Assign the current interval length \(W_1=c_1 L\,2^{-l/12}\).
The geometric sum is \(O(c_1 L)\), so a fixed \(c_1>0\) allows
all intervals to fit in \([0.3L,0.7L]\) together with the three
earlier intervals. Since \(2^m\le4/q\), \eqref{eq:smallq} gives
\(W_1\ge c L^{3/4}\) and \(m=O(1+\log L)\), as required.

Suppose \(g_a\ge\vartheta s q\) at the current root, with
\(1/2\le\vartheta\le1\). Send \(\vartheta vq\le1\) units to
the new root, a previously unused coordinate. By \eqref{eq:transferq}
we can use \(u\le C(2^l q)^{1/3}\). Dividing the three losses
in \eqref{eq:lossq} by \(v q\) bounds them, respectively, by
\[
 C a_0\,2^{-l/4},\qquad C a_0^2\,2^{-l/2},\qquad
 C a_0^2\,2^{-5l/12}.
\]
Both groups therefore satisfy the same hypothesis with their new
sizes and \(\vartheta\) replaced by
\(\vartheta-C_2 a_0\,2^{-l/4}\). Singletons retain this lower bound.
By the geometric sum we can fix \(c_0\) so small that all these
numbers stay above \(1/2\). Each final coordinate has
\(g_a\ge q(1-Ca_0)\) before the scalar errors. Since
\(q\ge c_0^{-3}L^{-3}\), these errors and the cost of the final
increase are absorbed by \(O(q a_0)\). We have proved
\[
 \norm{J_{\rm in}^{\rm final}}
       \le d-4\pi S^2 q+C S^2 q^{2/3}/L .
\]

\smallskip
\noindent\emph{Small fractions and arbitrary ranks.}
For \(0<q<c_0^{-3}L^{-3}\), use \(q\le c_0^{-1}q^{2/3}/L\) and
the direct sum of \(r\) scalar optima of order \(n\).
The same sum gives equality for \(q=0\). For the auxiliary case
\(q=1\) use order \(n-1\) and \eqref{eq:slope}.

For \(r>L^{10}\), \(q\ge c_0^{-3}L^{-3}\), put
\(R=\lfloor L^{10}\rfloor\) and divide the coordinates into
\(\lceil r/R\rceil\) blocks of sizes \(r_j\) differing by at most one.
Then \(R/3\le r_j\le R\). Choose each \(h_j\) by rounding \(qr_j\)
up or down with \(\sum_j h_j=h_0\), possible since the sum before
rounding is an integer. Now \(q_j=h_j/r_j\) satisfies
\(|q_j-q|\le3/R\). Use the construction on each block, including
the endpoint cases as needed. Direct sums give a total of
\(\sum_j (r_j n-h_j)=rn-h_0\) required outputs, with input
operator norm the largest of the block costs. As
\(q_j^{2/3}\le C q^{2/3}\) and \(R^{-1}\le Cq^{2/3}/L\), this
proves the same bound independently of the number of blocks.

Finally \eqref{eq:slope} gives \eqref{eq:squeeze}, since
\(q\le q^{2/3}\). Divide by \(d\) and take the inverse square root.
The quadratic Taylor error is \(O(q^2/n)\), which proves
\eqref{eq:ratio}. Section~\ref{sec:finite} gives the projection case.
\end{proof}
\begin{cor}[A refined bound at the ends]\label{cor:ends}
Let \(N=N_a\) for \(1\le a<\infty\). With
\(t_n=1-d_{n-1}/d_n\), for all large \(n\),
\[
 0\le\frac{E_{r,n,p}(N_a)}{d_n}-(1-qt_n)
   \le C\min\{q^{2/3},(a-1)q\}/n .
\]
For \(a\le\sqrt n\) one may replace \((a-1)q\) by
\((a-1)q(1-q)\). In particular for bounded \(a\) the error in \eqref{eq:ratio}
is \(O_a(q/n)\). For \(p<r\) a strict gain over \(C_n\) holds
for every finite \(a\) and every \(n\), without a bound on \(r\).
\end{cor}
\begin{proof}
Use the direct sum of \(p\) scalar optimizers of order \(n\) and
\(r-p\) of order \(n-1\). The normalized input cost is
\(\big(1-q+q(1-t_n)^a\big)^{1/a}\), strictly less than one when
\(q>0\), including at \(n=1\) with empty blocks of order zero. If \(1\le a\le\sqrt n\), write \(Z\) for a random variable
taking \(1,1-t_n\) with probabilities \(1-q,q\).
Taylor's formula bounds
\(\E Z^a-(\E Z)^a\) by \(Ca(a-1)q(1-q)t_n^2\), since
\(1-t_n\ge1/2\). The derivative of the \(a\)th root on the
relevant interval is at most
\((1-t_n)^{1-a}/a\le C/a\).
This proves the desired product estimate in that range.
For \(a>\sqrt n\) the gap of the direct sum cost above \(1-qt_n\)
is at most \(qt_n\). This is \(O((a-1)q/n)\) by \eqref{eq:slope}.
Finally \eqref{eq:squeeze} gives the simultaneous \(O(q^{2/3}/n)\) bound.
\end{proof}

At \(a=1\) the normalized cost coincides with the average.
For the operator norm and \(qn^{3/2}\) bounded, \eqref{eq:squeeze}
allows a gap comparable with the possible gain itself.
The exact finite-dimensional interior values remain undetermined
in general.
\section{Changing the price at a node}\label{sec:prices}

We turn to Theorem~\ref{thm:terminal}. For the rest of the proof set
\[
 d=d_n,\qquad \ell=1+\log S\asymp\sqrt n,\qquad
 D_*=\frac{d}{8S^2}\asymp\ell,\qquad h_0=r-p .
\]
The comparison constants are absolute, here and below. For
\(n=1\), a diagonal entry in \eqref{eq:test} requires
\(\norm{u_i}^2\ge x_i^2\ge1\), which gives equality by direct
sums. The estimates below also apply to this case.

Price a row at \(x=\ee^t\) by \(\ee^{g(t)}\), so its contribution
to the trace cost becomes \(\ee^{g(t)}\norm{u}^2\). At fixed
distinct nodes the optimal scalar cost is now
\begin{equation}\label{eq:priced}
 F_g=\sum_{i,j}T^g_{ij},\qquad
 T^g_{ij}=b_i b_j K(v_i-v_j)\exp\big((g(v_i)+g(v_j))/2\big).
\end{equation}
Indeed one replaces \(u_i\) by \(\ee^{g(v_i)/2}u_i\) and scales the
corresponding Gram vector by the reciprocal factor. Apply the
calculation in Section~\ref{sec:finite}. Write \(d_j(g)\) for the
infimum over \(j\) nodes, with \(d_0(g)=0\). The same change in the
proof of \eqref{eq:discrete} gives
\begin{equation}\label{eq:weighted}
 \sum_i \ee^{g(v_i)}\norm{u_i}^2\ge
       \min_{j_1+\cdots+j_r=k}\sum_{\alpha=1}^r d_{j_\alpha}(g)
\end{equation}
for any feasible design. The integers in this minimum are nonnegative.

\begin{lem}[Stability of the nodes]\label{lem:price}
Suppose \(g\) is real, bounded and \(C^2\) on \([0,\infty)\), with
\(\norm{g'}_\infty\le1/16\) and \(\norm{g''}_\infty\le1/256\).
If \(g\) and \(g'\) vanish at the optimal \(v_i\) of order \(n\),
then \(d_n(g)=d\) with the same unique minimizing nodes.
\end{lem}
\begin{proof}
On translating all nodes upward, each term of \eqref{eq:priced}
has logarithmic derivative at least \(2-\norm{g'}_\infty\).
Thus fix the last node at zero. Bounded sublevels stay away from
collisions and infinity as in Section~\ref{sec:finite}.
At \(g=0\) the objective is strictly convex in the ordered
logarithms. In fact the factors depending on each positive gap
\(s\) are \(\coth(s/2)\) or, for the coupled pair,
\(\cosh(s/2)/\sinh^2(s/2)\), both log convex. A diagonal term has
positive second derivative in any direction that moves its own node,
by strict log convexity of the gap factors or by translation.

We give a Hessian bound at every critical point for the stated
prices. In this proof only, put \(\mu_i=\sum_j T^g_{ij}\),
\(P_{ij}=T^g_{ij}/\mu_i\) and use the real \(\mu\)-weighted inner
product. Then \(0\le P\le I\) by positive definiteness of \(K\),
symmetry of \(T^g\) and the row sums of \(P\). Write
\[
 s_{ij}=v_i-v_j,\qquad q_{ij}=\tanh(s_{ij}/2),\qquad
 J_{ij}=P_{ij}q_{ij},\qquad D=\diag(J\mathbf 1).
\]
The skew-adjoint \(J\) and the diagonal \(D\) are contractions since
\(|Jw|\le P|w|\) coordinatewise.

For a direction \(w\) with \(w_n=0\) put \(r_{ij}=w_i-w_j\).
Writing \(l_i=\log\ell_i\), primes on \(l_i\) denoting directional
derivatives, we have
\[
 l_i'=-\sum_{j\ne i}\frac{r_{ij}}{\sinh s_{ij}},\qquad
 l_i''=\sum_{j\ne i}\frac{\cosh s_{ij}}{\sinh^2 s_{ij}}r_{ij}^2,
 \qquad \Delta=\sum_i\mu_i l_i''.
\]
Let \(V_i=(1+g'(v_i)/2)w_i+l_i'\). The logarithmic derivative of
\(T^g_{ij}\) is \(V_i+V_j-q_{ij}r_{ij}/2\), with row means
\(m=(I+P)V-(D-J)w/2\). Jensen's inequality for its square gives
\begin{equation}\label{eq:hess}
 \partial_w^2 F_g\ge
 \norm m^2+\tfrac32\Delta-\norm{g''}_\infty\norm w^2 .
\end{equation}
Indeed the negative term from \(K\) has magnitude
\(\tfrac14\sum_{ij}T^g_{ij} K(s_{ij})^2 r_{ij}^2\le\Delta/2\),
since \(\cosh s/\sinh^2s\ge K(s)^2/2\).

Use stationarity in the direction of the coordinate squares \(w^2\).
Since \(\partial_{w^2} l_i=2w_i l_i'+
\sum_{j\ne i}r_{ij}^2/\sinh s_{ij}\), it gives
\[
 2\ip{w}{V}=\ip{w}{(I+g'/2+D/2)w}
       -\sum_i\mu_i\sum_{j\ne i}r_{ij}^2/\sinh s_{ij},
\]
where \(g'\) denotes the diagonal of the derivatives.
Put \(B=(I+P)^{-1}\) and substitute \(V=Bm+B(D-J)w/2\). We obtain
\[
 \ip{w}{[I+g'/2+D/2-B(D-J)]w}\le 2\norm w\norm m+\Delta .
\]
The left side is at least \(7\norm w^2/32\).
Indeed \(\norm{B-I/2}\le1/2\), and \(BJ\) may be replaced in
the form by \((B-3I/4)J\), of norm at most \(1/4\).
It follows that \(8\norm m^2+\Delta\ge3\norm w^2/32\), whence
\(\partial_w^2 F_g\ge\norm w^2/128\) by \eqref{eq:hess}.

This bound applies along the homotopy with prices \(s g\),
\(0\le s\le1\). Any critical point continues back to \(s=0\) by
the implicit function theorem. Indeed, along a branch
\(|\partial_s\log F_{sg}|\le\norm g_\infty\) by stationarity,
so the branch stays in a compact part of the domain. A limit point
has a unique local branch, giving continuation at a putative
endpoint. Since the original nodes are stationary for the whole
homotopy and at \(s=0\) the critical point is unique, there are
no others. At the original nodes the value is unchanged.
\end{proof}

\subsection{A price with double zeros}
Return to the scalar minimizer and the notation of
Sections~\ref{sec:interp} and \ref{sec:phase}. For \(x=\ee^t\ge1\)
define
\begin{equation}\label{eq:abf}
 a(t)=\frac{R(x)}{\sqrt x},\qquad b(t)=\frac{8S^2(x-1)}{xW(x)},\qquad
 f(t)=b(t)(1-a(t)^2)=\frac{8S^2 B_0(x)^2}{x^2}.
\end{equation}
The last equality is \eqref{eq:identity}, extended to \(x=1\).
Thus \(|a|\le1\), \(0\le b,f\le1\) and \(a(v_i)=\sigma_i\).
The functions \(f,f'\) vanish at all \(v_i\).

We claim that \(\norm{f'}_\infty+\norm{f''}_\infty\le C\ell^2\).
To include the fixed endpoint put \(z=\cosh w\) for
\(|\Imag w|<\pi/2\). On this strip there is an analytic phase
\[
 \ee^{\pm\ii\theta(w)}
   =\frac{R(z)\pm\ii B_0(z)\sqrt{W(z)}/\sqrt{z-1}}{\sqrt z}.
\]
Use \(\sqrt{z-1}=\sqrt2\sinh(w/2)\) and the other roots positive on
the real axis. The roots of \(W\) are in the left half-plane, the
singularity at zero cancels, and the two sides with opposite signs
are reciprocal. The phase is real on the real axis. For
\(|\Imag w|\le\pi/4\), \(|z|\ge1/\sqrt2\), and \eqref{eq:RW} gives
\(|R(z)|\le2d\). By \eqref{eq:identity} both exponentials have
modulus at most \(C(1+d)\). Thus \(|\Imag\theta|\le C\ell\).
Interior harmonic estimates bound the first two derivatives of the
phase on the real axis by \(C\ell\).

For \(s=\arcosh(\ee^t)\) put \(u(s)=\sin^2\theta(s)\).
Then \(u'(0)=0\), \(|u''|\le C\ell^2\), and \(\dd s/\dd t=\coth s\).
Thus \(|\partial_t u|\le C\ell^2\) and
\(|\partial_t^2 u|\le C\ell^2(1+s^{-2})\).
The factor \(b(t)\) has bounded first two derivatives and is
\(O(\min(1,s^2))\). Since \(f(t)=b(t)u(s)\), the claim follows.
In particular, for an absolute \(\eta>0\) small enough,
\begin{equation}\label{eq:price}
 g=-\eta f/\ell^2,\qquad d_n(g)=d,\qquad
 d_j(g)\ge \lambda d_j,\qquad \lambda=\ee^{-\eta/\ell^2},
\end{equation}
by Lemma~\ref{lem:price} and the pointwise price bound.

The affine line through \((n-1,\lambda d_{n-1})\) and \((n,d)\)
minorizes \(d_j(g)\) at all integers \(j\ge0\). Indeed choose
\(\eta\) small enough that
\(\lambda(d_{n+1}+d_{n-1})\ge2d\), possible by \eqref{eq:second}.
Then the line lies below \(\lambda d_j\) for \(j\ne n\), by convexity.
Hence the right side of \eqref{eq:weighted} is at least
\(p d+h_0\lambda d_{n-1}\).

\section{Two compressions of a strict improvement}\label{sec:compress}

Assume \(C_{r,n,p}(\norm{\cdot})>C_n\). By Section~\ref{sec:finite},
there is a design at threshold one of operator norm cost strictly
less than \(d\). Increase all rows by a common factor just above
one, preserving this strict budget and making the Gram inequality
strict. Put, in \(\Hil=L^2(0,\infty)\),
\[
 E_t(s)=\sqrt{2x}\,\ee^{-xs},\quad x=\ee^t,\qquad
 \psi_t=\sqrt d\,\ee^{-t}E_t,\qquad \ip{E_t}{E_w}=K(t-w).
\]
In this section and the next two sections \(t\) ranges over the
logarithms of the actual nodes when it occurs in a sum. The \(v_i\)
remain the optimal scalar logarithms. Collect \(Q_t=d^{-1}\sum u_j u_j^*\)
over the rows at \(t\). By the equality of the nonzero spectra of the
two Gram products we have
\begin{equation}\label{eq:Ts}
 T=\sum_t\psi_t\psi_t^*\otimes Q_t,\qquad
 \lambda_k(T)>1,\qquad Q_t\ge0,\quad \sum_t Q_t<I_r .
\end{equation}
By \eqref{eq:weighted} and \eqref{eq:price},
\[
 \sum_t\ee^{g(t)}\tr Q_t\ge p+h_0\lambda d_{n-1}/d .
\]
Subtract from \(r\). Since \(1-\ee^g\ge c_1 f/\ell^2\) and
\(1-\lambda d_{n-1}/d=O(1/\ell)\) by \eqref{eq:slope}, we get
\begin{equation}\label{eq:ftrace}
 \sum_t f(t)\tr Q_t\le C\ell h_0 .
\end{equation}

\subsection{Compression to the scalar space}
Let \(\cW=\operatorname{span}\{\psi_{v_i}\}\) with orthogonal
projection \(\Pi\), and let \(z_t=(I-\Pi)\psi_t\).
Eliminating the nodes one by one gives
\begin{equation}\label{eq:residual}
 \ip{z_t}{z_w}=B_0(\ee^t)B_0(\ee^w)\ip{\psi_t}{\psi_w}.
\end{equation}
Indeed a scalar Schur complement at \(x_i\) multiplies the Cauchy
kernel at \(x,y\) by
\((x-x_i)(y-x_i)/[(x+x_i)(y+x_i)]\).
Thus \(\norm{z_t}^2=D_* f(t)\).
Write the \(k=rn-h_0\) rows of the strict design using
\(w_i=u_i/\sqrt d\) at logarithms \(t_i\). Thus
\(Q_t=\sum_{i:t_i=t}w_iw_i^*\). Let \(\mathsf A,\mathsf B\)
have respective columns
\[
 (\Pi\psi_{t_i})\otimes w_i,\qquad z_{t_i}\otimes w_i .
\]
With \(\norm{\cdot}_2\) the Hilbert--Schmidt norm, the strict
row Gram inequality and \eqref{eq:ftrace} give
\begin{equation}\label{eq:defect}
 \mathsf A^*\mathsf A+\mathsf B^*\mathsf B>I_k,\qquad
 \norm{\mathsf B}_2^2
     =D_*\sum_t f(t)\tr Q_t\le C\ell^2 h_0 .
\end{equation}
By \eqref{eq:residual}, up to a common isometry the columns
of \(\mathsf B\) are \(\sqrt{D_*}\,\zeta_0(t_i) E_{t_i}\otimes w_i\),
where
\[
 \zeta_0(t)=\sqrt8 S\,\ee^{-t} B_0(\ee^t),\qquad \zeta_0(t)^2=f(t).
\]

\subsection{Compression off all but one scalar direction}
Use the dual basis \(\xi_i\in\cW\), so
\(\ip{\xi_i}{\psi_{v_j}}=\delta_{ij}\), and put
\(\varphi=\sum_i\sigma_i\xi_i\). With \(T_{ij}=T^0_{ij}\) the
inverse in Section~\ref{sec:finite} gives
\begin{equation}\label{eq:dual}
 \ip{\xi_i}{\xi_j}=\sigma_i\sigma_j T_{ij}/d,\qquad
 g_i(t)=\ip{\xi_i}{\psi_t}
 =\frac{2\sigma_i b_i\sqrt{x_i/x}\,B_0(x)}{x-x_i}.
\end{equation}
For the second identity both sides multiplied by \(\sqrt x\) are
proper rational functions with at most simple poles at \(-x_j\)
and agree at all \(x_j\). In particular
\(\norm\varphi=1\) and \(\ip{\varphi}{\psi_t}=a(t)\) by \eqref{eq:RW}.
At nonnodes \eqref{eq:dual} also gives
\begin{equation}\label{eq:dualabs}
 |g_i(t)|=\frac{\sqrt{f(t)}\,\nu_i}{|\sinh((t-v_i)/2)|}.
\end{equation}

Compress away \((\cW\ominus\F\varphi)\otimes\F^r\). The codimension
is \(r(n-1)\), so at least \(p\) eigenvalues still exceed one.
The new kernel vector is \(a(t)\varphi+z_t\), and
\[
 (a(t)\varphi+z_t)(a(t)\varphi+z_t)^*
 \le\varphi\varphi^*+\frac{z_tz_t^*}{1-a(t)^2},
\]
by Cauchy--Schwarz. At the nodes keep just the first term.
After summation with \(Q_t\) the first block is strictly below
the identity, by \eqref{eq:Ts}. Hence the second block has at least
\(p\) eigenvalues above one. By \eqref{eq:residual} the normalized
nonzero \(z_t\), with signs chosen according to \(B_0(\ee^t)\),
have the Gram matrix of the \(E_t\). Since
\(\norm{z_t}^2/(1-a(t)^2)=D_* b(t)\) there, adding the omitted
nonnegative terms proves
\begin{equation}\label{eq:Zplus}
 \mathcal Z=D_*\sum_t b(t)E_tE_t^*\otimes Q_t,\qquad
 \lambda_p(\mathcal Z)>1 .
\end{equation}
This is a necessary condition on the actual design.

\section{Energy of the reference design}\label{sec:energy}

Let
\[
 Z_0=D_*\sum_i(\mu_i/d)b(v_i)E_{v_i}E_{v_i}^*,\quad
 B=\sum_i\nu_i E_{v_i}E_{v_i}^*,\qquad \Gamma=I-Z_0 .
\]
By \eqref{eq:gamma}, \(D_*\mu_i/d=\nu_i\gamma(v_i)\le\nu_i\),
so \(0\le Z_0\le B\). We use the same symbols on tensoring these
operators by \(I_r\).

\begin{lem}[Energy and point evaluation]\label{lem:energy}
We have \(I\ge\Gamma\ge I-B\ge c_2\ell^{-2} I\).
For \(y\in\Hil\), put \(u(t)=\ip{E_t}{y}\) and
\(G=\ip{y}{\Gamma y}\). Then
\begin{align}
 \int_0^\infty\big(|u'|^2+|u''|^2+
        (|b'|^2+|b''|^2)|u|^2\big)\dd t&\le C G,\label{eq:energy}\\
 \sup_{t\ge0}|u^{(j)}(t)|^2&\le C\norm y\sqrt{G}
                    \quad(0\le j\le2).\label{eq:supenergy}
\end{align}
Both estimates hold for vector values using \(E_t^*\otimes I_r\).
\end{lem}
\begin{proof}
Write \(U z=\sum_i\nu_i z_i E_{v_i}\) with the \(\nu\)-weighted
inner product on the domain. Then \(B=UU^*\) and
\begin{equation}\label{eq:energy0}
 \begin{aligned}
 \Dif(z)&=\ip{z}{(I-U^*U)z}_\nu\\
 &=\sum_i\nu_i(1-\gamma(v_i))|z_i|^2\\
 &\quad+\tfrac12\sum_{i,j}\nu_i\nu_j K(v_i-v_j)|z_i-z_j|^2.
 \end{aligned}
\end{equation}
On \(0\le t\le L=\log S\), \eqref{eq:gamma} gives
\(\gamma(t)^2\le1-3\ee^{t-L}/8\) as well as
\(\gamma(t)^2\le\ee^t/(1+\ee^t)\).
This controls both ends of the interval. For \(S\ge3\) we also
have \(\gamma(t)^2\ge1/4\) there, by concavity of
\(x/(1+x)-x/(2S)\) on \([1,S]\) and its endpoint values.
The \(\nu\)-mass in each unit interval is bounded by
\eqref{eq:nubd}. Since \(K(s)\le2\ee^{-|s|/2}\), every interval
of sufficiently large fixed length \(b_0\) contained in \([0,L]\)
has mass bounded below by a positive absolute constant. Evaluate
\(\gamma\) at its center and use the exponentially small tail
outside its interior.

Suppose \(L\ge b_0\). Partition \([0,L]\) into consecutive intervals
\(I_j\) of lengths in \([b_0,2b_0]\), assigning boundary points
only once. Let \(m_j\) be the weighted mean of \(z_i\) on \(I_j\)
and extend the list by zero on both sides. A lower bound for \(K\)
at distances at most \(4b_0\) gives
\begin{equation}\label{eq:chain}
 \sum_j\sum_{v_i\in I_j}\nu_i|z_i-m_j|^2+
                  \sum_{j\in\Z}|m_j-m_{j-1}|^2\le C\Dif(z).
\end{equation}
Indeed use the variance identity on each interval, Jensen's
inequality on adjacent pairs and the first term of
\eqref{eq:energy0} at the ends. Summing successive differences
and using Cauchy--Schwarz gives \(\norm z_\nu^2\le C\ell^2\Dif(z)\).
The gap follows from equality of the nonzero spectra of \(U^*U\)
and \(B\). For \(L<b_0\), \(1-\gamma\) is bounded below on
\([0,L]\), giving a constant gap.

For \(0\le j\le3\) the map \(y\mapsto u^{(j)}\) is bounded from
\(\Hil\) to \(L^2(\R)\). Its product with its adjoint has integrable
convolution kernel \((-1)^j K^{(2j)}\), as one sees first on compactly
supported functions. Also all the individual evaluation norms are
bounded by differentiation of \(K\) at zero. These facts prove
\eqref{eq:energy} when \(L<b_0\).

For \(L\ge b_0\) write \(y=Uz+w\), \(z=U^*y\),
\(w=(I-B)y\). Then \(\Dif(z)\le G\) and \(\norm w^2\le G\).
The preceding boundedness handles \(w\). For \(Uz\) the function is
\(\sum_i\nu_i K(t-v_i)z_i\). Extend the partition outside \([0,L]\)
by intervals of length \(b_0\). For \(j=0,1,2\), on an interval
\(I_a\) subtract \(m_a\gamma^{(j)}(t)\) from its \(j\)th derivative.
The difference is bounded in squared modulus by
\[
 C\sum_b\ee^{-c_3|a-b|}
       \left(\sum_{v_i\in I_b}\nu_i|z_i-m_b|^2+|m_b-m_a|^2\right).
\]
This follows by \(|K^{(j)}|\le C K\), the mass upper bound and
Cauchy--Schwarz. Its integral summed over \(a\) is \(O(G)\), since
\(\sum_a|m_{a+j}-m_a|^2\le j^2\sum_a|m_a-m_{a-1}|^2\).

It remains to estimate the terms containing \(m_a\).
For \(t\in[0,L]\), \(s=\min(t,L-t)\),
\[
 |b'|+|b''|+|\gamma'|+|\gamma''|\le C\ee^{-c_4 s}.
\]
For \(b\) use \eqref{eq:abf} directly. For \(\gamma\) use
\eqref{eq:nubd} and the bounded derivatives through order three,
which follow from the kernel bounds. For instance first and second
differences with step \(\ee^{-s/3}\) give the assertion by Taylor's
formula. By \eqref{eq:chain} from the nearer end,
\(|m_a|^2\le C(1+s)G\) on \(I_a\). The exponential decay therefore
proves \eqref{eq:energy}.

Finally apply \(\sup|v|^2\le2\norm v_{L^2}\norm{v'}_{L^2}\) on
the half-line to \(u,u',u''\), using \eqref{eq:energy} and the
bounded maps above. For vector values sum over coordinates and
use Cauchy--Schwarz.
\end{proof}

\section{Counting the directions above one}\label{sec:count}

To obtain the power \(3/2\) we need a cost of \(O(\ell^{-1})\)
per excluded direction in the scalar space. We first show how to
satisfy linear constraints on a slowly varying matrix. Throughout
the section \(\norm{\cdot}_2\) denotes the Hilbert--Schmidt norm.

\subsection{Linear constraints on a path of contractions}

\begin{lem}\label{lem:path}
Let \(L_1,\ldots,L_N\) be \(m\)-by-\(r\) matrices over \(\F\).
For some finite \(d'\) there exist \(r\)-by-\(d'\) matrices \(R_j\)
with
\begin{equation}\label{eq:path}
 \begin{aligned}
 &\sum_{j=1}^N L_j R_j=0,\qquad R_jR_j^*\le I_r,\\
 &\sum_{j=1}^N\tr(I_r-R_jR_j^*)
    +\sum_{j=1}^{N-1}\norm{R_{j+1}-R_j}_2^2\le 10m .
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
We use the following property of Hermitian block tridiagonal
matrices. If \(H\) has at most \(m\) negative eigenvalues, then for
any \(\varepsilon>0\) the compression of \(H+\varepsilon I\) to
a direct sum of subspaces of its individual blocks is positive
semidefinite with total codimension at most \(2m\).

To prove the property, suppose the current compression has a negative
direction. Take the first leading block interval with one, ending at
\(j\). Add a small positive multiple of the identity, keeping a negative
direction on that interval and making its preceding part
positive definite. Take a negative vector on the interval and
minimize the form over its first \(j-1\) entries with the last
entry fixed. Extend the resulting vector \(x\) by zero. For the
shifted compression \(H'\) the vector \(H'x\) is supported on
blocks \(j,j+1\) only, with the last block omitted when \(j=N\).
Restrict each of these two blocks to the orthogonal complement
of its component of \(H'x\). The new space is \(H'\)-orthogonal
to \(x\), so the negative index drops by at least one.
The compression is still block tridiagonal. At most \(m\) steps
suffice and we may choose all shifts with sum at most
\(\varepsilon\). This proves the property.

Let \(C\) have \(I_r\) on the block diagonal and both adjacent
diagonals, with all other blocks zero. Put
\(K_0=\ker[L_1\ \cdots\ L_N]\).
Maximize \(\tr(C X)\) over \(X\ge0\) supported on \(K_0\) with
\(X_{jj}\le I_r\). This is a compact feasible set. The dual is
to minimize \(\sum_j\tr\Lambda_j\) over \(\Lambda_j\ge0\)
such that \(H=\diag(\Lambda_j)-C\) is nonnegative on \(K_0\).
Indeed the latter condition is exactly what bounds the Lagrangian
above on the positive cone of \(K_0\). A small positive multiple
of the identity on \(K_0\) is strictly feasible in that space,
so the values agree by semidefinite duality
\cite[\S5.9.1]{BV}. If \(K_0=\{0\}\), take all \(R_j=0\).

For any dual feasible point, \(H\) has at most \(m\) negative
eigenvalues. Apply the property with projections \(P_j\) on the
individual blocks and \(e_j=r-\rank P_j\), so \(\sum_j e_j\le2m\).
Test the compression on \((P_1v,\ldots,P_Nv)\) and sum over an
orthonormal basis of \(v\)'s. Since \(\Lambda_j\ge0\),
\[
 \sum_j\tr\Lambda_j+\varepsilon Nr
 \ \ge\ \sum_j\tr P_j+2\sum_{j<N}\tr(P_jP_{j+1})
 \ \ge\ (3N-2)r-5\sum_j e_j .
\]
The last inequality uses \(\tr(P_jP_{j+1})\ge r-e_j-e_{j+1}\).
Let \(\varepsilon\) tend to zero. Factor a primal optimum as
\(X=RR^*\) with block rows \(R_j\). The deficit
\((3N-2)r-\tr(CX)\) equals the second sum of \eqref{eq:path}
plus the first sum weighted by one plus the number of neighbors
at each site. This proves \eqref{eq:path}.
\end{proof}

\begin{cor}\label{cor:path}
Fix \(A_*\ge1\). Let \(M(t)\), \(t\ge0\), be a continuous
\(r\)-by-\(r\) matrix function. Let \(\mathcal G\) have codimension
\(m\) in \(\cW\otimes\F^r\). There is a smooth matrix \(R(t)\)
of size \(r\)-by-\(d'\) such that \(R(t)R(t)^*\le I_r\) and
\begin{equation}\label{eq:pathcost}
 \begin{gathered}
 V=\sum_i\sigma_i\xi_i\otimes M(v_i)R(v_i),\qquad
 \ran V\subset\mathcal G,\qquad
 \sum_i\frac{\mu_i}d\tr(I_r-R(v_i)R(v_i)^*)\le C A_*m/\ell,\\
 \sup_{t\ge0}\big(\norm{R'}+\norm{R''}\big)\le C/A_*,
 \qquad
 \int_0^\infty(\norm{R'}_2^2+\norm{R''}_2^2)\dd t\le C m/A_* .
 \end{gathered}
\end{equation}
\end{cor}
\begin{proof}
Use equally spaced knots \(0,A_*,2A_*,\ldots\) ending at the first
knot at or beyond \(L\). Between consecutive matrices interpolate
by \((1-\theta)R_j+\theta R_{j+1}\) with a fixed smooth transition
from zero to one scaled to the interval and flat at both ends.
Continue constantly beyond the last knot.
The condition \(P_{\mathcal G^\perp}V=0\), written in an
orthonormal basis of \(\mathcal G^\perp\), has the form
\(\sum L_j R_j=0\) since this interpolation is linear.
Use Lemma~\ref{lem:path}. Convexity gives the contraction bound,
and differentiating gives the two derivative estimates.
The trace deficit at an interpolated point is the interpolated
deficit plus \(\theta(1-\theta)\norm{R_{j+1}-R_j}_2^2\).
By \eqref{eq:nubd} and \(\mu_i/d=\nu_i\gamma(v_i)/D_*\),
the old mass of each interval is at most \(C A_*/\ell\).
Summation proves the claim, including the one-knot case.
\end{proof}

\subsection{A matrix test for two measures}

Set \(U_t=E_t^*\otimes I_r\). For \(\eta=b\) or \(\eta=1\)
define
\[
 \mathcal Z_\eta=D_*\sum_t\eta(t)U_t^* Q_t U_t,\qquad
 Z_{0,\eta}=D_*\sum_i(\mu_i/d)\eta(v_i)U_{v_i}^* U_{v_i}.
\]
Thus \(\mathcal Z_b=\mathcal Z\), \(Z_{0,b}=Z_0\), and
\(Z_{0,1}\le B\le I\) by Section~\ref{sec:energy}. Put
\[
 H_*=(\mathcal Z_1-2I)_+,\qquad B_*=\tr H_*.
\]
Use unit intervals \(I_j=[j,j+1)\), \(j\ge0\), and write
\(Q[j]=\sum_{t\in I_j}Q_t\). By the lower bound for \(K(t-j)\)
on \(I_j\),
\begin{equation}\label{eq:unweighted}
 \ell Q[j]\le C U_j\mathcal Z_1 U_j^*
       \le C_1 I+C_1 U_j H_* U_j^*,\qquad
 \sum_{j\ge0} U_j^*U_j\le C I .
\end{equation}
The last inequality follows from the bounded absolute row sums
of the Gram matrix \([K(i-j)]_{i,j\ge0}\). Let \(P_j\) be the
spectral projection of \(\ell Q[j]\) on \((2C_1,\infty)\). Then
\begin{equation}\label{eq:highmass}
 \sum_j\tr(P_j Q[j])\le C B_*/\ell,\qquad
 \norm{(I-P_j)Q[j](I-P_j)}\le 2C_1/\ell .
\end{equation}
Indeed trace \eqref{eq:unweighted} against \(P_j\), absorb the
constant term on this subspace and sum.

\begin{lem}[A projection test]\label{lem:projtest}
Let \(J\) be a finite-rank orthogonal projection on
\(\Hil\otimes\F^r\) with \(J\Gamma J\le\beta^2J\), \(0<\beta\le1\),
and put \(\mathcal D_J=\tr(J\Gamma)\).
For either \(\eta\) and every sufficiently large absolute \(A_*\),
\begin{equation}\label{eq:mainproj}
 \tr J(\mathcal Z_\eta-Z_{0,\eta})
 \le C A_*^4\ell^2\beta h_0
           +(C/A_*)(\mathcal D_J+\beta B_*) .
\end{equation}
The constants \(C\) are independent of \(A_*\).
\end{lem}
\begin{proof}
Let \(P\) be the spectral projection of
\(\mathsf B^*\mathsf B\) on \([0,A_*^{-2}]\), with \(A_*\ge2\).
Put \(\mathcal G=\ran(\mathsf A P)\). By \eqref{eq:defect},
\(\mathsf A\) is injective on \(\ran P\). In \(\cW\otimes\F^r\)
we therefore have
\begin{equation}\label{eq:codim}
 m:=\operatorname{codim}\mathcal G
    =h_0+\rank(I-P)\le C A_*^2\ell^2 h_0 .
\end{equation}
For any matrix \(V\) with image in \(\mathcal G\), write
\(Y=\mathsf A^* V\). Then
\begin{equation}\label{eq:inversebound}
 \norm V_2^2\le \norm Y_2^2+2\norm{\mathsf B P Y}_2^2 .
\end{equation}
Indeed, on \(\ran P\) we have
\[
 (P\mathsf A^*\mathsf A P)^{-1}\le
 (I-P\mathsf B^*\mathsf B P)^{-1}\le I+2P\mathsf B^*\mathsf B P .
\]
Evaluating the left side on the columns of \(PY\) gives
\(\norm V_2^2\) upon summation, since the corresponding projection
in the range space fixes \(V\).

\subsubsection*{The choice of \(V\)}
Set
\[
 F(t)=D_*\eta(t)U_t J U_t^*,\qquad
 \alpha=A_*\ell\beta,\qquad M(t)=(I-F(t)/\alpha)^{1/2}.
\]
Then \(\tr(J\mathcal Z_\eta)=\sum_t\tr(Q_t F(t))\) and
\(\tr(J Z_{0,\eta})=\sum_i(\mu_i/d)\tr F(v_i)\).
Lemma~\ref{lem:energy} gives
\(\norm{U_t^{(j)}J}^2\le C\beta\) for \(0\le j\le2\).
It gives a bound \(C\mathcal D_J\) for the integral of the sum of
squared Hilbert--Schmidt norms of
\(U_t'J,U_t''J,\eta'U_tJ,\eta''U_tJ\), by summation on a basis of
\(\ran J\). The product rule now gives
\[
 \max_{0\le j\le2}\sup_t\norm{F^{(j)}(t)}\le C\ell\beta,\qquad
 \int_0^\infty(\norm{F'}_2^2+\norm{F''}_2^2)\dd t
                       \le C\ell^2\beta\,\mathcal D_J .
\]
Use the operator norm on one factor and the Hilbert--Schmidt norm
on the differentiated factor, placing a derivative of \(\eta\) on that
factor when needed. Thus \(I/\sqrt2\le M\le I\) for the chosen \(A_*\).
Differentiating \(M^2\) once and twice yields
\begin{equation}\label{eq:Mder}
 \begin{aligned}
 \sup_t(\norm{M'}+\norm{M''})&\le C\ell\beta/\alpha,\\
 \int_0^\infty(\norm{M'}_2^2+\norm{M''}_2^2)\dd t
                      &\le C\ell^2\beta\,\mathcal D_J/\alpha^2 .
 \end{aligned}
\end{equation}
For clarity, the inverse of \(X\mapsto MX+XM\) is
\(Y\mapsto\int_0^\infty\ee^{-sM}Y\ee^{-sM}\dd s\), bounded
in both norms. In the second derivative use
\(\norm{(M')^2}_2\le\norm{M'}\norm{M'}_2\).

Apply Corollary~\ref{cor:path} to this \(M\) and \(\mathcal G\).
Set \(\mathsf N(t)=M(t)R(t)\) and take \(V\) in \eqref{eq:pathcost}.
We have \(\mathsf N\mathsf N^*\le M^2\le I\) and
\begin{equation}\label{eq:Nder}
 \begin{aligned}
 \sup_{t\ge0}(\norm{\mathsf N'}+\norm{\mathsf N''})&\le C/A_*,\\
 \int_0^\infty(\norm{\mathsf N'}_2^2+\norm{\mathsf N''}_2^2)\dd t
 &\le C\left(m/A_*+\mathcal D_J/(A_*^2\beta)\right)=:\mathcal L_* .
 \end{aligned}
\end{equation}
These inequalities follow from the product rule,
\eqref{eq:Mder} and \eqref{eq:pathcost}. Formula \eqref{eq:dual}
and polarization give
\[
 \norm V_2^2=\sum_i(\mu_i/d)\norm{\mathsf N(v_i)}_2^2
       -\frac1{2d}\sum_{i,j}T_{ij}\norm{\mathsf N(v_i)-\mathsf N(v_j)}_2^2 .
\]
The first term is at least \(r-\tr(JZ_{0,\eta})/\alpha-C A_*m/\ell\)
because the trace lost from \(M^2\) is bounded by
\(\tr(I-RR^*)\) pointwise. The last sum, including its coefficient,
is bounded by \(C\mathcal L_*/\ell\). Indeed
\(T_{ij}/d=\nu_i\nu_j K(v_i-v_j)/D_*\).
Bound each squared difference by \(|v_i-v_j|\) times the derivative
integral between the nodes. At any fixed cut the sum of
\(\nu_i\nu_j|v_i-v_j|K(v_i-v_j)\) over pairs straddling the cut
is bounded, by grouping distances in unit intervals.
Consequently
\begin{equation}\label{eq:V}
 \norm V_2^2\ge
 r-\frac{\tr(JZ_{0,\eta})}{\alpha}
                 -\frac C\ell(A_*m+\mathcal L_*) .
\end{equation}

\subsubsection*{Evaluation on the actual rows}
The row of \(Y\) at \(t_i\) equals \(w_i^* B_{t_i}\), where
\[
 B_t=\sum_l\sigma_l g_l(t)\mathsf N(v_l)
     =a(t)\mathsf N(t)+\zeta_0(t)D(t),\qquad
 D(t)=\sum_l\nu_l\frac{\mathsf N(v_l)-\mathsf N(t)}{\sinh((t-v_l)/2)} .
\]
This follows from \eqref{eq:dual} and \(\sum_l\sigma_l g_l(t)=a(t)\).
The quotient in \(D\) is taken by continuity. Since
\(\zeta_0^2=b(1-a^2)\), Cauchy--Schwarz gives
\begin{equation}\label{eq:Btineq}
 B_t B_t^*\le M(t)^2+b(t)D(t)D(t)^* .
\end{equation}
We use the following bounds on the smooth matrix \(D(t)\).
\begin{equation}\label{eq:smoothR}
 \sup_t(\norm D+\norm{D'})\le C/A_*,
 \qquad
 D(t)D(t)^*\le C G_j\quad(t\in I_j),
\end{equation}
where, for a small absolute \(c_5>0\),
\[
 G_j=\sum_{l\ge0}\ee^{-c_5|l-j|}
         \int_{I_l}\big(\mathsf N'(s)\mathsf N'(s)^*+\mathsf N''(s)\mathsf N''(s)^*\big)\dd s .
\]
For the first bound, at \(|t-v_l|\le1\) use the integral of \(\mathsf N'\)
along the segment for the divided difference, and differentiate
this integral for the derivative. At larger distances use
\(\norm{\mathsf N(v_l)-\mathsf N(t)}\le C|t-v_l|/A_*\) and exponential decay
of the reciprocal hyperbolic sine and its derivative.
The unit interval mass bound for the \(\nu_l\) proves the estimate.

For the second bound fix \(w\in\F^r\). Write
\(m_l^2=\int_{I_l}(\norm{\mathsf N'{}^*w}^2+\norm{\mathsf N''{}^*w}^2)\).
The fundamental theorem of calculus, starting from a point
with value at most the root mean square, gives
\(\sup_{I_l}\norm{\mathsf N'{}^*w}\le C m_l\).
For \(v_i\in I_l,\ t\in I_j\), bound
\(\norm{(\mathsf N(v_i)-\mathsf N(t))^* w}\) by \(C|t-v_i|\) times the sum of
the \(m_a\) between \(j\) and \(l\), inclusive. Use
\(|s|/|\sinh(s/2)|\le C\ee^{-|s|/4}\) and the unit mass bound.
Reversing sums yields
\(\norm{D(t)^*w}\le C\sum_a\ee^{-|a-j|/4}m_a\).
Cauchy--Schwarz proves \eqref{eq:smoothR}.

From \eqref{eq:Nder} we have
\(\sum_j\tr G_j\le C\mathcal L_*\) and
\(\sup_j\norm{G_j}\le C/A_*^2\). Applying \eqref{eq:unweighted}
and summing the trace against \(G_j\) gives
\[
 \sum_t b(t)\tr(Q_t D(t)D(t)^*)
 \le C\sum_j\tr(Q[j]G_j)
 \le\frac C\ell(\mathcal L_*+B_*/A_*^2).
\]
Since \(\sum Q_t<I\), the \(M^2\) term of \eqref{eq:Btineq}
now gives
\begin{equation}\label{eq:Ybound}
 \norm Y_2^2\le r-\frac{\tr(J\mathcal Z_\eta)}{\alpha}
               +\frac C\ell(\mathcal L_*+B_*/A_*^2).
\end{equation}

\subsubsection*{The residual on the selected subspace}
We prove
\begin{equation}\label{eq:BPY}
 \norm{\mathsf B P Y}_2^2\le C\ell h_0+\frac{C B_*}{A_*^2\ell}.
\end{equation}
Split \(Y=Y_{\rm hi}+Y_{\rm lo}\) in rows over \(I_j\) by inserting
\(P_j\) and \(I-P_j\), respectively, between \(w_i^*\) and \(B_{t_i}\).
By \eqref{eq:smoothR}, \(\sup_t\norm{B_t}\le C\). Hence
\(\norm{Y_{\rm hi}}_2^2\le C B_*/\ell\) by \eqref{eq:highmass}.
Here \(\norm{\mathsf B P}\le A_*^{-1}\) gives the second term.

For the rows \(Y_j\) of \(Y_{\rm lo}\) on \(I_j\) we claim
\(\norm{Y_j}\le C/\sqrt\ell\) in operator norm.
Let \(W_j\) have rows \(w_i^*(I-P_j)\) on this interval, so
\(\norm{W_j}\le C/\sqrt\ell\) by \eqref{eq:highmass}.
Replacing each row by \(w_i^*(I-P_j)F_1(t_i)\) gives norm at most
\[
 \norm{W_j}\left(\norm{F_1(j)}+\int_{I_j}\norm{F_1'(s)}\dd s\right).
\]
Indeed the integral term uses \(W_j F_1'(s)\) restricted to the
rows with \(t_i\ge s\). Apply this to \(\mathsf N\) and \(D\) separately.
The scalar row multipliers \(a(t_i),\zeta_0(t_i)\) have modulus at
most one. No derivative of these oscillating scalars is needed.

Since \(P\) is spectral for \(\mathsf B^*\mathsf B\),
\(\norm{\mathsf B P Y_{\rm lo}}_2\le\norm{\mathsf B Y_{\rm lo}}_2\).
Use the isometric representation of \(\mathsf B\) after
\eqref{eq:defect}. The matrix of columns over \(I_j\), evaluated
at \(s>0\), has Hilbert--Schmidt norm at most
\[
 C\sqrt{\ell}\, E_j(s)
       \left(\sum_{t\in I_j} f(t)\tr Q_t\right)^{1/2},
\]
since \(E_t(s)\le\sqrt{\ee}\,E_j(s)\) there.
Multiplication by \(Y_j\) removes \(\sqrt\ell\).
Sum over \(j\) by the triangle inequality at each \(s\), then
integrate the square. The Gram matrix \([K(j-l)]\) is bounded
on \(\ell^2\). Thus the result is at most
\(C\sum_t f(t)\tr Q_t\le C\ell h_0\) by \eqref{eq:ftrace}.
This proves \eqref{eq:BPY}.

Finally combine \eqref{eq:inversebound}, \eqref{eq:V},
\eqref{eq:Ybound} and \eqref{eq:BPY}, then multiply by
\(\alpha=A_*\ell\beta\). The term with \(A_*m/\ell\) is at most
\(C A_*^4\ell^2\beta h_0\) by \eqref{eq:codim}. The term with
\(\mathcal L_*/\ell\) is bounded by
\(C\beta m+C\mathcal D_J/A_*\) by \eqref{eq:Nder}.
This proves \eqref{eq:mainproj}.
\end{proof}

\begin{proof}[Equality and the limit in Theorem~\ref{thm:terminal}]
First take \(\eta=1\), \(\beta=1\) and \(J\) the spectral projection
of \(\mathcal Z_1\) on \((2,\infty)\) in Lemma~\ref{lem:projtest}.
Since \(Z_{0,1}\le I\), the left side is at least
\(B_*+\rank J\ge B_*+\mathcal D_J\).
Fix \(A_*\) large enough to absorb both terms on the right
multiplied by \(C/A_*\). Thus
\[
 B_*\le C\ell^2 h_0 .
\]
Now take \(\eta=b\). Let \(P_+\) be the spectral projection of
\(\mathcal Z\) for \((1,\infty)\), of rank at least \(p\) by
\eqref{eq:Zplus}. Take the spectral projections \(J\) of the
compression of \(\Gamma\) to \(\ran P_+\) on the intervals
\((\beta^2/4,\beta^2]\), \(\beta=2^{-j}\), \(j=0,1,\ldots\).
Since \(J\le P_+\), \(\tr J(\mathcal Z-Z_0)\ge\mathcal D_J\).
This needs no commutation of \(J\) with \(\mathcal Z\).
Absorbing once more in \eqref{eq:mainproj} gives
\[
 \tfrac14\beta^2\rank J\le\mathcal D_J\le C\ell^2\beta h_0 .
\]
By Lemma~\ref{lem:energy} only \(\beta\ge c_6/\ell\) can occur.
Summing the geometric series yields
\[
 p\le\rank P_+\le C\ell^3 h_0,\qquad r=p+h_0\le C n^{3/2} h_0 .
\]
This is necessary for strict improvement. With a sufficiently small
absolute \(c_*>0\), the direct sum of \(r\) scalar optima proves
\eqref{eq:window}.

For fixed \(n\) let \(a_n(r)\) be the largest possible number of
output singular values strictly above \(C_n\) under our operator
norm and rank bounds. This is exactly \(L_{r,\op}(C_n)\) in
Corollary~\ref{cor:thresholds}, by singular value truncation. By \eqref{eq:window} and strict increase of
the scalar costs, \(r(n-1)\le a_n(r)<rn\). At \(n=1\) the lower
bound is zero. Monotonicity in position and the direct sum lower
bound give \(w_n(r)=rn-a_n(r)\). Direct sums make \(a_n\)
superadditive in \(r\), so \(w_n\) is subadditive. The subadditive
limit formula gives the asserted infimum. The lower bound follows
by counting the positions in \eqref{eq:window}. In \eqref{eq:ratio}
the leading gain is larger than the error for \(q\ge C n^{-3/2}\)
with \(C\) sufficiently large, increasing it to cover the finitely
many smaller orders. This proves \eqref{eq:strict}. Counting
the integers \(h_0=r-p\) given by \eqref{eq:window} and those left
by \eqref{eq:strict} gives \eqref{eq:length} and the upper bound
on \(\delta_n\).
Proposition~\ref{prop:three} proves the rank-three assertion
for \(n\ge31\). Theorem~\ref{th:updates} below proves the
remaining rank-three statements and the formula for \(w_{17}(r)\).
Dividing the latter by \(r\) and taking the limit gives
\(\delta_{17}=1/3\).
Appendix~\ref{sec:finitegroups} proves \eqref{eq:half}.
The positive update and projection statements follow from
Section~\ref{sec:finite}.
\end{proof}

\subsection{The gap above the trace bound}

How much does the trace bound miss near the transition?
Let \(E=E_{r,n,p}(\norm{\cdot})\), \(\Delta_n=1-d_{n-1}/d_n\)
and put
\[
 G=\frac E{d_n}-(1-q\Delta_n).
\]
For any fixed \(0<a<b<\infty\) we have
\begin{equation}\label{eq:criticalgap}
 G\asymp_{a,b} n^{-2}\qquad
   \text{if }\ a n^{-3/2}\le q\le b n^{-3/2},\quad n\to\infty .
\end{equation}
This holds on both sides of the transition.

Indeed \(0\le G\le q\Delta_n\) by \eqref{eq:lower} and direct sums.
If \(E=d_n\), then \(G=q\Delta_n\) and \eqref{eq:slope} suffices.
Otherwise, for any strict design in Section~\ref{sec:compress} put
\[
 D_f=\sum_t f(t)\tr Q_t,\qquad
 \mathcal S=\sum_t\tr Q_t-r(1-q\Delta_n).
\]
The weighted bound preceding \eqref{eq:ftrace} gives
\(D_f\le C(\ell^2\mathcal S+h_0)\), since
\(1-\lambda=O(\ell^{-2})\). Retain the actual \(D_f\) in the
proof of Lemma~\ref{lem:projtest}. More precisely, set
\(H_f=h_0+\ell D_f\). In \eqref{eq:codim},
\(m\le C A_*^2H_f\) by the identity in \eqref{eq:defect}. The
low part in \eqref{eq:BPY} costs at most \(C D_f\).
These are the only uses of \eqref{eq:ftrace} in that proof.
Consequently \(\ell^2h_0\) in \eqref{eq:mainproj} can be replaced
by \(H_f\). The same two absorptions and dyadic sum give
\[
 p\le C\ell H_f\le C(\ell^2h_0+\ell^4\mathcal S).
\]
Take a sequence of strict designs with input costs approaching
\(E\) from above, increasing the rows by factors tending to one
as in \eqref{eq:Ts}. Then \(\limsup\mathcal S\le rG\), since
the trace of the input is at most \(r\) times its norm.
Hence \(1-q\le C(\ell^2q+\ell^4G)\).
In the stated range \(\ell^2q=O_b(n^{-1/2})\), which proves
\eqref{eq:criticalgap}.

\section{Adding input directions by an inertia calculation}\label{sec:extend}

We use the same auxiliary operator that appeared as a necessary
condition in \eqref{eq:Zplus}. It also gives a construction.
Let \(s\) be the current input dimension. Choose any finite list of
logarithms \(t_j\ge0\) and vectors \(\omega_j\in\F^s\), and put
\[
 \begin{gathered}
 J_0=\sum_j \omega_j\omega_j^*<I_s,\qquad
 T=\sum_j\psi_{t_j}\psi_{t_j}^*\otimes \omega_j\omega_j^*,\\
 \mathcal Z=D_*\sum_j b(t_j) E_{t_j}E_{t_j}^*\otimes \omega_j\omega_j^* .
 \end{gathered}
\]
Here \(J_0\) is a matrix local to this section. For a Hermitian
operator let \(i_+\) denote its strictly positive index. Write
\[
 g=i_+(T-I),\qquad b_+=i_+(\mathcal Z-I).
\]

A list of any length with these data gives \(a_n(s)\ge g\).
To see why extra rows are harmless, use the rows
\(\sqrt d\,\omega_j^*\) at \(x_j'=\ee^{t_j}\) in
Section~\ref{sec:finite}. Put \(P=M+H/2\), \(Q=M-H/2\), using
all rows. Then \(P\ge0\) since \(M\ge0\) by the Gram formula for
the Cauchy kernel. The matrix \(Q\) has at least \(g\) positive
eigenvalues by congruence. We have
\(P^2-Q^2\ge0\) with norm \(d\norm{J_0}<d\), and
\[
 \sqrt{P^2}-\sqrt{Q^2}=H-2Q_-\ge I
                 \quad\text{as a form on }\ker Q_- .
\]
Here \(Q_-\) is the negative part. The kernel has dimension at
least \(g\), so scaling to the unit budget proves the claim.
Conversely a design with \(g=a_n(s)\) exists by the strict scaling
and compression of Sections~\ref{sec:finite} and \ref{sec:compress}.
Indeed, scale an update whose first \(a_n(s)\) output singular values
exceed \(C_n\) to the threshold one with cost below \(d\), then
increase the rows a little to obtain strict Gram inequalities. Use the empty list
if \(a_n(s)=0\).

\begin{prop}[Extension by inertia]\label{prop:extend}
For every such list \(b_+\ge g-(n-1)s\) and
\begin{equation}\label{eq:extend}
 a_n(s+m)\ge g+nm
 \qquad \big(0\le m\le b_+-g+(n-1)s,\quad m\in\Z\big).
\end{equation}
Real lists give real constructions.
\end{prop}
\begin{proof}
Scale all \(\omega_j\) down slightly so that \(T-I\) and
\(\mathcal Z-I\) are invertible with the same positive indices.
Move the \(t_j\) slightly if necessary to avoid all scalar nodes,
again preserving the indices. This is possible by continuity
of finite Gram matrices. Work on the joint span of the scalar and
actual kernel vectors. Extra orthogonal directions contribute only
negative identities to the counts.

Put \(p_i=\mu_i/d\), \(T_0=\sum_i p_i\psi_{v_i}\psi_{v_i}^*\) and
\(V=\cW\ominus\F\varphi\). The calculation in
Section~\ref{sec:finite} gives \(T_0\varphi=\varphi\), with
\(\varphi=\sum_i\sigma_i p_i\psi_{v_i}\). Its other \(n-1\) positive
eigenvalues are strictly above one, since the weighted Laplacian
there has a one-dimensional kernel. Write \(\Pi_1\) for projection
onto \(V^\perp\),
\(\psi_j'=\psi_{t_j}\), and \(a_j=a(t_j)\). Then
\(\Pi_1\psi_j'=a_j\varphi+z_{t_j}\) and \(|a_j|<1\).

\subsection*{The quadratic form}
Let \(L_1\) embed \(V\otimes\F^s\) isometrically in the old space,
and define
\[
 R e_j=(a_j\Pi_1\psi_j'-\varphi)\otimes \omega_j,
 \qquad D_1=\diag(1-a_j^2).
\]
For \(w\in V\otimes\F^s\) and a scalar column \(u=(u_j)_j\) set
\[
 \mathcal Q(w,u)=(L_1w+Ru)^*(I-T)^{-1}(L_1w+Ru)-u^*D_1u .
\]
Eliminate the first block of
\[
 \begin{pmatrix}T-I&L_1&R\\L_1^*&0&0\\R^*&0&-D_1\end{pmatrix}.
\]
Its positive index is \(g+i_+(\mathcal Q)\). Eliminating the last
block first changes \(T-I\) into \(T-I+R D_1^{-1}R^*\).
Pair the component \(V\otimes\F^s\) with the middle block. The
paired matrix \(\left(\begin{smallmatrix}A&I\\I&0\end{smallmatrix}\right)\)
has positive index \((n-1)s\) and its inverse has zero upper left
block. Thus the remaining Schur complement is just the compression
of the changed first block to \(V^\perp\otimes\F^s\). On expanding,
the mixed terms cancel and this compression is
\[
 \varphi\varphi^*\otimes J_0+
    \sum_j\frac{z_{t_j}z_{t_j}^*}{1-a_j^2}\otimes \omega_j\omega_j^*-I .
\]
The first summand is strictly contractive on the \(\varphi\)
component. By \eqref{eq:residual} the positive index on the other
component is \(b_+\). This proves
\begin{equation}\label{eq:qcount}
 i_+(\mathcal Q)=(n-1)s+b_+-g .
\end{equation}

\subsection*{Realizing the positive directions}
For \(1\le m\le i_+(\mathcal Q)\) choose \(m\) parameter pairs
\((w_l,u_{\cdot l})\) spanning a positive subspace. Introduce
\(m\) new coordinates first and keep the \(s\) old coordinates
last. Use the vectors
\[
 (\sqrt{p_i}e_l,\epsilon c_{li})\quad\text{at }v_i,\qquad
 (\epsilon\overline{u_{j\cdot}}^{\,\mathsf T},\omega_j)
                      \quad\text{at }t_j ,
\]
where \(u_{j\cdot}\) is a row and the parameter \(\epsilon\) is real.
Choose the \(c_{li}\) so that
\[
 \sum_i\sqrt{p_i}c_{li}=-\sum_j u_{jl}\omega_j,\qquad
 \sum_i\sigma_i\sqrt{p_i}\psi_{v_i}\otimes c_{li}
   +\sum_j a_j u_{jl}\psi_j'\otimes \omega_j
              =L_1w_l+R u_{\cdot l}.
\]
This is possible because the \(\psi_{v_i}\) are a basis of \(\cW\).
In the second equation the parts outside \(\cW\) already agree,
and projection onto \(\varphi\) gives exactly the first equation.
Finally multiply the first coordinates of every vector by
\((I+\epsilon^2 u^*u)^{-1/2}\).
The input covariance is block diagonal with blocks
\(I_m\) and \(J_0+\epsilon^2\sum_{l,i}c_{li}c_{li}^*<I_s\).

Subtract the identity from the new operator \(T\). Its old block
is \(T-I+O(\epsilon^2)\). After eliminating it, the new block
at zero consists of \(m\) copies of \(T_0-I\). On the kernel
\(\varphi\otimes\F^m\) the coefficient of \(\epsilon^2\) is the
matrix of \(\mathcal Q\) on the chosen pairs. Indeed the two
direct terms are \(-u^*u\) from normalization and
\(u^*\diag(a_j^2)u\) from the old sites. The first-order coupling
has columns \(L_1w_l+Ru_{\cdot l}\), giving the remaining term by
the Schur complement. The reduced block is even in \(\epsilon\),
so eliminating the orthogonal complement of the kernel changes
the kernel block by \(O(\epsilon^4)\).
The resulting positive count is \(g+(n-1)m+m\) for all sufficiently
small nonzero \(\epsilon\). A final common decrease of the vectors
makes the entire budget strict and preserves the count. This proves
\eqref{eq:extend}.
\end{proof}

\begin{cor}[A fixed number of missing positions]\label{cor:dual}
For an integer \(h\ge1\), put \(R_n(h)=\max\{s:w_n(s)\le h\}\).
Then \(R_n(h)\asymp h n^{3/2}\) with absolute constants and,
with the extrema over the finite lists above,
\begin{equation}\label{eq:dualwidth}
 R_n(h)=h+\max_{sn-g\le h} b_+,\qquad
 \delta_n=\inf\frac{sn-g}{sn-g+b_+}.
\end{equation}
\end{cor}
\begin{proof}
The first maximum exists since \(s=h\) qualifies and
\(w_n(s)\ge c_*s/n^{3/2}\). This gives the upper estimate. For the lower
estimate use \eqref{eq:length} at \(s=\lfloor h n^{3/2}/C\rfloor\)
whenever this is at least \(h\), and use \(s=h\) otherwise.
Put \(h'=sn-g\). Taking the largest
\(m\) in \eqref{eq:extend} gives \(h'+b_+\) directions with
at most \(h'\) missing positions. If \(h'\le h\), add \(h-h'\)
single directions, each contributing \(n-1\) strict outputs.
This gives \(R_n(h)\ge h+b_+\). Conversely, take \(s=R_n(h)\)
and a list with \(g=a_n(s)\). Then \(b_+\ge s-h\).
For the infimum use the same extension without the extra single
directions, and conversely take \(g=a_n(s)\) at each \(s\).
\end{proof}

\section{A rank-three construction for every order at least 31}\label{sec:three}

\begin{prop}\label{prop:three}
For \(n\ge31\), \(a_n(3)=3n-1\). In particular
\(C_{3,n,2}(\norm{\cdot})>C_n\) and \(\delta_n\le1/3\).
\end{prop}

In Proposition~\ref{prop:extend} it suffices to take \(s=1\)
and construct a scalar list with \(g=n-1\) and \(b_+\ge2\).
Indeed, we can then take \(m=2\), and \eqref{eq:window} gives
the reverse inequality. We use raw weights \(q_i>0\) at
\(y_i\ge1\), meaning \(t_i=\log y_i,\ \omega_i=\sqrt{q_i/d}\).
We require \(\sum q_i<d\). By Section~\ref{sec:extend},
\(g\le n-1\) for every such list. Write
\[
 \mathcal C_S(y)=\frac{yW(y)}{y-1}
        =y^2+4Sy+8S^2\frac{y}{y-1},\qquad
 b_S(t)=\frac{8S^2}{\mathcal C_S(\ee^t)}=b(t),
\]
where \(b_S(0)=0\). Then
\[
 \mathcal Z=\sum_i \frac{q_i}{8S^2}b_S(t_i)E_{t_i}E_{t_i}^* .
\]
We give an analytic construction for \(n\ge128\) and finite
integer certificates for the remaining 97 orders.

\subsection{Adding two sites at large orders}
For this subsection only, let \(S_-\) be the sum of the optimal
nodes of order \(n-1\), \(L_-=\log S_-\), and \(\eta=(S_-/S)^2\).
We have \(L_->32\) by monotonicity of \(c=8S^2-4S\) and the
enclosure at 127 in Appendix~\ref{sec:checks}. We first show
\begin{equation}\label{eq:extra}
 \eta>0.75,\qquad (d_n-d_{n-1})/(8S^2)>1.36 .
\end{equation}
On \(n-1\le y\le n\) the parameter \(m<10^{-4}\) by
\(16m(1-m)c^2=1\). From the proof of
Proposition~\ref{prop:convex}, with its notation,
\[
 (\log c)'(y)=\frac{\pi^2 u H^2}{X}
 \le\frac{4\pi}{\sqrt{16\cdot127-9}\,(1-m)}<0.282,\qquad
 d'(y)\ge0.4999\pi c(y) .
\]
Here \(1\le H^2\le (1-m)^{-1}\). Thus
\(\eta\ge c(n-1)/c(n)\ge\ee^{-0.282}>0.75\).
Since \(c(n)/(8S^2)>0.9999\), integration gives the second
inequality of \eqref{eq:extra}, using
\(0.4999\pi\cdot0.9999(1-\ee^{-0.282})/0.282>1.36\).

Keep the \(n-1\) optimal nodes with their optimal weights. Add
two more rows of weight \(0.675\cdot8S^2\) each, with logarithms
\[
 t_1=8,\qquad t_2=L_--8.
\]
The budget is strict. A small common increase makes \(g=n-1\)
by the original \(n-1\) rows. It can only increase \(\mathcal Z\),
so work with the initial weights. Let \(Y_0\) have columns
\(E_{t_1},E_{t_2}\), and let \(G_0=Y_0^*Y_0\). Then
\(\norm{G_0-I}\le\sech 8<0.0007\). For \(0\le v\le L_-\),
\[
 1-b_S(v)\le\ee^{-v}+\tfrac58\ee^{v-L_-}
\]
by the formula for \(\mathcal C_S\), so both new values of \(b_S\)
exceed \(0.9994\). In \(Y_0^*\mathcal ZY_0\) the two new rows
therefore contribute at least \(0.675\cdot0.9994\,G_0^2\).

For the original contribution use \(v_i,\nu_i,\gamma\) of
order \(n-1\) in \eqref{eq:gamma}--\eqref{eq:nubd}. It is
\(\eta Y_0^*B_1Y_0\), where
\[
 B_1=\sum_i\nu_i\gamma(v_i)b_S(v_i) E_{v_i}E_{v_i}^* .
\]
For \(\cosh(a/2)=\sqrt5\) the elementary identity
\[
 K(v)^2-K(v)+\frac{K(v+a)+K(v-a)}{2\sqrt5}
     =\frac{K(v)^2(2K(v)-1)^2}{1+4K(v)^2}
\]
gives \(\sum_i\nu_i K(t-v_i)^2\ge\gamma(t)-1/\sqrt5\).
The loss from the weights is bounded using
\[
 1-\gamma(v)b_S(v)\le2\ee^{-v}+\tfrac98\ee^{v-L_-},
 \qquad K(t-v)\le2\ee^{-|t-v|/2}.
\]
In fact the loss is at most
\((4\ee^{-t/2}+\tfrac94\ee^{-(L_--t)/2})\gamma(t)\), by
using the exponential bound on one of the two kernel factors.
At the two chosen sites one endpoint is 8 away and the other
at least 24 away. Thus both diagonal entries of \(Y_0^*B_1Y_0\)
exceed
\[
 1-\tfrac32\ee^{-8}-1/\sqrt5-4\ee^{-4}-\tfrac94\ee^{-12}
     >0.478 .
\]
For \(K_l=K(t_l-v)\), the addition formula for the hyperbolic
cosine gives
\(K_1 K_2/(K_1+K_2)\le[2\cosh((t_2-t_1)/4)]^{-1}\).
Summing with \(\nu_i\), the off-diagonal entry is at most
\(\sech 4<0.037\). The least eigenvalue of
\(Y_0^*(\mathcal Z-I)Y_0\) is consequently at least
\[
 0.75(0.478-0.037)+0.675\cdot0.9994(0.9993)^2-1.0007
       >0.0037.
\]
This proves \(b_+\ge2\) in the large-order range. The elementary
numerical comparisons are checked by \texttt{beyond.py} using
rational bounds on exponentials.

\subsection{Certificates for orders 31 through 127}

We describe the finite part in detail so that only the two text
files of integers are needed to reproduce it. The code
\texttt{capacity.py} implements the following operations.

\subsubsection*{Scalar enclosures}
Let \(a\) be the lower endpoint of the interval evaluation of
\(\ee^{X_n}/(8\sqrt2)+1/4\) in Appendix~\ref{sec:checks}, rounded
down to a multiple of \(10^{-4}\). We use this expression only
to choose two trial endpoints \(S^-=a-10^{-4}\) and
\(S^+=a+2\cdot10^{-4}\). At either endpoint put
\[
 c=8S^2-4S,\qquad v=1/(4c^2),\qquad
 m=\frac{v}{2(1+\sqrt{1-v})}.
\]
The difference of the two arithmetic--geometric means in
Appendix~\ref{sec:checks}, with the indicated multiplier, is
strictly negative at \(S^-\) and strictly positive at \(S^+\).
Thus \(S^-<S<S^+\). Evaluate \eqref{eq:scalar} on this interval
and round its lower endpoint down to a multiple of \(10^{-2}\)
to obtain \(d^-\le d\).

\subsubsection*{A strict scalar Gram inequality}
Use \(n-1\) sites \(y_i=(l_i/R)^2\), with integers
\(l_1>\cdots>l_{n-1}=R\), and an auxiliary positive column \(u\).
For \(31\le n\le46\), take \(R=10^{10}\).
The four successive rows of \texttt{design.txt} at order \(n\)
give \(l,u\) and two integer test columns to be used below.
For \(47\le n\le127\), take \(R=10^{62}\) and \(u_i=1\).
The rows of \texttt{basis.txt} are indexed from 46 through 127.
Use row \(n-1\) and append \(R\) to get \(l\).

Let \([x]^+_M=(\lfloor Mx\rfloor+1)/M\). Use
\begin{equation}\label{eq:ints}
 U_i=\left[\frac{l_i^3}{R^2}
           \prod_{j\ne i}\frac{l_i^2+l_j^2}{|l_i^2-l_j^2|}\right]^+_{10^{36}},
 \qquad
 q_i=\sum_j\left[\frac{2 U_i U_j u_j}{(l_i^2+l_j^2)u_i}\right]^+_{10^6}.
\end{equation}
The matrix \(\diag(q_i)-[b_i b_j K(t_i-t_j)]\), using
\eqref{eq:cost} at the chosen sites, is strictly diagonally
dominant with positive diagonal after congruence by \(\diag(u_i)\).
Indeed \(U_i>l_i b_i\). Conjugation by the alternating signs and
Section~\ref{sec:finite} give \(g\ge n-1\).
For \(n\ge47\) append two further sites \(10^2,2100^2\), each
with weight \((999/2000)(d^--\sum q_i)\) using the initial sum.
Additional rows can only increase \(T\).

\subsubsection*{The two positive directions}
For this test only, discard the site \(y_i=1\), and let \(m_0\)
be the number of remaining rows. Set \(\lambda=1.006\) for
\(n\le46\) and \(\lambda=1\) otherwise. By taking the other
Gram product and applying a positive diagonal congruence,
\(i_+(\mathcal Z-\lambda I)\) equals the positive index of
\[
 [K(t_i-t_j)]-\lambda\diag\big(\mathcal C_S(y_i)/q_i\big).
\]
With \(P=10^{24}\), form the integer matrices and weights
\[
 K'_{ij}=\lfloor P K(t_i-t_j)\rfloor,\quad
 D_i=\lfloor P\lambda\mathcal C_{S^+}(y_i)/q_i\rfloor+1,\quad
 H_0=K'-\diag(D_i+m_0).
\]
Then \(H_0/P\) is a lower bound in the semidefinite order. In
fact \(\mathcal C_S\) increases with \(S\), and the entrywise
rounding error in \(P K\) has operator norm at most \(m_0\).

For \(n\le46\) divide the two supplied test columns by \(10^{10}\).
For \(n\ge47\) start with \(P\) times the last two unit vectors.
On each column make 22 simultaneous updates
\[
 z_i\ \longleftarrow\
       \left\lfloor\frac{\sum_j K'_{ij}z_j}{D_i}\right\rfloor
       \qquad (1\le i\le m_0-2)
\]
keeping its last two entries fixed. Divide both columns by \(P\).
Only their final values matter. If \(V\) is the two-column matrix
so obtained and \(J'=V^*(H_0/P)V\), the integer checks give
\[
\begin{array}{@{}lc@{}}
\toprule
 \text{Quantity}&\text{Lower bound over all 97 orders}\\
\midrule
 1-\sum_i q_i/d^- & 0.000009999\\
 J'_{11} & 0.096917123\\
 \det J' & 0.000131099281\\
\bottomrule
\end{array}
\]
Here the cost sum includes every row, including \(y_i=1\) and
any added rows. Thus the budget is strict, \(g=n-1\), and
\(b_+\ge2\). This completes the proof of Proposition~\ref{prop:three}.
The argument here handles the infinite range \(n\ge31\).
Lemma~\ref{lem:direct} below supplies the finite range
\(17\le n\le30\).

The files \texttt{inertia.py} and \texttt{complexextension.py}
check the two block eliminations and the normalization in
Proposition~\ref{prop:extend} on finite rational models. The second
uses complex entries and tests the perturbed positive count at
two nonzero scales. These tests are separate from the integer
certificates in \eqref{eq:ints}.

\section{The rank-three transition and projection dimensions}\label{sec:transition}

At order seventeen a rank-three update can produce fifty singular
values above the rank-one threshold. No update of the same rank
can produce fifty-one. Replicating the three-column example gives
one side of the general answer. The other side requires a single
subspace that works for every admissible input, including matrix
weights that do not commute.

In Sections~\ref{sec:transition}--\ref{sec:scalar} we take the
input norm to be the operator norm and suppress it in
\(C_{r,n,p}\). We write \(m\) for the number of copies of a curve
and \(\ell\) for an integer dimension or a number of coordinates.
All statements apply over \(\F=\R\) and \(\F=\C\). Recall that
\(d_n=C_n^{-2}\) and
\[
 a_n(r)=L_{r,\op}(C_n)=rn-w_n(r)
\]
counts the largest possible number of singular values strictly
above \(C_n\). Direct sums of scalar examples give
\(a_n(r)\ge r(n-1)\), since \(C_{n-1}>C_n\) for \(n>1\).
Appendix~\ref{sec:finitegroups} treats orders seven through
thirteen. Between those orders and Proposition~\ref{prop:three},
the proof below combines four simultaneous approximation bounds
with fourteen explicit three-column examples. It uses no
monotonicity of the gain in \(n\).

\begin{thm}\label{th:updates}
At order seventeen,
\begin{equation}\label{eq:exact}
 a_{17}(r)=\floor{50r/3},\qquad
 w_{17}(r)=\ceil{r/3},\qquad
 C_{r,17,p}>C_{17}\ \Longleftrightarrow\ 3p\le2r .
\end{equation}
For the three preceding orders put
\(\eta_{14}=2/5,\ \eta_{15}=6/17,\ \eta_{16}=1/3\). Then
\begin{equation}\label{eq:bounds}
 \ceil{\eta_n r}\le w_n(r)\le\ceil{r/2}\qquad(14\le n\le16).
\end{equation}
For \(n\ge17\), \(w_n(r)\le\ceil{r/3}\). In particular,
\begin{equation}\label{eq:three}
 C_{3,n,2}=C_n\quad(1\le n\le15),\qquad
 C_{3,n,2}>C_n\quad(n\ge17).
\end{equation}
All statements hold also for positive updates and for updates
that are orthogonal projections of rank \(r\).
\end{thm}

For example, at \(r=8\), order seventeen occupies positions
129 through 136. The last position allowing a strict gain is 133.
At \(r=3\), \eqref{eq:bounds} gives \(w_{16}(3)\in\{1,2\}\).
We do not decide between these values.

\subsection*{The projection problem}
In \(\HH=L^2(0,\infty;\F)\) put
\[
 e_y(t)=\sqrt{2y}\,\ee^{-yt},\qquad
 \Psi_y=\frac{\sqrt{d_n}}{y}e_y,\qquad y\ge1 .
\]
In the notation of Section~\ref{sec:compress}, \(e_y=E_{\log y}\)
and \(\Psi_y=\psi_{\log y}\).
For \(m\ge1\) consider the compact set
\[
 \mathcal A_{n,m}=\{\Psi_y\otimes u:\ y\ge1,\ u\in\F^m,\ \norm{u}\le1\}
       \ \subset\HH\otimes\F^m .
\]
The curve tends to zero at infinity. Write \(\GU(m)\) for the
least dimension of a subspace \(V\) such that
\[
 \sup_{f\in\mathcal A_{n,m}}\norm{(I-P_V)f}\le1
\]
and \(\GU^{<}(m)\) for the least dimension with strict inequality.
Here \(P_V\) denotes orthogonal projection. These dimensions locate
two thresholds of the Kolmogorov widths of the set.

\begin{thm}\label{th:width}
For \(1\le n\le13\) and \(n=17\), let
\[
 \tau_n=\begin{cases}
 n-1&1\le n\le6,\\
 n-1/2&7\le n\le13,\\
 50/3&n=17 .
 \end{cases}
\]
For every \(m,r\ge1\),
\begin{equation}\label{eq:round}
 a_n(r)=\floor{\tau_n r},\qquad
 \GU(m)=\ceil{\tau_n m}.
\end{equation}
For \(14\le n\le16\),
\begin{equation}\label{eq:between}
  nm-\floor{m/2}\le\GU(m)\le nm-\floor{\eta_n m}.
\end{equation}
In particular \(\GU(3)=3n-1\) for \(14\le n\le17\).
For every \(1\le n\le17\) one has \(\GU^{<}(m)=nm\).
\end{thm}

Thus at order seventeen the error stays exactly one in every
dimension \(k\) with \(\ceil{50m/3}\le k<17m\). Rank-three input
gives the lower bound on the left endpoint. A contact argument
supplies the upper bound and explains why strict approximation
requires the additional dimensions.

\section{From a strict gain to a dimension bound}\label{sec:gaincount}

We give the reduction for the operator norm. It allows repeated
sites and works in either field. Write \(d=d_n\).

\begin{lem}\label{lem:count}
For every \(m,r\ge1\),
\begin{equation}\label{eq:count}
 m a_n(r)\le r\GU(m).
\end{equation}
\end{lem}
\begin{proof}
Let \(g\) singular values exceed \(C_n\). We may take \(g>0\).
First reduce to a positive update. For \(D=A-B=D_+-D_-\) put
\(F=B+D_+=A+D_-\). Both \(\sqrt F-\sqrt B\) and
\(\sqrt F-\sqrt A\) are positive semidefinite by operator
monotonicity. Their difference is \(\sqrt A-\sqrt B\).
The positive and negative counts beyond the two thresholds are
bounded respectively by the positive counts of the two summands
above \(C_n\). The direct sum has input rank at most \(r\) and
input norm at most one.

Scale the resulting positive pair so that the selected \(g\)
eigenvalues of \(\sqrt A-\sqrt B\) are at least one with
\(\norm{A-B}<d\). In their orthonormal eigenbasis let
\(X=\diag(y_i)\) and let \(M\) be the compression of
\((\sqrt A+\sqrt B)/2\). Write the compression of the update as
\(UU^*\), using at most \(r\) columns and padding with zeros.
Then
\[
 M\succeq X/2,\qquad MX+XM=UU^*,\qquad U^*U\prec dI_r .
\]
The middle equality follows because the selected subspace reduces
the square-root difference. Increase \(U\) by a common factor
just above one, scaling \(M\) by its square. The budget remains
strict and \(2M\succ X\).

Write \(u_i^*\) for row \(i\) of the enlarged \(U\).
Since \(\langle e_y,e_z\rangle=2\sqrt{yz}/(y+z)\), the Gram
matrix of \(\Psi_{y_i}\otimes u_i/\sqrt d\) is
\(2X^{-1/2}MX^{-1/2}\succ I_g\). Consequently
\[
 T=\sum_y\Psi_y\Psi_y^*\otimes Q_y,\qquad
 Q_y=d^{-1}\sum_{i:y_i=y}u_i u_i^*,\qquad \sum_y Q_y\prec I_r
\]
has at least \(g\) eigenvalues above one.

This is the operator in \eqref{eq:Ts} in the coordinate
\(y=\exp t\). Take \(m\) copies of \(T\) and reorder the factors.
Write \(J_y u=\Psi_y\otimes u\). If \(V\) realizes the defining
bound for \(\GU(m)\), then \(\norm{(I-P_V)J_y}\le1\).
The compression of
\(\sum_y J_yJ_y^*\otimes Q_y\) to \(V^\perp\otimes\F^r\) is
bounded above by \(I\otimes\sum_y Q_y\prec I\).
Its codimension is \(r\dim V\). The min--max principle gives
\(mg\le r\dim V\).
\end{proof}

A positive update \(D\) of norm at most one can be increased to
a rank-\(r\) projection \(P\), enlarging the ambient space by zero
directions if needed. Keep \(B\) fixed and replace \(A\) by \(B+P\).
The positive square-root difference increases in the semidefinite
order. This proves the assertion about projections for all lower
constructions used below.

\section{Contact and removal of coordinates}\label{sec:contact}

Here we prove an equivalence for simultaneous projections.
It will let us use only the original curve in Lemma~\ref{lem:count}.

\subsection{The contact direction}
We recall and verify the scalar identities needed from
Sections~\ref{sec:finite}, \ref{sec:interp} and \ref{sec:compress}. For \(x_1>\cdots>x_n\ge1\) put
\[
 \ell_i=\prod_{j\ne i}\frac{x_i+x_j}{|x_i-x_j|},\qquad
 H_{ij}=\frac{2(x_i x_j)^{3/2}\ell_i\ell_j}{x_i+x_j},
 \qquad \mu_i=\sum_j H_{ij},\qquad F=\sum_i\mu_i .
\]
At unit output threshold the least input norm at rank one is
\(d=C_n^{-2}\) by scaling. We have \(d=\min F\). Indeed, for scalar rows and fixed sites,
put \(G_{ij}=\langle e_{x_i}/x_i,e_{x_j}/x_j\rangle\).
For a positive rank-one change, the compression in
Lemma~\ref{lem:count} at unit threshold, before increasing the rows, gives
\(\diag(|u_i|^2)\succeq G^{-1}\) by
congruence and inversion. Repeated sites cannot give an invertible
Gram matrix in one coordinate. Conversely this inequality gives
\(2M\succeq X\) for \(M_{ij}=u_i\overline{u_j}/(x_i+x_j)\)
after a choice of phases. The pair \((M\pm X/2)^2\) realizes the
required difference \(X\). The Cauchy inverse gives
\(G^{-1}_{ij}=\sigma_i\sigma_j H_{ij}\) with
\(\sigma_i=(-1)^{i-1}\). Testing on \(\sigma\) gives cost at least
\(F\). The choice \(|u_i|^2=\mu_i\) works since
\(\diag(\mu_i)-H\) is a weighted graph Laplacian.

Sublevel sets bound the sites and separate them from collisions
by the diagonal terms. Homogeneity gives \(x_n=1\) at a minimum.
Deleting the first site strictly decreases the sum when \(n>1\),
so \(d_{n-1}<d_n\). Fix a minimizer and set
\[
 \WW=\spanop\{\Psi_{x_i}\},\quad
 T_0=\frac1d\sum_i\mu_i\Psi_{x_i}\Psi_{x_i}^*,\quad
 \varphi=\frac1d\sum_i\sigma_i\mu_i\Psi_{x_i}.
\]
On \(\WW\), \(T_0\succeq I\) and its 1-eigenspace is
\(\F\varphi\). This follows from the same Laplacian, whose kernel
consists of the constants since every \(H_{ij}>0\).
More explicitly \(G\diag(\mu_i)\sigma=\sigma\), so
\(\langle\Psi_{x_i},\varphi\rangle=\sigma_i\) and
\(\norm{\varphi}=1\).

Write \(S=\sum_i x_i\) and define
\[
 B_0(z)=\prod_i\frac{z-x_i}{z+x_i},\quad
 W(z)=8S^2+(z-1)(z+4S),\quad
 R(z)=\sum_i\frac{2\sigma_i\mu_i}{\sqrt{x_i}(z+x_i)} .
\]
The scalar contact and the residual satisfy
\begin{align}
 \gamma_0(y)&=\langle\Psi_y,\varphi\rangle=R(y)/\sqrt y,
 & 1-\gamma_0(y)^2&=\frac{W(y)B_0(y)^2}{y(y-1)},\label{eq:contact}\\
 z_y&=(I-P_{\WW})\Psi_y,
 &\langle z_y,z_v\rangle&=B_0(y)B_0(v)
                       \langle\Psi_y,\Psi_v\rangle .\label{eq:residue}
\end{align}
Here \(\gamma_0(y)=a(\log y)\) in \eqref{eq:abf}.
Use continuity at \(y=1\). To verify \eqref{eq:contact},
let \(C_{ij}=1/(x_i+x_j)\), \(\omega_i=\sigma_i\sqrt{x_i}\),
\(\alpha=C^{-1}\omega\).
Then \(F=\omega^*C^{-1}\omega/2\),
\(\alpha_i=2\sigma_i\mu_i/\sqrt{x_i}\).
Differentiation gives
\(\partial_iF=\alpha_i(\sigma_i/(2\sqrt{x_i})-R'(x_i))\).
Thus \(z-R(z)^2\) has double zeros at the interior sites and
a zero at 1. After clearing the denominator, the remaining monic
quadratic is \(W\), by comparing the coefficients through order
\(z^{-2}\) in \(1-R(z)^2/z\), using
\(\log B_0(z)^2=-4S/z+O(z^{-3})\).
For \eqref{eq:residue} take successive Schur complements of the
Cauchy kernel. Removing a site \(x_i\) multiplies the kernel at
\(y,v\) by \((y-x_i)(v-x_i)/[(y+x_i)(v+x_i)]\).

Put
\[
 \chi_y=\sqrt{b_y}\,e_y,\qquad b_y=\frac{d(y-1)}{yW(y)}.
\]
Equation \eqref{eq:residue} provides a fixed isometry \(U\)
from \(\HH\) onto \(\WW^\perp\) with
\(z_y=B_0(y)U\Psi_y\). Indeed both sets of vectors at nonsites
span dense subspaces of the indicated spaces, by uniqueness of the
Laplace transform and orthogonal projection. Consequently, away
from the sites,
\begin{equation}\label{eq:normalized}
 \frac{z_y}{\sqrt{1-\gamma_0(y)^2}}
       =\operatorname{sgn}(B_0(y))\,U\chi_y .
\end{equation}

\subsection{An exact reduction}
For integers \(\ell,s\ge0\), define
\(L_y^{\ell,s}:\F^{\ell+s}\to\HH^{\ell+s}\)
using one vector per coordinate, \(\Psi_y\) in each of the first
\(\ell\), and \(\chi_y\) in each of the last \(s\).
Write \(\crit_n(\ell,s;h)\) when there is a fixed subspace
\(V\) of dimension \(h\) satisfying
\begin{equation}\label{eq:projection}
 (L_y^{\ell,s})^*(I-P_V)L_y^{\ell,s}\preceq I_{\ell+s}
       \qquad(y\ge1).
\end{equation}

\begin{thm}[Removal at a contact]\label{thm:remove}
If \(\crit_n(\ell,s;h)\) holds then \(h\ge(n-1)\ell\).
For \(0\le j\le n\ell-h\), when \((n-1)\ell\le h\le n\ell\),
\begin{equation}\label{eq:remove}
 \crit_n(\ell,s;h)
 \quad\Longleftrightarrow\quad
 \crit_n(\ell-j,s+j;h-(n-1)j).
\end{equation}
If \(h<n\ell\), every such \(V\) satisfies
\(\norm{(I-P_V)L_{x_i}^{\ell,s}}=1\) at every scalar site.
\end{thm}
\begin{proof}
Only \(h<n\ell\) needs proof. Intersect \(V^\perp\) with
\(\WW^\ell\oplus0\). The intersection has dimension at least
\(n\ell-h\). For a vector there,
\eqref{eq:projection} bounds the squared norm of the adjoint
applied to that vector by its squared norm. Averaging over the
\(x_i\) with weights \(\mu_i/d\) gives the quadratic form of
\(T_0^{\oplus\ell}\) on the left. Thus the intersection is
contained in \((\F\varphi)^\ell\oplus0\). This proves
\(n\ell-h\le\ell\), and equality in the average requires contact
at every site.

Rotate the first \(\ell\) coordinates so that the first \(j\)
copies of \(\varphi\) belong to \(V^\perp\).
In each of those copies the projection of \(\Psi_{x_i}\)
onto \(V^\perp\) has norm at most one and inner product
\(\sigma_i\) with the corresponding unit vector \(\varphi\).
It is therefore exactly \(\sigma_i\varphi\) in that copy.
Writing \(V_0=\WW\ominus\F\varphi\), we obtain
\[
 V=V_0^{\oplus j}\oplus V',\qquad
 V'\subset(\WW^\perp)^{\oplus j}\oplus\HH^{\ell-j+s}.
\]
On the first \(j\) coordinates the residual now contains the
mutually orthogonal terms \(\gamma_0(y)\varphi\), plus the
projection of \(z_y\) off \(V'\) in the displayed ambient space.
The other columns have no component along these copies of
\(\varphi\). Subtracting the contribution
\(\gamma_0(y)^2 I_j\) leaves the diagonal allowance
\((1-\gamma_0(y)^2)I_j\) in the first \(j\) positions and identity
elsewhere.

At nonsites divide those \(j\) columns by
\(\sqrt{1-\gamma_0(y)^2}\), apply \eqref{eq:normalized}, and remove
the signs by a diagonal unitary on the domain. This gives precisely
the second projection condition in \eqref{eq:remove}, up to
permutation. It holds at the sites by continuity. Conversely,
transport any such \(V'\) by the fixed isometries \(U\), add the
\(j\) copies of \(V_0\), and reverse the calculation at nonsites.
Continuity recovers \eqref{eq:projection} everywhere.
\end{proof}

Taking \(m=\ell+s\) in this result yields
\begin{equation}\label{eq:lift}
 \GU(m)\le nm-s\quad\Longleftrightarrow\quad
 \crit_n(\ell,s;n\ell).
\end{equation}
A smaller subspace on the left can be enlarged first.
In particular, a simultaneous projection gives
\(m a_n(r)\le r(nm-s)\) by Lemma~\ref{lem:count}.
Equivalently, any strict gain at position \(p\) requires
\begin{equation}\label{eq:ineq}
   (\ell+s)p\le\ell r.
\end{equation}
The converse in \eqref{eq:lift} concerns projection feasibility.
It makes no claim that every integral pair allowed by
\eqref{eq:ineq} gives a strict gain.

\section{Subspaces and strict examples}\label{sec:strictdata}

The files for Sections~\ref{sec:strictdata}--\ref{sec:scalar} are in \texttt{anc/projection/}.
We first specify the finite assertions used in the proof.
Sections~\ref{sec:projection}--\ref{sec:scalar} give the exact
arithmetic verifying them.

\begin{lem}\label{lem:table}
For the following choices there are real subspaces realizing
\(\crit_n(\ell,s;n\ell)\).
\[
\begin{array}{c|c|c|c}
 n&\ell&s&n\ell\\\hline
 1,\ldots,6&0&1&0\\
 7,\ldots,13&1&1&n\\
 14&3&2&42\\
 15&11&6&165\\
 14,\ldots,17&2&1&2n
\end{array}
\]
For \(1\le n\le17\) there is also a real \(n\)-dimensional
subspace \(V\subset\HH\) with
\(\sup_{y\ge1}\norm{(I-P_V)\Psi_y}<1\).
\end{lem}
\begin{proof}
For \(n\le6\) the bounds \(S\ge S_*\), \(d\le\bar d\) are
\[
\begin{array}{c|rrrrrr}
 n&1&2&3&4&5&6\\\hline
 S_*&1&4&12&30&66&134\\
 \bar d&1&61&798&6071&34082&156631
\end{array}
\]
by Section~\ref{sec:scalar}. For \(y>1\),
\[
 \frac{yW(y)}{y-1}
 =8S^2+\frac{8S^2}{y-1}+y^2+4Sy
 \ge 8S_*^2+1+4S_*+\sqrt{128S_*^3}>\bar d.
\]
Hence \(\sup b_y<1\), giving the zero-dimensional assertion.
Equations \eqref{eq:contact}--\eqref{eq:normalized} give
\(\sup_y\norm{z_y}<1\), so \(\WW\) works for the scalar claim.
For the other orders the integer subspaces in
Section~\ref{sec:projection} give \eqref{eq:projection}.
In the one-coordinate case we check it with \(d\) replaced
by a number at least \(5d/4\), giving squared error at most \(4/5\).
\end{proof}

\begin{lem}\label{lem:direct}
For \(17\le n\le30\) there is a real positive update of rank at
most three on a space of dimension \(3n-1\), normalized to have
norm one, with
\[
 s_{3n-1}(\sqrt A-\sqrt B)>(1+\tfrac12\rho_n)C_n .
\]
Here \(\rho_n\) is the positive number in
Table~\ref{tab:strict}. In particular \(\rho_{17}=705/10^{16}\).
\end{lem}
\begin{proof}
Set \(k=3n-1\). The file \texttt{matrices.json} specifies \(k\)
rows of four integers for each order. Divide by \(10^{31}\) and
write the resulting rows as \((y_i,u_i^{\mathsf T})\), with
\(u_i\in\R^3\). Let \(U\) have rows \(u_i^{\mathsf T}\) and set
\[
 X=\diag(y_i),\qquad M_{ij}=\frac{u_i^{\mathsf T}u_j}{y_i+y_j}.
\]
The finite inequalities checked in Section~\ref{sec:matrices} are
\begin{equation}\label{eq:direct}
 \min_i y_i=1,\qquad 2M-X\succ0,\qquad
 U^{\mathsf T}U\prec (1-\rho_n)d I_3 .
\end{equation}
Thus \(P=M+X/2\succ Q=M-X/2\succ0\),
\(P-Q=X\), and \(P^2-Q^2=MX+XM=UU^{\mathsf T}\).
Divide \(P^2,Q^2\) by the norm of the update. The smallest
output singular value is then \(1/\norm{U}\), which exceeds
\((1-\rho_n)^{-1/2}C_n>(1+\rho_n/2)C_n\).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:updates} and \ref{th:width}]
For \(n\le6\), Lemma~\ref{lem:table} and \eqref{eq:lift}
give \(\GU(1)\le n-1\). The scalar lower examples and
Lemma~\ref{lem:count} give the reverse bound and the result for
all \(m,r\). For \(n\ge7\), the positive two-column construction
in \cite[Theorem~1.2]{H} gives \(a_n(2)\ge2n-1\).
For \(7\le n\le13\), \eqref{eq:lift} gives
\(\GU(2)\le 2n-1\).
Taking direct sums of pairs and at most one single coordinate gives
\[
 a_n(r)\ge nr-\ceil{r/2},\qquad
 \GU(m)\le nm-\floor{m/2}.
\]
Using \(m=2\) and \(r=2\) in turn in \eqref{eq:count} proves
the reverse bounds.

For \(n=14,15,16\) the choices
\((\ell,s)=(3,2),(11,6),(2,1)\) yield
\(a_n(r)\le nr-\ceil{\eta_n r}\) by
\eqref{eq:ineq}. In particular a gain at \(r=3,p=2\)
would require \(10\le9\) at order fourteen or \(34\le33\)
at order fifteen. At order sixteen the test gives \(6\le6\).
The two-column construction gives the other half of
\eqref{eq:bounds} and the lower bound in \eqref{eq:between}.

For the upper bound in \eqref{eq:between}, write
\(\eta_n=s/q\) in lowest terms, \(m=bq+t\), \(0\le t<q\).
The projection at \(q\) copies saves \(s\) dimensions relative
to \(nq\). At three copies it saves one, by the last row of
Lemma~\ref{lem:table}. For the three pairs
\((s,q)=(2,5),(6,17),(1,3)\),
\(\floor{st/q}=\floor{t/3}\) throughout the indicated range.
Indeed for \(q=5\) or \(17\) one has \(3s=q+1\), and
\(t/(3q)<1/3\). Take \(b\) blocks of size \(q\), followed by
triples and single coordinates. This saves exactly
\(bs+\floor{t/3}=\floor{\eta_n m}\) dimensions.

At order seventeen, Lemmas~\ref{lem:table} and \ref{lem:direct}
give
\[
 \Gamma_{17}(3)\le50,\qquad a_{17}(3)\ge50.
\]
Taking these two bounds separately in \eqref{eq:count} forces
\(a_{17}(r)\le\floor{50r/3}\) and
\(\Gamma_{17}(m)\ge\ceil{50m/3}\).
On the projection side, triples of dimension 50 and at most two
single coordinates of dimension 17 attain the bound.
On the update side the two-column and scalar blocks contribute
33 and 16 strict positions respectively. This proves
\eqref{eq:exact} and \eqref{eq:round}.

For all \(n\ge17\), Lemma~\ref{lem:direct} and
Proposition~\ref{prop:three} give \(a_n(3)\ge3n-1\).
Completing triples with the same two-column or scalar construction
yields \(a_n(r)\ge nr-\ceil{r/3}\). All these lower constructions
can be taken real and positive. The projection reduction following
Lemma~\ref{lem:count} applies. Finally
Theorem~\ref{thm:remove} forces \(\GU^{<}(m)\ge nm\), and
\(m\) copies of the scalar subspace of Lemma~\ref{lem:table}
give equality for \(n\le17\).
\end{proof}

\section{The projection certificates}\label{sec:projection}

Each test in this section applies simultaneously to every \(y\ge1\).
We specify the witnesses, the polynomial to be checked and two
ways to certify its sign. The real subspaces work over \(\C\)
by complexification.

\subsection{Rational evaluation}
A file for \((n,\ell,s)\) contains \(M\) positive integers
\(X_i\), two integers \(N,R>0\) and a matrix of
\(M(\ell+s)-n\ell\) rows and \(n\ell\) columns.
The file keys for \(M,\ell,s\) are \texttt{m,ell,k}.
Put \(\lambda_i=(X_i/N)^2\).
Under the Laplace transform take the following orthonormal system
in each coordinate,
\[
 h_i(z)=\frac{\sqrt{2\lambda_i}}{z+\lambda_i}
      \prod_{j<i}\frac{z-\lambda_j}{z+\lambda_j}.
\]
Indeed, the boundary norm is measured with \(\dd t/(2\pi)\)
on the imaginary axis. The factors in the product are isometric
there. After canceling common factors, an inner product with an
earlier vector evaluates a function vanishing at the earlier pole
parameter. This also works for repeated parameters.

In the first \(\ell\) coordinates use the order in the file.
In each of the last \(s\), use the same order for \(n\le13\)
and a cyclic left shift by \(\floor{n/2}\) for \(n\ge14\).
With the local ordering understood, put
\begin{align*}
 D(y)&=\prod_i(N^2 y+X_i^2),\\
 p_i(y)&=2NX_i\prod_{j<i}(N^2 y-X_j^2)
                        \prod_{j>i}(N^2 y+X_j^2).
\end{align*}
The coordinates of \(e_y\) are \(\sqrt y\,p_i(y)/D(y)\)
by evaluation at \(y\). Write \(p^{(a)}\) for this polynomial
column in coordinate \(a\). The denominator is independent of \(a\).

Form a matrix \(A\) with \(M\) rows per coordinate and \(n\ell\)
columns. Fill the first \(n\) rows of each of the first \(\ell\)
coordinates, in sequence, with the rows of \(R I_{n\ell}\).
Fill the unoccupied rows in order from the file. Let \(A_a\)
denote the rows of coordinate \(a\). The subspace is the column
space of \(A\) in the displayed system.
Its Gram matrix \(H=A^{\mathsf T}A\succeq R^2 I\) is invertible.

\subsection{A polynomial inequality}
Take a symmetric integer matrix \(C\) and an integer \(L>0\).
Set \(D_0=L^2\) and \(B=2LC-CHC\). Then
\[
 H^{-1}-B/D_0=(H^{-1}-C/L)H(H^{-1}-C/L)\succeq0.
\]
The quality of the proposed inverse affects only whether the test
succeeds. Define
\[
 U=D_0D^2,\qquad
 P_{ab}=(p^{(a)})^{\mathsf T}A_a B A_b^{\mathsf T}p^{(b)}.
\]
Let \(J_y\) insert \(e_y\) into each coordinate. The projection
formula gives \(J_y^*(I-P_V)J_y\preceq I-yP/U\).
The identity term uses the full norm of \(e_y\) and includes its
part outside the finite system.

Replace \(d\) by an upper bound \(\bar d\) and \(S\) by a
positive lower bound \(S_*\) in the weights.
This enlarges each column norm, with directions unchanged,
so a contraction for the enlarged columns proves
\eqref{eq:projection}. Write \(W_*\) for \(W\) at \(S_*\).
For \(y>1\) compare the last compression bound to the diagonal
matrix of reciprocal squared weights. Multiplying by
\(\bar d(y-1)U\) proves that it suffices to check
\begin{align}
 \mathcal M(y)={}&\bar d\,y(y-1)P(y)\notag\\
 &+ U(y)\diag\big((y-1)(y^2-\bar d)I_\ell,\,
      (y W_*(y)-\bar d(y-1))I_s\big)\succeq0 .\label{eq:matrixpoly}
\end{align}
The original contraction at \(y=1\) follows by continuity.
No reciprocal of a zero weight is used there. The degree is
at most \(b=2M+3\).

\begin{table}[t]
\centering
\caption{Mixed projections for the new orders. The columns
\(L_1,L_2\) count accepted intervals in the two tests.
The second test also checks the ray beginning at \(Y\).}
\label{tab:projections}
\small
\begin{tabular}{rrrrrrrrr}
\toprule
 \(n\)&\((\ell,s)\)&\(M\)&\(S_*\)&\(\bar d\)&\(b\)&\(L_1\)&\(L_2\)&\(Y\)\\
\midrule
14&\((3,2)\)&20&8868&1103106674&43&24&22&8193\\
15&\((11,6)\)&21&13507&2657168154&45&27&26&16385\\
16&\((2,1)\)&22&20282&6203723850&47&18&18&8193\\
17&\((2,1)\)&23&30061&14081608233&49&27&27&32769\\
14&\((2,1)\)&20&8868&1103106674&43&14&15&2049\\
15&\((2,1)\)&21&13507&2657168154&45&15&16&4097\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two sign tests}
A rounding rule used in both tests is
\begin{equation}\label{eq:grid}
 (\lfloor t H_0\rfloor-jI)/t\preceq H_0
 \qquad(t>0)
\end{equation}
for a real symmetric matrix \(H_0\) of size \(j\).
The floor is entrywise. The error before subtracting \(jI\) has
operator norm at most \(j\), by the row sum bound.

The program \texttt{intervals.py} generates \(C\) by rounded
elimination with \(L=10^{73}\) and symmetrizes it.
Write \(\mathcal M(1+x)=\sum_{j=0}^b C_jx^j\).
For \(t=x/(1+x)\), the Bernstein coefficients of
\(b!(1-t)^b\mathcal M(1/(1-t))\) are
\(j!(b-j)!\,C_j\).
Positive semidefinite coefficients suffice because the Bernstein
basis is nonnegative. If necessary, bisect by adjacent averaging,
multiplying all coefficients on a child by a common power of two
to keep them integral. This is the de Casteljau identity at
\(1/2\), obtained by substituting \(t/2\) and \((1+t)/2\)
into the Bernstein representation.

Delete zero rows with their columns, then rescale by a power of
two and use \eqref{eq:grid} to retain at most 160 significant
binary digits. For a positive pivot \(a\) and column \(v\)
below it, the remaining block \(D_1\) is replaced by
\[
 D_1+\lfloor-vv^{\mathsf T}/a\rfloor-jI_j,
\]
where \(j\) is the remaining size. By \eqref{eq:grid} this is a
lower bound for the Schur complement. Positive pivots throughout
prove the claimed semidefinite test.

The second program, \texttt{positive\_rays.py}, proposes a
symmetric \(C\) by a decimal Cholesky solve with \(L=10^{55}\).
The square identity above certifies the lower bound using exact
integers. Integer evaluations at \(x=0,\ldots,b\) determine
\(b!\mathcal M(1+x)\) by Newton interpolation.
Two redundant evaluations at \(173\) and \(123456\) check the
reconstruction. On \(x\in[0,1],[1,2],[2,4],\ldots\), with
further bisection as needed, express the polynomial in the local
coordinate \(0\le v\le1\) as \(Q(v)\).
Check the coefficients of
\((1+t)^b Q(1/(1+t))\) for \(t\ge0\).
The last ray uses the power coefficients after translation.
Each nonzero matrix, after deletion of zero rows, is normalized
to maximum absolute entry \(10^{64}\) and tested by
\eqref{eq:grid} and positive leading minors.
Table~\ref{tab:projections} records both covers.

The files \texttt{graph7.json} through \texttt{graph13.json}
are the subspaces of Appendix~\ref{sec:finitegroups}, with rows reordered
by coordinate. The same two routines verify them here.
For example, at \(n=13\), \(M=21\) and \(b=45\), the first cover
has 23 intervals, the second has 24 and a ray from \(4097\).
The files \texttt{graph14.json} through \texttt{graph17.json}
are the first four rows of Table~\ref{tab:projections}.
The two remaining rows are \texttt{remainder14.json} and
\texttt{remainder15.json}, tested in \texttt{extras.py}.
Finally \texttt{solo7.json} through \texttt{solo17.json}
use \((\ell,s)=(1,0)\) and \(M=n+6\).
The two covers for \texttt{solo17.json} have 13 intervals each,
the latter followed by the ray from \(2049\).

\section{Checking the strict matrices}\label{sec:matrices}

\begin{table}[t]
\centering
\caption{Dimensions and margins in \eqref{eq:direct}.
In each half, \(k=3n-1\), \(m_n=10^{16}\rho_n\).}
\label{tab:strict}
\begin{tabular}{rrr@{\qquad\qquad}rrr}
\toprule
\(n\)&\(k\)&\(m_n\)&\(n\)&\(k\)&\(m_n\)\\
\midrule
17&50&705&24&71&1765644\\
18&53&9837&25&74&2653082\\
19&56&89761&26&77&19646693\\
20&59&18837&27&80&32492416\\
21&62&105590&28&83&109808736\\
22&65&16758&29&86&150701364\\
23&68&22039&30&89&186636158\\
\bottomrule
\end{tabular}
\end{table}

Each row of Table~\ref{tab:strict} specifies an independent
strict comparison. Take a certified lower bound \(d_-\le d_n\).
Writing \(D=10^{31}\), both checks test the integer matrix
\[
 \lfloor(1-\rho_n)d_-D^2\rfloor I_3-(DU)^{\mathsf T}(DU).
\]
For \(2M-X\), \texttt{direct.py} uses \eqref{eq:grid} at scale
\(10^{34}\), with the positive summand rounded down and the
subtracted diagonal rounded up. It then uses the lower Schur
complements described above. The program \texttt{minors.py}
rounds the combined matrix down at scale \(10^{23}\) with the
same diagonal compensation. It checks the leading minors of both
integer matrices by fraction-free elimination. If \(a\) is the
current pivot, \(q\) the preceding pivot (initially 1), and \(v\)
the column below \(a\), replace the remaining block by
\((aD_1-vv^{\mathsf T})/q\). The Schur determinant formula gives
the successive leading minors as pivots. All divisions are checked
for exactness.

For \(n=17\) the last integer determinants in the second check
have 656 and 4555 binary digits. Each program gives positive definite integer lower bounds for
both inequalities in all fourteen cases.
The number \(3.525\cdot10^{-14}\) obtained from \(\rho_{17}/2\)
is a lower bound on the relative gain. The size of the optimal
gain remains undetermined.

\section{The scalar bounds and reproducibility}\label{sec:scalar}

\subsection{Bounds from the elliptic formula}
The scalar input in Theorem~\ref{thm:scalar} uses the parameter
\(u\) equal to the square of the elliptic modulus. Thus
\[
 \sca(u)=\int_0^{\pi/2}(1-u\sin^2 t)^{-1/2}\dd t,\qquad
 \sce(u)=\int_0^{\pi/2}(1-u\sin^2 t)^{1/2}\dd t .
\]
Put \(h=\sqrt{16n-9}\) and solve
\(\sca(1-u)=h\sca(u)\), \(0<u<1/2\).
With \(\sca,\sce\) evaluated at \(u\), the input is
\begin{equation}\label{eq:elliptic}
 c=\frac{1}{4\sqrt{u(1-u)}},\qquad
 S=\frac{1+\sqrt{1+2c}}4,\qquad
 d=\frac c4\left[h\left(\frac{\sce}{\sca}-\frac12\right)
                  -\frac{\pi}{4\sca^2}\right].
\end{equation}
Here \(c=8S^2-4S\).
The program \texttt{enclosure.py} brackets the root by monotonicity.
It evaluates the arithmetic--geometric means \(M(1,\sqrt{1-u})\)
and \(M(1,\sqrt u)\) with 17 iterations, using the arithmetic
and geometric iterates as upper and lower bounds.
Their ratio is \(\sca(1-u)/\sca(u)\)
by \cite[Eq.~19.8.4]{DLMF}. The final endpoints are checked to
give strict opposite signs.

The series in \cite[Eqs.~19.5.1--2]{DLMF} for
\(2\sca/\pi,2\sce/\pi\) have constant term 1 and subsequent
coefficients
\[
 c_j=\left(4^{-j}\binom{2j}{j}\right)^2,\qquad
 -c_j/(2j-1),
\]
respectively. The absolute tails after degree 67 are at most
\(u^{68}/(1-u)\).
Integer square roots, directed arithmetic on a \(10^{-190}\)
grid and the alternating arctangent series in
\(\pi=16\arctan(1/5)-4\arctan(1/239)\)
supply the other bounds. The projection test uses upper \(d\)
and lower \(S\), while \texttt{minors.py} uses lower \(d\).

\subsection{An alternative upper bound}
The second projection test uses only elementary bounds after
\eqref{eq:elliptic}. Write \(x=\pi h/2,\ q=\ee^{-2x}\).
For the tested \(7\le n\le17\), \(16q<10^{-10}\).
The theta expansion
\(u=(\theta_2(0,q)/\theta_3(0,q))^4\)
in \cite[\S\S20.2 and 20.9]{DLMF} gives
\[
 16q\left(\frac{1-q}{1+q}\right)^4\le u\le16q .
\]
Indeed \(1\le\theta_2/(2q^{1/4})\le1/(1-q^2)\) and
\(1+2q\le\theta_3\le(1+q)/(1-q)\), with
\(1+2q\ge1/(1-q^2)\) here.
It follows that
\[
 \ee^x/16\le c\le (1+10^{-8})\ee^x/16,\qquad
 d\le\frac{(1+10^{-8})\ee^x}{64}
        \left(\frac h2-\frac{1-10^{-10}}{\pi}\right).
\]
For the last inequality use \(\sce\le\sca\) and
\(\sca\le\pi/(2\sqrt{1-u})\).
The code bounds \(\exp(x/64)\) by its degree-23 Taylor polynomial
and the same polynomial plus twice the next term, then raises to
the 64th power. These estimates verify the same integer thresholds
in Table~\ref{tab:projections}. The earlier orders and the
single-coordinate tests allow different outward bounds in the
two programs.

\subsection{A lower bound by scalar minimization}
The program \texttt{direct.py} obtains its cost bound independently of
\eqref{eq:elliptic}. Let \(t_i=\log x_i\), with \(t_n=0\).
In these coordinates the Hessian of \(F\) on
\(t_1>\cdots>t_{n-1}>0\) is bounded below by
\(\kappa I\), \(\kappa=4/(2n-1)\).
For completeness, \(\log H_{ii}=2t_i+
2\sum_{j\ne i}\log\coth(|t_i-t_j|/2)\).
The second derivative of \(\log\coth(v/2)\) for \(v>0\)
is \(\cosh v/\sinh^2 v\).
In the Hessian of \(H_{ii}\), the term \(j=n\) for \(i<n\)
alone supplies at least
\(2\ee^{2t_i}\cosh(t_i)/\sinh^2(t_i)\ge8\)
in coordinate \(i\). The other terms are positive semidefinite.
For \(i\ne j\), the mutual gap contributes
\(\log\cosh(v/2)-2\log\sinh(v/2)\) up to a constant in
\(\log H_{ij}\), also convex. This proves the stated, weaker
uniform bound.

At a trial point, \(g\ge\norm{\nabla F}_1\) now gives
\(d_n\ge F-g^2/(2\kappa)\). Direct differentiation yields
\[
 \partial_{t_i}F
 =\sum_j \frac{x_i+3x_j}{x_i+x_j}H_{ij}
 -\sum_{j\ne i}\frac{4x_i x_j}{x_i^2-x_j^2}(\mu_i+\mu_j).
\]
For each line of \texttt{nodes.txt}, append \(10^{54}\), divide
by \(10^{54}\), and square entrywise to obtain the trial sites.
The enclosure of each \(H_{ij}\) has width \(10^{-58}\).
Directed evaluation gives \(g<10^{-18}\) at every order tested.
The resulting rational lower bound is used in
\texttt{direct.py}.

\subsection*{Remaining question}
At order sixteen the present bounds give
\(46\le a_{16}(3)\le47\).
A strict example with 47 positions or an upper bound of 46 would
complete the rank-three transition. In contrast, the three-copy
projection dimension at this order is already exactly 47.
Thus that dimension alone cannot settle the question.

\appendix
\section{The finite trace reduction}\label{sec:appendix}

We give the part of the argument of \cite[\S\S3--4]{M} needed for
\eqref{eq:discrete}. It reduces the matrix problem to scalar costs
without requiring the finite interlacing theorem in that paper.
For \eqref{eq:weighted} use \(\ee^{-g(\log z_i)/2} w_i\) in place
of \(w_i\), and multiply \(c_i\) below by the same scalar. All
arguments then hold with the costs of \eqref{eq:priced}.

Fix a finite set of distinct nodes \(z_i\ge1\) containing all the
values in a design \eqref{eq:test}. Realize the kernel as the Gram
matrix \(G_{ij}=w_i^*w_j=G(z_i,z_j)\) of independent real vectors,
possible by the Cauchy determinant. Collecting rows at \(z_i\)
gives \(Q_i=\sum_{x_l=z_i}u_lu_l^*\) and
\[
 T=\sum_i w_i w_i^*\otimes Q_i .
\]
Its nonzero spectrum is that of \(Z\), since the two matrices are
the two Gram products of the same rectangular matrix. Minimize
\(d=\sum_i\tr Q_i\) over all \(Q_i\ge0\) on this set subject to
\(\lambda_k(T)\ge1\). The feasible set is nonempty and cost sublevels
are compact. At a minimum \(\lambda_k(T)=1\).

\subsection{A separating matrix}
On \(E=\ker(T-I)\) the compressions of all designs of cost \(d\)
form a convex set containing \(I_E\). None can strictly exceed
\(I_E\). Otherwise moving a small distance toward such a design
would make the compression to \(E\) plus the higher spectral space
strictly larger than the identity. The gain on \(E\) is linear in
the step, while the fixed gap above one bounds the Schur loss by
a constant times its square. After scaling down this contradicts
minimality. Separating from the open translate of the positive
definite cone gives a nonzero positive semidefinite functional,
represented by \(W\) on \(E\). Extend it by zero and normalize to
\(\tr W=d\). Thus \(\tr(WT')\le d\) for all designs of cost \(d\).

Factor \(W=FF^*\) with columns in \(E\). Write
\(B_i=(w_i^*\otimes I)F\) and \(A_i=Q_i B_i\).
The relation \(TF=F\), the single-node tests with \(Q_i=d uu^*\)
for arbitrary unit \(u\), and equality at \(T\) give
\[
 B_i=\sum_j G_{ij} A_j,\qquad B_iB_i^*\le I,\qquad
 B_iB_i^* Q_i=Q_i .
\]
For the last equality use
\(\sum_i\tr Q_i(I-B_iB_i^*)=0\), a sum of nonnegative terms.

\subsection{Simultaneous diagonalization}
Consider the Hermitian dilations
\[
 D_i=\begin{pmatrix}0&A_i\\A_i^*&0\end{pmatrix},\qquad
 L_i=\begin{pmatrix}0&B_i\\B_i^*&0\end{pmatrix}.
\]
For each fixed \(i\) the two matrices have a common eigenbasis in which both
eigenvalue lists are nondecreasing. Indeed for orthonormal eigenvectors
\(a\) of \(Q_i\) at positive eigenvalues \(\alpha\), the vectors
\(b=B_i^*a\) are orthonormal. The pairs \((a,\pm b)/\sqrt2\) have
joint eigenvalues \((\pm\alpha,\pm1)\). On the orthogonal complement
\(D_i\) vanishes by \(A_i A_i^*=Q_i^2\) and \(L_i\) is contractive.
For a unit vector \(e\) let \(P=I-ee^*\). The scalar
\((PD_i e)^*PL_i e\) is nonnegative, being the covariance of these
two ordered lists for probabilities equal to the squared coordinate
moduli of \(e\). Indeed it is half the weighted mean of products of
pairwise differences.

Take any unit eigenvector \(e\) of \(\sum_i c_i D_i\), where
\(c_i=\sqrt{2/z_i}\). Put \(u_i'=P D_i e\),
\(v_i'=P L_i e=\sum_jG_{ij}u_j'\). Since
\((z_i+z_j)G_{ij}=c_i c_j\), symmetrization gives
\[
 \sum_i z_i (u_i')^*v_i'
     =\tfrac12\left\|\sum_i c_i u_i'\right\|^2=0 .
\]
Every term on the left is nonnegative. Thus
\(\sum_{i,j}G_{ij}(u_i')^*u_j'=0\), and strict positivity gives
\(u_i'=0\) for each \(i\). A full orthonormal eigenbasis therefore
diagonalizes all the \(D_i\). The upper blocks of the commuting
matrices \(D_i^2\) are \(Q_i^2\), so the \(Q_i\) commute as well.

\subsection{Scalar supports}
The design now splits into \(r\) scalar components. Assign to each
a number \(j\) of eigenvalues at least one, so that the assigned
numbers sum to \(k\), and minimize each component separately on the
same node set. Zero positions cost zero. For \(j\ge1\) let
\(T_0=\sum_i a_i w_i w_i^*\) be a scalar minimizer, using just its
positive weights. Its \(j\)th eigenvalue equals one and is simple.
Indeed the nonzero spectrum comes from a positive diagonal congruence
of a Cauchy matrix. With the nodes ordered, every minor is strictly
positive by the Cauchy determinant formula. Each exterior power
therefore has simple largest eigenvalue by Perron--Frobenius, which
excludes ties among positive eigenvalues of the original matrix.

The separating matrix for this scalar problem has the form \(gg^*\)
with \(g\) real, \(T_0g=g\) and \(|w_i^*g|=1\) at each used node.
Let \(P_0\) be the spectral projection for \([1,\infty)\), of rank \(j\).
If more than \(j\) weights occur, choose real coefficients \(b_i\),
not all zero, such that
\[
 \Delta=\sum_i b_i w_i w_i^*,\qquad P_0\Delta g=0 .
\]
There are at most \(j\) real equations. Then \(\sum_i b_i=g^*\Delta g=0\)
and \(f=\Delta g\ne0\) by independence. For small positive \(t\),
\(T_0+t\Delta\) has the same cost and nonnegative weights. The form
of \(T_0+t\Delta-I\) on \(g+tf\) equals
\(t^2 f^*(T_0+I)f+O(t^3)>0\). Its cross terms with the higher
eigenspace are \(O(t^2)\) since \(P_0 f=0\). The Schur correction
is \(O(t^4)\), contradicting optimality by rescaling. Exactly \(j\)
nodes must be used, so the cost is at least \(d_j\) by
\eqref{eq:cost}. Summing the inequalities, then applying the
compression and sign reduction of Section~\ref{sec:finite}, proves
\eqref{eq:discrete}.
\section{Numerical checks of the elliptic formula}\label{sec:checks}

Define \(C_n^{(0)}=(32\pi/(X_n-1/2))^{1/2}\ee^{-X_n}\) and
\(\mathcal R_n=\ee^{4X_n}(C_n/C_n^{(0)}-1)\). To evaluate the very small
difference in \(\mathcal R_n\), the following values use \eqref{eq:scalar}
directly, with 150 decimal digits. Inverting the period ratio by the
elliptic nome gives \(m=(\vartheta_2(0,q_0)/\vartheta_3(0,q_0))^4\)
with \(q_0=\ee^{-4X_n}\) \cite[\S20.9]{DLMF}. This numerical inversion is used only in
the checks.
\[
\begin{array}{r@{\qquad}r@{\qquad}r@{\qquad}r}
 \toprule
 n&S&C_n&\mathcal R_n\\
 \midrule
 1&1&1&3.27664853\\
 2&4.07959562&0.128312809&2.61225851\\
 3&12.17950185&0.035404172&2.45404918\\
 7&256.18055570&0.00126688135&2.26770462\\
 46&1.39089265\cdot10^8&1.40123613\cdot10^{-9}&2.09672751\\
 127&1.94109707\cdot10^{14}&7.73658420\cdot10^{-16}&2.05742925\\
 \bottomrule
\end{array}
\]
The program \texttt{elliptic.py} uses rounded grids for \(n=1,\ldots,7,46,77,127\). It computes
\eqref{eq:cost} by summation and the period ratio by the
arithmetic--geometric mean. The relative discrepancies from the
formula for the cost and from the predicted ratio are below
\(10^{-48}\) on these inputs. The node sets have finite precision,
so they need not resolve the correction in the last column.

The sheet choice has a separate check. The integral
\eqref{eq:cauchy} extends to the upper half-plane, where it can
be compared with \eqref{eq:straight} along the path of
Lemma~\ref{lem:single}. In the latter formula the outer root is
\(\sqrt z\sqrt{t-1}\,R(z)/c\), continued from the large positive axis.
The program \texttt{continuation.py} compares the two formulas at
five points each for \(n=1,2,5\), including \(t_*\) and points on two
sides of it. The maximum absolute discrepancy at 62 decimal digits
is below \(8\cdot10^{-56}\). These comparisons are floating-point
diagnostics. The rational example in Section~\ref{sec:interq}
is independent of them.

\subsection*{Boundary and allocation checks}
The program \texttt{cubic.py} expands the two-by-two boundary
product in \eqref{eq:boundaryq} over a polynomial ring.
With \(a_1=a x\), \(\tau=\tan\delta\) and
\(v=a\tau x+\ii b x^2+c x^3\) for real \(a,b,c\), it obtains
\[
 FF^*-I=x^3\left[4ab Z_1+
       (\tfrac83 a^3\tau+2c)X-\tfrac43 a^3\tau^2\ii J\right]+O(x^4).
\]
Omitting \(\exp(vX)\) would give a linear term \(-2a\tau x X\).
The program \texttt{boundary.py} checks the norm and the transfer
integral numerically. The file \texttt{scalar.py} uses a quadratic
model phase to test the signs and the effect of the endpoint term
in \eqref{eq:imagq}. The file \texttt{allocation.py} tests the
splits for all \(1\le h_0<r\le56\) and four larger inputs with
sample losses. These tests do not set the constants in the proof.
\subsection*{Rational enclosures}
The entries in the displayed table can also be certified without
floating-point arithmetic. The program \texttt{enclosure.py} uses
intervals whose endpoints are integers divided by \(10^{190}\).
It encloses the ratios and the nodes' sum for
\(n=1,\ldots,8,46,77,127\). To bisect for \(m\), compare
\[
 \operatorname{AGM}(1,\sqrt{1-m})\quad\text{and}\quad
 \sqrt{16n-9}\,\operatorname{AGM}(1,\sqrt m)
\]
using the arithmetic and geometric iterates as upper and lower bounds
\cite[Eq.~19.8.4]{DLMF}. Only strict interval comparisons are used.
For \(2\KE/\pi,2\EE/\pi\), the power series through degree 67 have
absolute tails at most \(m^{68}/(1-m)\)
\cite[Eqs.~19.5.1--2]{DLMF}. The other enclosures use integer
square roots, the alternating series in
\(\pi=16\arctan(1/5)-4\arctan(1/239)\), and the exponential series
at \(X_n/64<1\) through degree 111 with at most twice the first
omitted term, followed by six squarings. In particular
\[
 \begin{aligned}
 156630.18572 &<d_6<156630.18573,\\
 623057.48215491 &<d_7<623057.48215492,\\
 2219439.82833 &<d_8<2219439.82834 .
 \end{aligned}
\]

\subsection*{A strict example at the threshold of the count}
For the designs of \cite[Proposition~9.1 and Table~1]{H} at
\(n=7,8\), condition \eqref{eq:Zplus} requires at least one
eigenvalue above one. There is exactly one in each case.
To check this, write the earlier rows as \(\sqrt{D x_i}\,v_i\)
with \(D=623057.3,2219100\), respectively. Omit \(x_i=1\).
The positive index of the matrix
\[
 \left[\frac{2D v_i^*v_j}{x_i+x_j}\right]_{i,j}
 -\diag\left(1+\frac{4S}{x_i}+\frac{8S^2}{x_i(x_i-1)}\right)
\]
equals the desired count, by the Gram representation in
\eqref{eq:Zplus} and a positive diagonal congruence. The matrix
decreases with \(S\). At either endpoint of
\((256.180555,256.180556)\) for \(n=7\) and
\((465.078012,465.078013)\) for \(n=8\), rational elimination
in the order of the rows gives nine negative pivots, one positive
and all remaining pivots negative. The intervals follow from
\texttt{enclosure.py}. The file \texttt{companion.py} verifies
both counts and the strict input and output inequalities.
The other thirteen-row example in \texttt{ranktwo.py} uses a
different input bound, \(623057.4816\), and gives the same count.

The numerical script \texttt{projection.py} tests the matrix
identities in Lemma~\ref{lem:projtest} both on the positive spectral
space of \(\mathcal Z-I\) at \(n=7\) and on a complex projection that
does not commute with \(\mathcal Z\). The file \texttt{price.py}
checks \eqref{eq:dprime} symbolically and the Hessian calculation
in Lemma~\ref{lem:price} numerically. The code \texttt{path.py}
checks the block estimate by exact inertia on 5,460 scalar paths
and 63 paths with complex blocks, including singular matrices.
In \texttt{rectangular.py} we test \eqref{eq:inversebound},
the rectangular evaluation formulas and the two row projections
on the 13-row design. Here a linear kernel computation imposes
the range constraint for a fixed interpolation mesh.
The uniform estimates and the bound \(10m\) in \eqref{eq:path}
follow from the proofs.

\section{Exact counts for orders seven through thirteen}\label{sec:finitegroups}

Theorem~1.2 of \cite{H} gives \(w_n(r)=r\) through order six and
strict improvement for \(p\le\lfloor r/2\rfloor\) at every
\(n\ge7\). We prove the converse for \(7\le n\le13\).
The same subspace will be used for every \(r\) at each such \(n\).

\subsection*{One projection for both spectral counts}
For \(y\ge1\) write \(e_y=E_{\log y}\) and set
\[
 a_y=\frac{d}{y^2},\qquad
 b_y=\frac{d(y-1)}{y W(y)},\qquad
 W(y)=8S^2+(y-1)(y+4S).
\]
Let \(L_y:\F^2\to\Hil\oplus\Hil\) have columns
\((\sqrt{a_y}\,e_y,0)\) and \((0,\sqrt{b_y}\,e_y)\).
We shall exhibit an orthogonal projection \(\Pi_*\) of rank \(n\)
satisfying
\begin{equation}\label{eq:joint}
 L_y^*(I-\Pi_*)L_y\le I_2\qquad(y\ge1).
\end{equation}
Indeed under strict improvement, \eqref{eq:Ts} and
\eqref{eq:Zplus} have the \emph{same} matrices \(Q_t\), so that,
up to the order of tensor factors,
\[
 T\oplus\mathcal Z=\sum_t L_{\exp t}L_{\exp t}^*\otimes Q_t .
\]
By \eqref{eq:joint}, the compression to
\(\ker\Pi_*\otimes\F^r\) is bounded by \(I\otimes\sum_t Q_t<I\).
Its codimension is \(nr\). At least \(k+p\) eigenvalues of the
full operator exceed one, so \(r(n-1)+2p\le nr\).
Thus \(2p\le r\), proving the converse. This argument also
applies to repeated sites and noncommuting weights.

\subsection*{Rational coordinates}
We can increase \(d\) to \(\bar d\) and decrease \(S\) to a
positive \(s\) when proving \eqref{eq:joint}, since this increases
\(L_yL_y^*\). The table below lists such bounds, certified by
\texttt{enclosure.py} as in Appendix~\ref{sec:checks}.
Use \(u=1/y\), \(0\le u\le1\), including the limit at infinity.

Each order uses one file, named \texttt{certificate\_07.json}
at \(n=7\) and similarly through \(n=13\). It gives positive
integers \(R,N\), a list of \(m\) positive integers \(X_i\)
and a \((2m-n)\)-by-\(n\) integer matrix \(B'\).
Put \(\lambda_i=(X_i/N)^2\). Under the Laplace transform use the
orthonormal system
\[
 h_j(z)=\frac{\sqrt{2\lambda_j}}{z+\lambda_j}
          \prod_{i<j}\frac{z-\lambda_i}{z+\lambda_i}.
\]
Each scalar factor is isometric on the imaginary axis. Cancelling
the common factors for indices \(i<j\) leaves a function vanishing
at \(\lambda_i\) paired with the normalized evaluation vector
there. This proves orthonormality even with repeated poles.
Define
\[
 D(u)=\prod_i(N^2+X_i^2u),\qquad
 \Phi_j(u)=2NX_j\prod_{i<j}(N^2-X_i^2u)\prod_{i>j}(N^2+X_i^2u).
\]
The coordinates of \(e_y\) against this system form the vector
\(\sqrt u\,\Phi(u)/D(u)\).

Write two \(m\)-by-\(n\) matrices \(A_0,A_1\) in this basis.
Use \(RI_n\) and the first \(n\) rows of \(B'\) as their top
\(n\) rows, respectively. Distribute the remaining rows of \(B'\)
alternately to \(A_0,A_1\), starting with \(A_0\). Project onto
the span of the resulting \(n\) column pairs. Their Gram matrix is
\(H=A_0^{\mathsf T}A_0+A_1^{\mathsf T}A_1\ge R^2 I\).
For \(i,j\in\{0,1\}\) put
\[
 U=(\det H)D^2,\qquad
 P_{ij}=\Phi^{\mathsf T} A_i\operatorname{adj}(H)A_j^{\mathsf T}\Phi .
\]
Before applying the two weights, the residual Gram matrix is
\(I_2-u[P_{ij}]/U\). The identity here uses the full norms of
the vectors \(e_y\), including the components outside the chosen
orthonormal system.

\subsection*{Integer sign tests}
Let \(W_*=8s^2u^2+(1-u)(1+4su)>0\).
The enlarged weights are \(\bar d u^2\) and
\(\bar d u^2(1-u)/W_*\). Write
\[
 \begin{aligned}
 F&=(1-\bar d u^2)U+\bar d u^3P_{00},\\
 G&=(W_*-\bar d u^2(1-u))U+\bar d u^3(1-u)P_{11},\\
 J&=F G-\bar d^{\,2}u^6(1-u)P_{01}^2 .
 \end{aligned}
\]
The leading entry and determinant of the right side of
\eqref{eq:joint} minus its left side are \(F/U\) and
\(J/(W_* U^2)\) for these weights. It suffices to certify
\(F,J>0\) on \([0,1]\). Their degrees are \(2m+2,4m+5\).
There is no division by \(1-u\) at the endpoint \(y=1\).

For either polynomial \(T_0\) of degree \(l\), start at
\((a,j)=(0,0)\) and write
\[
 2^{al}T_0((j+v)/2^a)=\sum_{i=0}^l c_i v^i .
\]
If every \(s_i=\sum_{k=0}^i c_k>0\), this polynomial is positive
on \([0,1]\) by the identity
\[
 \sum_{i=0}^l c_i v^i=(1-v)\sum_{i=0}^{l-1}s_i v^i+s_l v^l .
\]
Otherwise bisect, replacing \((a,j)\) by \((a+1,2j)\) and
\((a+1,2j+1)\). For the left child multiply \(c_i\) by \(2^{l-i}\).
For the right child substitute \(v+1\) in the left polynomial.
The table records the number of accepted intervals and maximum
depth for each polynomial.
\[
\begin{array}{rrrr@{\qquad}rr@{\qquad}rr}
 \toprule
 n&m&s&\bar d&\# F&a_F&\# J&a_J\\
 \midrule
 7&11&256&629289&11&9&6&4\\
 8&12&465&2241635&12&10&8&6\\
 9&13&812&7313349&15&11&12&9\\
 10&14&1373&22200621&19&12&15&11\\
 11&17&2261&63437213&19&12&16&11\\
 12&18&3636&172136505&24&13&20&12\\
 13&21&5729&442633165&33&14&43&15\\
 \bottomrule
\end{array}
\]
The file \texttt{joint.py} performs these integer calculations and
checks that each partition covers the whole interval. The data in
\texttt{joint.json} list every accepted pair \((a,j)\). This proves
\eqref{eq:joint} and hence the stated values of \(w_n(r)\).

\clearpage
\subsection*{Reproducing the finite calculations}
The directory \texttt{anc/} contains the integer data used in
Section~\ref{sec:three} and Appendix~\ref{sec:finitegroups}, the
programs and their reference outputs. From that directory run
\texttt{python3 -B verify.py} for the 24 original checks and
\texttt{python3 -B thresholds.py} for the rank examples in
Section~\ref{sec:results}. The latter uses rational arithmetic
on the enclosures in Appendix~\ref{sec:checks}. The files
\texttt{replay.txt} and \texttt{thresholds.txt} record the two runs.
For the projection dimensions and the strict examples of
Sections~\ref{sec:transition}--\ref{sec:scalar}, change to
\texttt{anc/projection/} and run \texttt{python3 -B verify.py}
with assertions enabled. The driver checks \texttt{SHA256SUMS.txt},
restores the 22 graph and solo files from \texttt{certificates.json}
in a temporary directory and compares six outputs with their
reference files. See \texttt{replay.txt} in the same directory.
The programs check finite calculations. The analytic arguments
establish the uniform estimates.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research program and selected its scope.

OpenAI's ChatGPT and Codex assisted with the elliptic integral method, tangential interpolation, analytic rotations, the allocation argument, stability estimates, projection tests, the rank-three construction and the joint compression certificates. For this revision they also assisted with the contact argument, the projection dimension bounds and the search for explicit matrices at orders seventeen through thirty. They also assisted with the literature review, proof checks, numerical examples, verification software and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.


\begin{thebibliography}{99}
\raggedright
\bibitem{BT}
B. Beckermann and A. Townsend, On the singular values of matrices
with displacement structure, \emph{SIAM J. Matrix Anal. Appl.}
\textbf{38} (2017), 1227--1248.
\doi{10.1137/16M1096426}. \arxiv{1609.09494}.

\bibitem{BV}
S. Boyd and L. Vandenberghe,
\href{https://web.stanford.edu/~boyd/cvxbook/bv_cvxbook.pdf\#page=280}
{\emph{Convex Optimization}}, Cambridge University Press, 2004.

\bibitem{CB}
X. Chen and M.-A. Belabbas, Optimal actuator design for minimizing
the worst-case control energy, \emph{IFAC-PapersOnLine} \textbf{50}
(2017), no.~1, 9991--9996. \doi{10.1016/j.ifacol.2017.08.1606}.
\arxiv{1610.08885v2}.

\bibitem{DLMF}
B. C. Carlson, Elliptic integrals, Chapter 19 in the
\emph{NIST Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/19.2}{\S19.2},
\href{https://dlmf.nist.gov/19.4}{\S19.4},
\href{https://dlmf.nist.gov/19.5}{\S19.5},
\href{https://dlmf.nist.gov/19.7}{\S19.7},
\href{https://dlmf.nist.gov/19.8}{\S19.8} and
\href{https://dlmf.nist.gov/19.12}{\S19.12}.
See also the theta function formulas in
\href{https://dlmf.nist.gov/20.2}{\S20.2} and
\href{https://dlmf.nist.gov/20.9}{\S20.9}.

\bibitem{EY}
C. Eckart and G. Young, The approximation of one matrix by another
of lower rank, \emph{Psychometrika} \textbf{1} (1936), 211--218.
\doi{10.1007/BF02288367}.

\bibitem{H}
R. Hao, CGI 68 --- When two rank-one updates are not enough:
A sharp transition in matrix square-root differences,
\mylink{2701.00293v1} (2027).

\bibitem{J}
R. Hao, CGI 69 --- How much does adapting a rational formula
save in low-rank updates of fractional matrix powers?
\mylink{2701.00303v1} (2027).

\bibitem{JPP}
B. Jacob, J. R. Partington and S. Pott,
Interpolation by vector-valued analytic functions, with applications
to controllability, \emph{J. Funct. Anal.} \textbf{252} (2007),
517--549. \doi{10.1016/j.jfa.2007.07.008}.

\bibitem{JPP2}
B. Jacob, J. R. Partington and S. Pott,
Tangential interpolation in weighted vector-valued \(H^p\) spaces,
with applications, \emph{Complex Anal. Oper. Theory}
\textbf{3} (2009), 697--727. \doi{10.1007/s11785-008-0081-y}.
\arxiv{0806.1168}.

\bibitem{M}
R. Hao, CGI 70 --- When can coupled low-rank updates beat
independent ones? Exact trace costs and sharp singular-value
bounds for matrix square roots, \mylink{2701.00316v1} (2027).

\bibitem{SDA}
S. Shmueli, P. Drineas and H. Avron, Low-rank updates of matrix
square roots, \emph{Numer. Linear Algebra Appl.} \textbf{31}
(2024), no.~1, e2528. \doi{10.1002/nla.2528}. \arxiv{2201.13156v3}.
\end{thebibliography}
\end{document}